\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,fancyhdr,microtype,tikz}
\definecolor{ink}{HTML}{122F41}
\definecolor{greenblue}{HTML}{006B63}
\definecolor{copper}{HTML}{9D4618}
\usepackage[colorlinks=true,linkcolor=greenblue,citecolor=greenblue,urlcolor=greenblue,
pdftitle={Tensor Geometry of Multitask Representation}]{hyperref}
\hypersetup{pdfauthor={Zhongpai Gao}}
\renewcommand{\headrulewidth}{.3pt}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}

\newcommand{\cH}{\mathcal H}
\newcommand{\cP}{\mathcal P}
\newcommand{\cA}{\mathcal A}
\newcommand{\cR}{\mathcal R}
\newcommand{\op}{\mathrm{op}}
\newcommand{\KL}{\mathrm{KL}}
\newcommand{\MSE}{\mathrm{MSE}}
\newcommand{\RMSE}{\mathrm{RMSE}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\sm}{\operatorname{softmax}}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\lead}[1]{\par\smallskip\noindent{\color{greenblue}\bfseries #1}\enspace}
\newcommand{\sect}[2]{\section[#1]{\color{ink}#2}}

\hypersetup{pdftitle={Tensor Geometry of Multitask Representation: Rounding, Allocation and the Price of Sharing},bookmarksopen=true}
\newcommand{\F}{\mathcal F}
\newcommand{\defect}{\mathcal D}
\newcommand{\pr}{\mathcal P}
\newtheorem{principal}{Theorem}

\begin{document}
\fancypagestyle{seriesfirst}{\fancyhf{}
\fancyhead[L]{\footnotesize\sffamily\bfseries\color{greenblue}T1\quad / \quad MULTITASK OPTIMIZATION}
\fancyhead[R]{\footnotesize\sffamily\bfseries\color{greenblue}1 OF 8}
\fancyfoot[R]{\small\sffamily\bfseries\color{ink}\thepage}
\renewcommand{\headrulewidth}{.35pt}}
\thispagestyle{seriesfirst}
\noindent{\LARGE\bfseries\color{ink}Tensor Geometry of Multitask Representation\par}
\vspace{4pt}
\noindent{\Large\bfseries\color{ink}Rounding, Allocation and the Price of Sharing\par}
\vspace{4pt}
\noindent{\large\color{ink}Zhongpai Gao\hfill\small\sffamily\href{https://gaozhongpai.github.io/TensorGeometry/}{gaozhongpai.github.io/TensorGeometry/}\par}
\medskip
\noindent\textbf{Abstract.}
Several tasks share one rank-$k$ projector acting on every tensor slot.
Does a positive contraction of trace $k$ retain more energy?
For symmetric tensors, a single random projector preserves the
contraction in expectation and weakly improves every expected gain
up to a prescribed degree. The proof varies two eigenvalues and their
eigenvectors on a disk. When the pooled objective splits across
orthogonal blocks, the optimal ranks solve an integer allocation
problem. For ordered tensors, antisymmetric energy bounds the loss of
rounding and the error in the price of sharing. Both bounds have
universal sharp constant $1/8$ with ordered pairs.

\sect{The question}{Can a fractional measurement do better?}
A regression model compresses two independent standard normal features $x,y$ to one number before predicting $xy$.
Keeping $x$ alone leaves the best prediction at zero, with mean squared error one. The same holds for $y$.
\par Instead keep $z=(x+y)/\sqrt2$. The discarded coordinate $u=(x-y)/\sqrt2$ is independent of $z$, and
$xy=(z^2-u^2)/2$. The best prediction is $(z^2-1)/2$. Its error is $\operatorname{Var}(u^2)/4=1/2$. A rotation has halved
the loss without adding a feature. For this target, the energy retained below equals one minus the mean squared error.
\lead{The difficulty already appears in two dimensions.}
Write $T=(e_1\otimes e_2+e_2\otimes e_1)/\sqrt2$. If a symmetric
matrix $X$ replaces a projector, its retained-energy polynomial is
\[
 f_T(X)=\langle T,X^{\otimes2}T\rangle=X_{11}X_{22}+X_{12}^2.
\]
At $X=I/2$ it equals $1/4$. Moving the entire trace to either diagonal
entry gives zero. Allow the eigenvectors to rotate and the projector
onto $(e_1+e_2)/\sqrt2$ gives $1/2$. The useful curvature is visible
only when both directions of motion are available.

\lead{What is known?}
We know the tensors and choose one subspace for all tasks
\cite[Eq.~(1)]{tg}. T2 asks how much the answer can change if only
low-order data are known. Here Theorem A rounds all tasks at once,
B allocates whole readings and C bounds the cost of losing symmetry.
Even exact rounding of the shared optimum can change the
private benchmark (page~8).
\clearpage
\sect{Risk and gain}{One measurement, several losses}\label{sec:budget}
Let $H=\R^m$ with its Euclidean metric, $1\le k\le m$, and let
$\pr_k$ denote its rank-$k$ orthogonal projectors. A task $v$ has
a finite list $\mathcal T_v$ of real tensors on $H$, each of degree
$1\le d(T)\le D$. Distinct tensors in a list contribute separate
energies. Allow known constant losses $b_v\ge0$. With task weights
$w_v\ge0$ summing to one, put
\[
 f_T(X)=\langle T,X^{\otimes d(T)}T\rangle,\quad
 F_v(X)=\sum_{T\in\mathcal T_v} f_T(X),\quad
 F(X)=\sum_v w_v F_v(X).
\]
Our task risk is $R_v(P)=b_v+F_v(I)-F_v(P)$. Since $P$ is an
orthogonal projector, $f_T(P)=\norm{P^{\otimes d(T)}T}_F^2$.
For fractional $X$ we always use the polynomial above, without
squaring the operator again. Set
\[
 G=\max_{P\in\pr_k} F(P),\qquad g_v=\max_{P\in\pr_k} F_v(P).
\]
The weighted risk and sharing price of \cite[Eq.~(1)]{tg} become
\begin{equation}\label{eq:price}
 \boxed{E^*=\sum_v w_v b_v+F(I)-G,\qquad
 \Gamma=E^*-I^*
       =\sum_v w_v g_v-G.}
\end{equation}
Here $I^*=\sum_v w_v\min_{P\in\pr_k}R_v(P)$. Compactness gives all
extrema. Since each $g_v-F_v(P)$ is nonnegative, zero price means
one projector maximizes every positive-weight task. Rounding
$F$ alone need not preserve the values $g_v$.

\lead{Where the model comes from.}
Let $Z\sim N(0,I_m)$ and predict vector polynomial responses from
$PZ$ under squared loss. Identify normalized symmetric coefficient
tensors with the orthonormal Hermite basis by matching multiplicities.
The generating function $\exp(\langle t,Z\rangle-\norm{t}^2/2)$
shows rotation equivariance by rotating $t,Z$ together. In a basis
diagonalizing $P$, conditioning removes every term using a hidden
coordinate. Hence the degree-$d$ tensor is projected by $P^{\otimes d}$.
Orthogonality gives \eqref{eq:price} for optimal private decoders.

Ordered tensors arise for distinct independent standard normal
signals $X_1,\ldots,X_d$ observed through the same $P$. For target
$\langle T,X_1\otimes\cdots\otimes X_d\rangle$ independence makes
the conditional mean the corresponding product with each $PX_j$.
Identity covariance gives the isometry by multiplying second
moments. Interchanging signals can change the prediction.

\clearpage
\sect{Disk rounding}{One rounding law for many objectives}\label{sec:disk}
The Fantope $\F_k=\{X=X^\top:0\preceq X\preceq I,\ \tr X=k\}$
is the fractional domain. The positive results concern tensors
invariant under all slot permutations. The degree cap is fixed
before choosing the law.

\begin{principal}[Simultaneous rounding]\label{mf:round}
For every $X\in\F_k$ there is a finitely supported law on $\pr_k$
depending only on $X,D$ and choices of bases, with
\[
 \E P=X,\qquad
 \E f_T(P)\ge f_T(X)
 \quad\text{for every symmetric $T$ of degree at most $D$}.
\]
In particular $\max_{\F_k}F=G$ for symmetric lists. One deterministic
projector attains at least the starting weighted gain for any fixed
choice of weights.
\end{principal}

The assertion about all tensors concerns expectations. For example,
with $X=I/2$ no single rank-one projector dominates $X$ on all
linear forms. Its kernel contains a unit vector of zero gain.
Linearity converts the simultaneous assertion into a deterministic
one only after choosing the objective.

\subsection{A mean-preserving step}
In an eigenbasis of the current contraction choose any two eigenvalues
strictly between zero and one, with sum $2t$. Fix all other entries.
The feasible two by two block at this trace is
\[
 tI+xZ+yS,\quad Z=\begin{pmatrix}1&0\\0&-1\end{pmatrix},
 \quad S=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
 x^2+y^2\le R^2,\quad R=\min(t,1-t).
\]
Its eigenvalues are $t\pm\sqrt{x^2+y^2}$. The starting point $z$
is interior. At the boundary at least one eigenvalue is integral.

\begin{lemma}[Finite disk rule]\label{lem:rule}
For $D\ge1$ and each interior $z$ there exists a law on $D+1$
boundary points with mean $z$ whose expectation dominates evaluation
at $z$ for every polynomial of degree at most $D$ with nonnegative
Laplacian on the disk. No smaller support works for this class.
\end{lemma}
\begin{proof}
Rescale to the unit disk and take $|z|<1$. We give the circle
quadrature \cite{szego} explicitly for this center. Put
\[
 Q(w)=w^D(w-z)-(1-\bar z w).
\]
On $w=e^{i\theta}$ the phase of $w^D(w-z)/(1-\bar z w)$ has derivative
$D+(1-|z|^2)/|w-z|^2>0$ by logarithmic differentiation. The numerator
winds $D+1$ times around zero and the denominator does not wind.
Thus $Q$ has $D+1$ distinct roots $\zeta$ on the circle.
\clearpage
At each root, $Q'(\zeta)(\zeta-z)=D|\zeta-z|^2+1-|z|^2$.
Lagrange interpolation at $z$ therefore has positive weights
\[
 a_\zeta=\frac{Q(z)}{(z-\zeta)Q'(\zeta)}
 =\frac{1-|z|^2}{D|\zeta-z|^2+1-|z|^2},\qquad
 \sum_{\zeta}a_\zeta\zeta^j=z^j\quad(0\le j\le D).
\]
The cases $j=0,1$ give total mass one and the mean.
For a real polynomial $p$ in two coordinates the circle restriction
has only frequencies $-D,\ldots,D$ if $\deg p\le D$. Extend it
harmonically by replacing positive modes by $w^j$ and negative ones
by their conjugates. The extension $h$ satisfies
$h(z)=\sum_\zeta a_\zeta p(\zeta)$. If $\Delta p\ge0$, the function
$p-h+\epsilon(|w|^2-1)$ has strictly positive Laplacian for
$\epsilon>0$ and vanishes on the boundary. Its maximum cannot be
interior. Letting $\epsilon$ decrease to zero gives $p\le h$.

Both signs of a harmonic polynomial must give equality. With at most
$D$ nodes, take the product of $w-\zeta$ over those nodes. Its real
and imaginary parts are harmonic and vanish at every node, yet the
product is nonzero at $z$. This contradiction proves minimality.
\end{proof}

\subsection{Where symmetry enters}
Extend $Z,S$ by zero off the chosen plane. For each ordered pair
$i\ne j$ of tensor slots differentiate $f_T$ twice on the disk.
The two differentiated slots carry $Z,Z$ or $S,S$. All other slots
carry the current contraction. At this evaluation point apply
$X^{1/2}$ on these other slots of $T$, then fix their indices and
restrict slots $i,j$ to the plane. Each resulting two by two slice
$B$ contributes to the Laplacian
\begin{equation}\label{eq:slice}
 \tr(B^\top ZBZ)+\tr(B^\top SBS)
 =(\tr B)^2-(B_{12}-B_{21})^2.
\end{equation}
This follows by expanding the four entries. Summing over slices
and ordered pairs gives exactly $\Delta f_T$, since each factor
of the product is affine. For a symmetric tensor every slice is
symmetric. The linear case has zero Laplacian.

\begin{proof}[Proof of Theorem~\ref{mf:round}]
Apply Lemma~\ref{lem:rule} to the current disk. The expected matrix
is unchanged and every symmetric tensor gain increases weakly in
conditional expectation by \eqref{eq:slice}. Repeat at every branch,
using only the current matrix to select fractional eigenvectors.
An integer trace excludes a final unpaired fraction. Each step removes
one or more fractions, so the depth is at most $m-1$. Iterated
expectation yields the claim. Every projector is feasible in the
Fantope, and a largest weighted gain in the support is at least its
average. This proves equality of the two maxima.
\end{proof}

\lead{Computational content.}
For one objective keep the child of largest $F$. Its value is
at least the parent value. This takes at most $(m-1)(D+1)$
evaluations. For Theorem C use $F+(c/8)\tr X^2$ instead.
This count assumes the quadrature nodes and a given $X$.
It excludes optimizing the nonconvex objective over the Fantope
and computing the local rank curves in the next section.

\clearpage
\sect{Allocation}{When whole readings suffice}\label{sec:alloc}
Let $H=\bigoplus_{b=1}^a H_b$ be an orthogonal decomposition with
projectors $\Pi_b$. Assume the pooled gain is represented by a sum
of symmetric tensor gains, each tensor contained in $H_b^{\otimes d}$
for some $b$. Weights may be absorbed by multiplying tensors by
their square roots. Write $F_b$ for the resulting local gain and
$G_b(r)$ for its maximum on rank-$r$ projectors in $H_b$.

\begin{principal}[Integer allocation]\label{mf:allocate}
Under the stated block hypothesis,
\[
 \boxed{G=\max_{\substack{\sum_b r_b=k\\
                    r_b\in\{0,\ldots,\dim H_b\}}}
                    \sum_b G_b(r_b).}
\]
A direct sum of maximizing local projectors at optimal ranks attains
the global optimum. No concavity of the rank curves is required.
\end{principal}
\begin{proof}
Given any rank-$k$ projector $P$, let $X_b$ be its compression to
$H_b$. These are positive contractions of total trace $k$ and
$F(P)=\sum_b F_b(X_b)$. The compressions need not be projectors.
Use the disk step of Theorem~\ref{mf:round} in any block with two fractions. This
preserves all matrices in expectation and weakly increases expected
gain, even if the local trace is nonintegral.

If fractions remain in distinct blocks, increase one eigenvalue by
$z$ and decrease the other by $z$ on the full feasible interval.
Choose the two endpoints randomly with mean displacement zero.
In an eigenbasis each tensor polynomial is a sum of monomials in
eigenvalues with squared tensor entries as coefficients. Hence each
local gain is convex in one eigenvalue on $[0,1]$. Their sum is
convex along this exchange. The conditional expected gain cannot
decrease. Again the number of fractional eigenvalues falls. Final
projectors have total rank $k$ and a best branch attains the bound.
Conversely any integer allocation is feasible by taking a direct sum.
\end{proof}

\lead{The pooling condition can be checked after summing.}
For each degree let $B_d=\sum_{v,T:\,d(T)=d}w_v TT^\top$ with
tensors viewed as columns. For symmetric lists it suffices that
\[
 B_d=\sum_b\Pi_b^{\otimes d} B_d\Pi_b^{\otimes d}.
\]
Indeed the positive diagonal blocks have spectral decompositions
inside symmetric tensor spaces, which give the required local lists.
An individual task need not split in this way. Conversely, a diagonal
one-slot Gram is insufficient. The mixed tensor on page one has
diagonal one-slot Gram, zero gain along either coordinate and positive
gain on the bisector.

\clearpage
\subsection{An example with a strict allocation decision}
Two instruments each report two normalized quadratic features of a
standard normal vector in $\R^4$. A direction $u$ means the response
$((u^\top X)^2-1)/\sqrt2$, represented by $u^{\otimes2}$. Scores
are separate squared errors. The entries below are the contributions
to pooled energy, including task weights.
\begin{center}
\begin{tabular}{lcc}
\toprule
 & First plane & Second plane\\
\midrule
Instrument 1 & $e_1$ & $e_3$\\
Instrument 2 & $e_2$ & $(e_3+\sqrt3 e_4)/2$\\
Weight per entry & $2/5$ & $1/10$\\
\bottomrule
\end{tabular}
\end{center}
The first plane earns $2/5$ at rank one by maximizing
$(2/5)(\cos^4 x+\sin^4 x)$. In the second plane put
$z=\cos(2x-\pi/3)$. The sum of the two fourth powers is
$9/8-(1-z)^2/4$, so its best rank-one gain is $9/80$.
Each plane earns its full weight at rank two.
\begin{center}
\begin{tabular}{cccc}
\toprule
Ranks & Retained gain & Shared loss & Measurement\\
\midrule
$(0,2)$ & $1/5$ & $4/5$ & second plane\\
$(1,1)$ & $41/80$ & $39/80$ & best line in each\\
$(2,0)$ & $\mathbf{4/5}$ & $\mathbf{1/5}$ & first plane\\
\bottomrule
\end{tabular}
\end{center}
Theorem B rules out a better tilted plane. Both instruments are
privately exact at rank two. The full error $1/5$ is the price of
sharing. For clarity, the displayed entry weights can be implemented
with equal task weights and within-task coordinate energies $4/5,1/5$.

\lead{Why taking the largest next gain can fail.}
Three equal quadratic directions at angles $0,\pi/3,2\pi/3$ in a
plane earn average gain $3/8$ on every line. Expand
$\cos^4 x=(3+4\cos 2x+\cos 4x)/8$ and sum the harmonics.
Give this plane weight $2/3$ and a separate line weight $1/3$.
Greedy selection earns $1/3+1/4=7/12$ at rank two. Taking the
whole plane earns $2/3$.

\lead{Cost of allocation.}
Let $V_{b,j}$ be the maximum gain from the first $b$ blocks with
$j$ readings. Start from $V_{0,0}=0$ with other states infeasible.
Conditioning on the final rank gives
$V_{b,j}=\max_r(V_{b-1,j-r}+G_b(r))$ over feasible $r$.
This costs $O(ak^2)$ operations after the local curves are known.
The local continuous optimizations may still be difficult.

\clearpage
\sect{Ordered tensors}{The price of losing slot symmetry}\label{sec:ordered}
Let $S_{ij}$ swap slots $i,j$ and let $A_{ij}=(I-S_{ij})/2$.
Use the ordered-pair convention
\[
 c_T=2\sum_{i\ne j}\norm{A_{ij}T}_F^2,\qquad
 c_v=\sum_{T\in\mathcal T_v}c_T,\qquad c=\sum_v w_v c_v.
\]
For $X\in\F_k$ its fractionality is
$\defect(X)=\tr(X-X^2)=\sum_j\lambda_j(1-\lambda_j)$.

\begin{principal}[Sharp rounding penalty]\label{mf:ordered}
For $D\ge2$ the same law as in Theorem~\ref{mf:round} can be chosen to satisfy,
simultaneously for all ordered tensors of degree at most $D$,
\[
 \boxed{\E f_T(P)\ge f_T(X)-\tfrac18 c_T\defect(X).}
\]
Thus some deterministic projector has weighted gain at least
$F(X)-c\defect(X)/8$. The coefficient $1/8$ is best possible even
for one real matrix and one reading. Moreover
$|\Gamma-\widehat\Gamma|\le ck(1-k/m)/8$ with sharp constant,
where the hat relaxes both shared and private measurements
(Section~\ref{sec:cert}). Sharpness is universal across instances.
Always cap the price bound by total weighted task energy, since
both prices lie between zero and this energy.
\end{principal}
\begin{proof}
For a fixed ordered pair, the negative square in \eqref{eq:slice}
is twice the squared norm of the antisymmetric part of the slice.
Taking the antisymmetric part commutes with applying the common plane
restriction on the two selected slots and with the contractions on
all other slots. Those operations have norm at most one. Summing
over all slices and ordered pairs gives $\Delta f_T\ge-c_T$.
On a disk the variable part of $\tr X^2$ is $2(x^2+y^2)$, with
Laplacian eight. Thus the polynomial
\[
 f_T(X)+\frac{c_T}{8}\tr X^2
\]
has nonnegative Laplacian. Its degree is at most $D$. Apply precisely
the finite rule of Theorem A at each node to this polynomial. At
every leaf $\tr P^2=k$, proving the inequality. Sum and choose a
best leaf for the deterministic conclusion.

For sharpness take $T=(e_1\otimes e_2-e_2\otimes e_1)/\sqrt2$.
Then $f_T(X)=\det X$ for a symmetric two by two matrix and
$c_T=4$. At $X=I/2$ the gain is $1/4$ and the fractionality is
$1/2$. Every rank-one projector has zero gain. This forces $1/8$.
\end{proof}

\lead{The relaxation gap.}
Writing $\widehat G=\max_{\F_k}F$, it follows that
$0\le\widehat G-G\le ck(1-k/m)/8$, since
$\tr X^2\ge k^2/m$. For degree one the penalty vanishes identically.

\clearpage
\sect{Certificates}{From gains to optimal risk and sharing price}\label{sec:cert}
If $L\le G\le U$ and $l_v\le g_v\le u_v$, the feasible intervals
from \eqref{eq:price} are
\[
 \begin{split}
 \bar b+F(I)-U&\le E^*\le \bar b+F(I)-L,\\
 \left[\sum_v w_v l_v-U\right]_+
 &\le\Gamma\le\sum_v w_v u_v-L ,
 \end{split}
 \qquad \bar b=\sum_v w_v b_v.
\]
Any certified bound above the global fractional maximum bounds
the gain above. A feasible projector bounds it below. A local
fractional value supplies only the lower estimate in Theorem C.

\lead{A sharper comparison when both problems are relaxed.}
Define $\widehat g_v$ analogously to $\widehat G$ and
$\widehat\Gamma=\sum_v w_v\widehat g_v-\widehat G$.
Apply the preceding relaxation gap to each shared and private
optimization. Both $\widehat G-G$ and
$\sum_v w_v(\widehat g_v-g_v)$ lie in $[0,ck(1-k/m)/8]$.
Their difference therefore gives
\[
 |\Gamma-\widehat\Gamma|\le ck(1-k/m)/8.
\]
This price bound is also sharp. Give equal weights to the linear
task $e_1$ and the unit oriented area in Theorem C. At rank one their
private gains are $1,0$ and their relaxed gains are $1,1/4$.
For a trace-one contraction with $X_{11}=x$, pooled gain is
$(x+\det X)/2\le (2x-x^2)/2\le1/2$, attained by observing $e_1$.
Thus $G=\widehat G=1/2$, yet $\Gamma=0$ and
$\widehat\Gamma=1/8$. Here $c=2$ and $k(1-k/m)=1/2$.

For the opposite sign take two equally weighted lists, each
containing the same unit area and one linear term $e_j$, $j=1,2$.
Each private gain $X_{jj}+\det X$ has maximum one even after
relaxation since $x+x(1-x)\le1$. The pooled gain $1/2+\det X$
rises from $1/2$ to $3/4$ at $I/2$. Thus
$\Gamma-\widehat\Gamma=1/4$ attains the bound with $c=4$.

\lead{A block-sensitive bound for ordered tensors.}
Suppose the lists after pooling and scaling are block supported
as in Theorem B, now allowing order dependence. Let $c_b'$ denote
the sum of their $c_T$ inside block $b$, and let $J_k$ denote the
best integer allocation of the true local gains. For a maximizing
projector with compressions $X_b$,
\[
 0\le G-J_k\le \frac18\sum_b c_b'\tr(X_b-X_b^2)
 \le\frac{\max_b c_b'}8 k(1-k/m).
\]
Indeed use $\sum_b(F_b(X_b)+(c_b'/8)\tr X_b^2)$ in the allocation
proof. It increases in conditional expectation within blocks and
is convex along each between-block exchange. Each final local
projector has expected trace $\tr X_b$ by the mean-preserving steps.
Subtract the expected correction. The last inequality follows by
Cauchy--Schwarz on the combined list of compression eigenvalues.

\lead{When pooling can be used.}
Apply Theorem B to each private problem only after verifying its
own block decomposition. Cancellation after pooling may leave
cross terms in a private objective. For a uniform two-sided risk
approximation, use the infimum comparison in \cite{tg} or Appendix E.2 of the supplement.

\clearpage
\markboth{Prices and integer ranks}{Prices and integer ranks}

\section*{What a price per reading can certify}
Theorem~\ref{mf:allocate} chooses a whole number of readings in every
block. A laboratory might instead charge for the average number
over repeated runs. How much does that change the answer?

\lead{A sharp bound for an integer budget.}
Write $G(k)$ for the pooled optimum in Theorem~\ref{mf:allocate}.
Let $\widehat G_b$ be the least concave majorant of the points
$(r,G_b(r))$ on the full rank interval. Put
\[
 D(k)=\min_{p\ge0}\left\{pk+\sum_b\max_r(G_b(r)-pr)\right\}.
\]
If a public draw specifies a projector before the input arrives
and only its mean rank is bounded by $k$, the best expected gain
is $D(k)$. At integer $k$,
\[
 \boxed{0\le D(k)-G(k)\le
       \max_{b,\,j\ \mathrm{integer}}\{\widehat G_b(j)-G_b(j)\}.}
\]
The right side concerns the worst single block. This uses the
classical linear relaxation of a
\href{https://orsj.org/wp-content/or-archives50/pdf/e_mag/Vol.21_01_059.pdf}{multiple-choice knapsack problem}
(Ibaraki et al., 1978) after Theorem~\ref{mf:allocate} has reduced
the tensor problem to whole ranks.

\lead{Why one block suffices.}
For each realized rank, Theorem~\ref{mf:allocate} permits replacement
by a direct sum without loss. Write $x_{br}$ for the probability of
rank $r$ in block $b$. The marginals specify the expected gain and
rank and can be realized by independent draws. Maximize
$\sum_{b,r}x_{br}G_b(r)$ subject to nonnegativity, each block sum
one and $\sum_{b,r}rx_{br}\le k$. Dualizing the last constraint
and eliminating the block multipliers gives $D(k)$ by finite
linear programming duality.

An extreme optimum uses at most $a+1$ positive entries, since
more columns are linearly dependent on the active rows. A slack
constraint permits only $a$. Thus at most one block mixes two ranks,
and then the budget binds. Its mean $j$ is integral after subtracting
the other ranks. Fix this block at $j$. Only its gain falls, by at
most the displayed amount. The lower bound uses a constant draw.
\hfill$\square$

\lead{Equality.}
Use just the three quadratic directions on page~6. Their average
gains at ranks $0,1,2$ are $0,3/8,1$. With $k=1$ the draw using
ranks zero and two equally gains $1/2$, the upper envelope at one.
Each private gain is already one. Thus the shared risk and $\Gamma$
both fall from $5/8$ to $1/2$. A draw of fixed rank one cannot make
this improvement, even though its mean rank is the same.

\clearpage
\sect{Context}{Connections and limits}
\lead{Symmetric low-rank approximation.}
For a single symmetric tensor, Jacobi \cite{jacobi} and gradient
methods \cite{tucker} seek a common projection. See \cite{skew}
for antisymmetric tensors. At rank one and a common degree, Banach's
theorem \cite{banach} already gives equality of the two optima.
Indeed $X$ is a mixture of unit projectors. Expanding its tensor
power averages the squared norm of the list of multilinear forms
on independent unit directions. Pair this weighted list with a
unit vector. Banach's theorem bounds the scalar form by its
diagonal norm. Maximizing over that vector proves the comparison.
Theorem A handles mixed degrees and higher ranks with one law for
all objectives. Even for rank one, optimizing a symmetric cubic
includes computing its spectral norm, an NP-hard problem
\cite[Theorem~10.2]{hard}.

\lead{Rounding and harmonic averages.}
The Fantope is a standard relaxation \cite{fan}. Exchange rounding
\cite{pipage} uses one-dimensional curvature. Our disk rule uses
Szeg\H{o} quadrature \cite{szego}. Finite cubature \cite{cubature}
also gives existence. Harmonic measure itself works at every degree
if finite support is unnecessary. The tensor input is \eqref{eq:slice},
whose negative term gives the coefficient in Theorem C.
Gaussian reduction \cite{ridge} motivates Section~\ref{sec:budget}.

\clearpage
\setcounter{section}{0}\setcounter{equation}{0}
\renewcommand{\theHsection}{tech.\arabic{section}}
\renewcommand{\theHequation}{tech.\arabic{equation}}
\renewcommand{\theHsubsection}{\theHsection.\arabic{subsection}}
\renewcommand{\theHtheorem}{\theHsection.\arabic{theorem}}

\fancypagestyle{techfirst}{\fancyhf{}
\fancyhead[L]{\footnotesize\sffamily\bfseries\color{greenblue}T1\quad / \quad TECHNICAL APPENDICES}
\fancyhead[R]{\footnotesize\sffamily\bfseries\color{greenblue}1 OF 8}
\fancyfoot[R]{\small\sffamily\bfseries\color{ink}\thepage}
\renewcommand{\headrulewidth}{.35pt}}
\thispagestyle{techfirst}
\noindent{\LARGE\bfseries\color{ink}Tensor Geometry of Multitask Representation\par}
\vspace{3pt}
\noindent{\Large\bfseries\color{ink}Technical appendices on loss, observation and realizability\par}
\vspace{4pt}
\noindent{\large\color{ink}Zhongpai Gao\hfill\small\sffamily\href{https://gaozhongpai.github.io/TensorGeometry/}{gaozhongpai.github.io/TensorGeometry/}\par}
\medskip
\noindent\textbf{Abstract.}
These appendices place the projection problem of the main article
in a larger class of protocols. Section~\ref{sec:lift} separates
missing information from restricted prediction under Bregman losses.
Sections~\ref{sec:bounds} onward bound the joint optimum by curvature
or by covering attainable outputs. Arbitrary accuracy can require
exponential work. Appendices~\ref{sec:jointprice}--\ref{sec:red}
treat shared projections and dependent inputs. Theorems A--C
are proved independently in the article. The accompanying README
lists the commands and records for each group of finite checks.

\sect{Introduction}{What does sharing cost?}
A regression model predicts $x+y$ from two independent standard normal features. Its encoder keeps only $x$ and its prediction head returns
$x/2$. The mean squared error is $1+1/4$. A better head can return $x$ and remove the $1/4$. No head seeing only $x$ can recover the missing $y$.
\par With several tasks, the encoder or the head weights may be shared. We must specify which choices each task can change before assigning a
cost to sharing.
\lead{Fix the action before comparing losses.}
Use the common decision of \cite[Eq.~(1)]{tg}. A protocol
$a\in\cA(\mathbf b)$ specifies the messages $M_v^a$, predictions
$g_v^a$ and any shared training constraints. For a monotone aggregate
$\rho$ and finite nonnegative risks, write
\[
 R_v(a)=\E\,\ell_v(Y_v,g_v^a(M_v^a)),\qquad r_v=\inf_a R_v(a),
\]
\[
 E^*_\rho=\inf_a\rho(R(a)),\qquad I^*_\rho=\rho(r),\qquad
 \Gamma_\rho=E^*_\rho-I^*_\rho .
\]
Use the same nonempty action set for every infimum. We omit $\rho$
for the fixed weighted mean. A private decoder may be optimized
inside $R_v$ only if those choices can coexist.

\lead{Three tests for the projection model.}
First check whether the actual losses equal the proposed tensor
losses, including any offsets (Appendix~\ref{sec:red}). Then check
slot symmetry and the pooled block structure (Appendix~\ref{sec:many}).
Finally compare shared and private optima under the same relaxation.
Theorem C of the main paper gives a sharp bound on the difference
between the two relaxation errors. A shared optimizer alone cannot
supply the second error.

\clearpage
\subsection{Two tasks built from the same information}
Let $U,V$ be independent fair signs. We use the same two hidden variables in both examples. What changes is the target and the operation allowed before transmission.

\begin{center}
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}p{.23\linewidth}p{.32\linewidth}p{.36\linewidth}@{}}
\toprule
 & Dynamic scene & Video question answering\\
\midrule
Observation & Ray, camera and time & Frames, question and prefix\\
Shared variables & Motion, shape and color & Feature map and output head\\
Scored prediction & Rendered RGB & Answer probabilities\\
Cost of a mistake & Mean squared error & Extra bits of log loss\\
\bottomrule
\end{tabular}
\end{center}

\lead{Linear measurement or finite message?}
In a linear version of the camera example in \cite[Applications, Section~9]{tg}, the centered
colors are $A(U,V)^\top$ with
\[
 A=\tfrac18\begin{pmatrix}2&1\\1&2\end{pmatrix},\qquad
 A^\top A/2=\tfrac1{128}\begin{pmatrix}5&4\\4&5\end{pmatrix}.
\]
The video question asks for $UV$. We fix a linear measurement and
linear camera decoders. Discarding a unit direction $h$ costs
$\norm{Ah}^2/2$ by identity covariance. Thus measuring $U$ costs
$5/128$, whereas $U+V$ is optimal at $1/128$ by the smaller
eigenvalue. The latter also determines $UV$ by testing for zero.

\lead{Why restrict the camera decoder?}
The scalar $U+2V$ distinguishes all four states. With a lookup
table the two camera errors vanish. With linear decoding the
discarded direction is $(2,-1)/\sqrt5$ and the loss is $9/640$.
A bit budget, a real measurement and a restriction on the decoder
therefore define different decision problems.

\subsection{A short route through the paper}
\lead{To understand the common loss,} start with Theorem~\ref{thm:lift}. Its first term measures what the available observations cannot reveal. Its second term measures the cost of a restricted predictor. Proposition~\ref{prop:general} extends the split to other losses.

\lead{To bound a model you can fit,} read the one-dimensional construction in Section~\ref{sec:bounds}, then the two examples in Section~\ref{sec:examples}. Theorem~\ref{thm:shared} gives the general calculation. Corollary~\ref{cor:endpoints} treats several receivers whose worst loss matters.

\lead{For applications,} Sections~\ref{sec:fit}--\ref{sec:head} treat rays and language model outputs. Sections~\ref{tech:sec:budget}--\ref{sec:task} connect training, attainable outputs and task error. For sharp bounds from partial tensor data, see T2 on shared indices.

\clearpage
\subsection{Prior work and scope of the claims}
The planar cost in arithmetic tensor geometry \cite{atg} assigns a fully shared index the semiperimeter of its point set times its bit weight. Our fractional version follows from ordinary network cuts. We use neither the arithmetic approximation model nor its number-theoretic conclusions. The word \emph{tensor} here refers to arrays indexed by states, receivers, output coordinates and, for log loss, a scale. A mode unfolding gives the Gram matrices used below. No tensor-rank lower bound for unrestricted neural networks is assumed.

Conditional means and KL centroids are standard in Bregman clustering \cite{banerjee}. Log loss in source coding is closely tied to conditional entropy \cite{courtade}. Integral relations between relative entropy and quadratic divergences are classical \cite{nishiyama}. Rational quadrature for logarithms has also been studied in matrix optimization \cite{fawzi}. The fixed square-root estimate below uses elementary divergence comparison and a finite-space entropy--variance bound, related to \cite{sason,diaconis,ordentlich}. The spectral relaxation of discrete clustering predates this work \cite{zha}. Our focus is the simultaneous constraint on all the readouts, including the nonoptimal predictions of a restricted head, and the effect of this constraint on the infimum.

Our rendering equations use emission and absorption as in radiance fields \cite{nerf}. The distinction between continuous volume rendering and Gaussian rasterization matters \cite{talegaonkar}. With identical transmittance the extremal column patterns have the two levels familiar from local differential privacy \cite{kairouz}. Column maxima also appear in maximal leakage \cite{issa}. We distinguish that static analogy from pointwise density ratios under different cumulative attenuation. We give explicit Gaussian realizations of the relevant boundary for three rays.

Row shifts of logits, simplex configurations and attention regularity have precedents in \cite{yang,lu,castin}. The cycle formula in Section~\ref{sec:head} is an application of classical graph potentials and max algebra \cite{karp,sergeev}. We make no priority claim for these tools or for the individual scalar inequalities.

The Hessian decomposition is the standard generalized Gauss--Newton decomposition \cite{martens}. Our bounds use quadratic convex underestimators in the tradition of $\alpha$BB \cite{abb}, subdivision along eigenvectors \cite{luqcqp} and the conditional-gradient gap \cite{jaggi}. We combine these tools with a bound on the unsplit spectrum and a shared readout block. The resulting interval and its assumptions are the objects to compare across the two applications.

\lead{Scope of the supplement.}
The abstract results concern observations, decisions and feasible predictions. The loss split applies to Bregman prediction under the conditions of Proposition~\ref{prop:general}. The curvature calculation only needs smooth nonnegative endpoint costs with certified bounds, even when they admit no probability interpretation. The two applications below illustrate what must be proved about an actual interface. Neither application is a premise of the general theory.
\sect{One constrained distance}{One constrained distance for two losses}\label{sec:lift}

Think of the input as a complete record and the message as what survives a budget. A decoder can fail for either of two reasons. Different records may become indistinguishable, or the decoder may fail to fit the best prediction for a message it can see. We first give these two errors a common unit within each application.

Let $\Omega$ be finite with $\pi_\omega>0$. A task $v$ has weight $w_v\ge0$ and in the first two examples is either a vector response $y_v(\omega)$ or a finite answer with posterior $p_v(\omega)$. Known camera parameters, question identities and permitted prefixes are included in the task or the observed state. A protocol $a$ supplies a message $M_v$ at each receiver and a prediction $g_v(M_v)$ or $q_v(M_v)$, with all training and sharing restrictions imposed jointly. Start with deterministic protocols. Independent seeds may be included in the state with the same true posterior. We require $Y_v\perp M_v\mid\omega$ for the answer variables. Side information must be included before testing this condition.

For the weighted sum of these risks, write $D^*(\mathbf b)=E^*_\rho(\mathbf b)$ explicitly as
\begin{equation}\label{eq:risk}
 D^*(\mathbf b)=\inf_{a\in\cA(\mathbf b)}\left[
 \sum_{v\in S}w_v\E\norm{y_v-g_v}^2+
 \sum_{v\in V}w_v\E\KL_2(p_v\Vert q_v)\right].
\end{equation}
Here $S,V$ denote the two task types. The first term is squared RMSE under the chosen normalization. For the second, the target in the general problem is the posterior vector and the loss is KL in bits, equivalently expected log loss above full-information Bayes risk. Mixed objectives require explicit exchange weights. Setting either set empty gives its own application.

\subsection{A quadratic representation with a shared prediction}
For a color coordinate, we can subtract two intensities and square the difference. For a probability, the same numerical error can carry very different penalties near zero and near one. We will compare a family of transformed probabilities. Each scale $s$ emphasizes a different part of the probability range. One prediction must supply the whole family.

Put $f_s(x)=1/(s+x)$ for $s>0$. For each probability coordinate $p=p_{vj}(\omega)$ define the weight
\[
 d\mu_{vj}(\omega,s)=w_v\pi_\omega s(s+p)\,ds/\ln 2.
\]
Use the corresponding weighted $L^2$ spaces together with the ordinary weighted scene coordinates in an orthogonal direct sum $\cH$. The target $U$ contains $y_v$ and $f_s(p)-f_s(1)$. The prediction $Z_a$ contains $g_v$ and $f_s(q_{vj})-f_s(1)$. The anchor at 1 ensures square integrability at infinity. Zero-weight tasks are omitted. This geometry depends on the true experiment. It does not make KL a symmetric distance between arbitrary distributions.

\begin{theorem}[Simultaneous distance and realizability]\label{thm:lift}
Let $P_a$ project onto the direct sum of functions measurable in $M_v$ at each coordinate and scale, with the weights above. For linear scene readouts one may instead project onto the ambient linear feature span containing the predictors and constants. Then
\begin{equation}\label{eq:lift}
\boxed{\displaystyle D^*(\mathbf b)=\inf_{a\in\cA(\mathbf b)}
 \big\{\norm{(I-P_a)U}_{\cH}^2+\norm{P_aU-Z_a}_{\cH}^2\big\}.}
\end{equation}
The first term is the loss forced by observation or the ambient span. The second measures the distance of its best readout to the actual prediction. The same $a$ and the same normalized probability vector must generate every scale. An impossible positive-probability answer incurs infinite loss.
\end{theorem}
\begin{proof}
For $p,q\in[0,1]$ the scalar identity is
\begin{equation}\label{eq:breg}
 p\ln(p/q)-p+q=\int_0^\infty
 \frac{s(p-q)^2}{(s+p)(s+q)^2}\,ds .
\end{equation}
For positive arguments, integrate $x/(1+s)-x/(x+s)$ between zero and a finite cutoff and let the cutoff tend to infinity to obtain $x\ln x$. Subtract its tangent at $q$ under the integral. The linear terms cancel and the remainder is the integrand displayed above. Differentiation is justified near any positive $q$ by an integrable bound, constant at zero and $O(s^{-2})$ at infinity. At $p=0<q$ the integral is $q$. At $q=0<p$ it diverges at zero. For $p=q=0$ set the remainder to zero. Taking $q=1$ also verifies that $U$ has finite norm.

Summing over classes cancels $-p+q$. The integrand equals $s(s+p)(f_s(p)-f_s(q))^2$, so the actual risk is $\norm{U-Z_a}^2$. In a message cell, the least-squares center of $f_s(p)$ with weights proportional to $s+p$ is $1/(s+\bar p)$, where $\bar p=\E[p\mid M_v]$. The anchor subtracts the same constant on each cell. Thus the entire projected family comes from one posterior, even at zero coordinates. The scene center is its conditional mean or linear projection. Since $P_aZ_a=Z_a$, Pythagoras proves the claim for every finite-risk protocol. Infinite losses follow from \eqref{eq:breg}.
\end{proof}

For a video task, applying \eqref{eq:breg} to each term gives exactly
\begin{equation}\label{eq:obs}
 H_2(Y\mid M)-H_2(Y\mid\omega)+\E\KL_2(\bar p\Vert q).
\end{equation}
Indeed, condition the difference of the expected log scores on $M$. For scene tasks the analogous identity adds squared fitting error to conditional variance. If a nonlinear renderer has no information restriction, take $P_a=I$. The entire cost then lies in realizability. A comparison that gives each scale an independent head is a relaxation.

\lead{A strict cost of sharing.}
Take $p=(0.9,0.1)$ and allow exactly two predictions, $(0.8,0.2)$ and $(0.98,0.02)$. Divide each summed integrand in \eqref{eq:breg} by $s$ and let $s$ decrease to zero. The limits $\sum_j(p_j-q_j)^2/(p_jq_j^2)$ are smaller for the first prediction (less than 3 versus greater than 100). Multiply instead by $s^2$ and let $s$ tend to infinity. The limits are $0.02$ and $0.0128$. By continuity each prediction is strictly worse on a positive-length interval. Integrating the smaller value at every scale gives a strict underestimate of both attainable losses.

\begin{cor}[A common lower certificate]\label{cor:support}
Let $\mathcal Z$ be the nonempty set of all finite-risk predictions in the lifted space at the given budgets and $h_{\mathcal Z}(v)=\sup_{Z\in\mathcal Z}\langle v,Z\rangle$. Every test $v\in\cH$ gives
\[
 2\langle v,U\rangle-\norm v^2-2h_{\mathcal Z}(v)
 \le D^*(\mathbf b)\le \norm{U-Z_0}^2,\qquad Z_0\in\mathcal Z .
\]
The supremum on the left equals the squared distance to the closed convex hull of $\mathcal Z$. In particular, the bounds agree if $v=U-Z_0$ supports that hull at a feasible $Z_0$.
\end{cor}
\begin{proof}
Expand $\norm{U-Z-v}^2\ge0$. The support function is unchanged by closed convexification. A distance-minimizing sequence in the closed convex hull is Cauchy by the parallelogram identity applied to pairs and their feasible midpoints. Its limit $Z_*$ belongs to the hull. Differentiating squared distance along every segment from $Z_*$ gives $\langle U-Z_*,Z-Z_*\rangle\le0$. Substitution of $v=U-Z_*$ attains the hull distance.
\end{proof}
This separates a lower certificate from a realizable upper witness. A convex combination in lifted coordinates need not be a valid prediction. For example, a scalar scene with target zero and admissible outputs $\{-1,1\}$ has hull distance zero and optimum one. Section~\ref{sec:rays} constructs physical witnesses on a specific boundary.

\begin{theorem}[Finite quadratic approximation]\label{thm:grid}
Assume each predicted coordinate satisfies $q\ge a_0>0$. True posteriors may vanish. Partition $[l,h]\subset(0,\infty)$ into intervals with successive endpoint ratio at most $\rho>1$. Replace each integral in \eqref{eq:breg} by its left rectangle sum, retaining the exact scene term and all original protocol constraints. Write $Q^*$ for this finite optimum and $\eta=2l/a_0+2/h<1$. Then
\[
 \rho^{-2}Q^*\le D^*(\mathbf b)\le\frac{\rho}{1-\eta}Q^* .
\]
The same inequalities hold before optimization. The grid uses at most $\lceil\ln(h/l)/\ln\rho\rceil$ intervals if chosen geometrically.
\end{theorem}
\begin{proof}
On increasing $s$ by a factor $r\in[1,\rho]$, the integrand changes by a factor between $r^{-2}$ and $r$. For unequal $p,q$, put $M=\max(p,q)$. The integral is at least $(p-q)^2/(2M)$ by the second derivative $1/x$ of $x\ln x$, with endpoints by continuity. Above $h$ the omitted integral is at most $(p-q)^2/h$. Below $l$, the denominator after cancelling the numerator $s$ is at least $Mq$. If $M=p$ use $s+p\ge p$ and $(s+q)^2\ge sq$. If $M=q$ use $s+p\ge s$. Thus the omitted fraction is at most $\eta$. Equal arguments contribute zero. Sum the inequalities and take infima. The upper multiplier also covers the exact nonnegative scene term.
\end{proof}

\lead{Bayes readouts without a floor.}
For a fixed partition the information term per class in nats has integrand
\[
 J(s)=s\E\left[\frac1{s+p}-\frac1{s+\bar p}\right]
 =\E\frac{s(p-p')^2}{2(s+p)(s+p')(s+\bar p)},
\]
where $p,p'$ are conditionally independent copies given the cell. To see the second equality, expand $(p-p')^2=((s+p)-(s+p'))^2$ and condition. Consequently $0\le J(s)\le\min(1,1/(4s^2))$ by $\E\Var(p\mid M)\le1/4$. For its left sum $S$, the same ratio argument gives
$\rho^{-2}S\le\int J\le\rho S+l+1/(4h)$ uniformly over partitions. Add these bounds with their task and bit weights before minimizing. This additive version needs no probability floor. It does not bound an arbitrary poorly calibrated head from above.

\subsection{A fixed spectrum for correlated tasks}
For a scalar function $f$ write $b_f(\omega)=\sqrt{\pi_\omega}(f(\omega)-\E f)$. Let $G_v$ be the sum of $w_v b_fb_f^\top$ over the coordinates of $y_v$ or $\sqrt{p_v}$, the latter componentwise. In the centered space $\sqrt\pi^\perp$, use $P_v$ for the readable projection in the original measure. Set
\begin{equation}\label{eq:spectrum}
 \cR(G,P)=\sum_v\tr[G_v(I-P_v)]
 =\sum_{v,j}\lambda_{vj}(1-\norm{P_vu_{vj}}^2),
\end{equation}
where $(\lambda_{vj},u_{vj})$ are orthonormal eigenpairs. For scene tasks this is the exact optimum with free linear or conditional-mean decoding, by centering and projection. For log loss an exact alternative applies the same calculation at each $s$ to $f_s(p)$ under probability $\pi_\omega(s+p)/(s+\E p)$, with multiplier $s(s+\E p)/\ln2$. This follows from Theorem~\ref{thm:lift}. The fixed spectrum below avoids changing measures.

\begin{prop}[One Gram construction without a probability floor]\label{prop:root}
For a deterministic finite message let $R_v$ be the unweighted residual in \eqref{eq:spectrum} for $\sqrt{p_v}$. Let $\alpha$ lower bound every nonzero conditional state mass within each cell. One may always take $\alpha=\min_\omega\pi_\omega$. The optimal conditional excess log loss $L_v$ in nats satisfies
\[
 -\ln(1-R_v)\le L_v\le (2+\ln(1/\alpha))R_v .
\]
Thus with log tasks in nats and unrestricted local decoding, minimizing the single fixed spectral functional gives a lower bound and its $(2+\ln(1/\alpha))$ multiple gives an upper bound for either task type or their weighted sum.
\end{prop}
\begin{proof}
In a cell let $z=\E[\sqrt p\mid M]$ and let $q$ be its posterior vector. Jensen applied to the log of $\sqrt{q_j/p_j}$ under $p$ gives $\KL_e(p\Vert q)\ge-2\ln\langle\sqrt p,\sqrt q\rangle$. Average again and use $\langle z,\sqrt q\rangle\le\norm z$. Averaging across cells gives $-\ln\E\norm z^2=-\ln(1-R_v)$.

For one coordinate with $q_j>0$ put $X=\sqrt{p_j/q_j}$ in that cell. Then $\E X^2=1$ and $0\le X\le1/\sqrt\alpha$. The second derivative of $F(x)=x^2\ln x^2$ is $4+4\ln x$ on the positive axis. Taylor's upper bound at $\E X$ extends to zero by continuity. Since $F(\E X)\le0$, we have $\E F(X)\le(2+\ln(1/\alpha))\Var X$. Multiply by $q_j$, omit identically zero coordinates and sum. Finally use $-\ln(1-r)\ge r$.
\end{proof}
The logarithmic dependence cannot in general be removed. With no observation and a deterministic binary label of probabilities $\alpha,1-\alpha$, the residual is $2\alpha(1-\alpha)$ and the entropy is asymptotic to $\alpha\ln(1/\alpha)$. We use an elementary constant rather than the sharp finite-space log-Sobolev constant \cite{diaconis}.

\subsection{A numerical way to separate the two errors}
A video contains event A or event B with equal probability. The answer is a deterministic yes for A and no for B. If a frame selector sends the same message for both, the best probability of yes is $1/2$. Suppose the trained head predicts $3/4$. How much could we improve by training the head alone?

\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
What reaches the head & Prediction of yes & Information loss & Fitting loss\\
\midrule
Same message & $3/4$ & 1 bit & $\tfrac12\log_2(4/3)$ bits\\
Same message & $1/2$ & 1 bit & 0\\
Event identity & $1$ or $0$ correctly & 0 & 0\\
\bottomrule
\end{tabular}
\end{center}
Indeed, the first head pays $-\tfrac12\log_2((3/4)(1/4))$ bits. Subtract the unavoidable one bit to obtain the extra fitting loss. Refitting this head can recover at most $0.208$ bits. The last row assumes a decoder able to return a point mass.

For a scene, replace yes and no by brightness one and zero. If the same signal reaches the renderer, the optimal constant is $1/2$. A renderer that returns $3/4$ has MSE $5/16$. Of this, $1/4$ is conditional variance and $1/16$ is squared distance from the conditional mean. These examples use the same information split. Their losses are reported in their own units.

\clearpage
\subsection{Which other tasks fit the framework?}
\label{sec:other}
A receiver may ask for a demand forecast or a count. We now separate the part of the argument that needs only a conditional mean from the part that needs a special loss. For a differentiable convex function $\phi$ on a convex domain define
\[
 d_\phi(y,z)=\phi(y)-\phi(z)-\langle\nabla\phi(z),y-z\rangle .
\]
Let $Y$ be the target, $M$ the message and $g(M)$ an actual prediction. Write $\bar Y=\E[Y\mid M]$. Assume integrability of the terms below and that values lie in the domain of the required derivatives.

\begin{prop}[A common observation rule for several losses]\label{prop:general}
For every feasible protocol and every such Bregman loss,
\[
 \E d_\phi(Y,g(M))=\E d_\phi(Y,\bar Y)+\E d_\phi(\bar Y,g(M)).
\]
For scalar nonnegative targets, suppose further that on the positive axis
\[
 \phi''(x)=2c+\int_0^\infty\frac{2}{(s+x)^3}\,d\nu(s),
 \qquad c\ge0,\quad \nu\ge0 ,
\]
with the integral finite there. Then
\[
 d_\phi(y,z)=c(y-z)^2+
 \int_0^\infty(s+y)\left(\frac1{s+y}-\frac1{s+z}\right)^2\,d\nu(s).
\]
For positive finite experiments this gives the same orthogonal decomposition as Theorem~\ref{thm:lift}. Nonnegative weighted sums of these coordinates may share one encoder and one parameter set.
\end{prop}
\begin{proof}
Expanding the three losses leaves a term linear in $Y-\bar Y$ with an $M$-measurable coefficient, hence zero expectation. This is the usual conditional-mean property of Bregman losses \cite{banerjee}. For the second claim integrate $\phi''$ along the segment from $z$ to $y$ with Taylor weight $(y-z)^2(1-t)$. Nonnegativity permits interchange. The constant term gives $c(y-z)^2$. The remaining curvature is that of $x\mapsto1/(s+x)$, whose tangent remainder equals $(y-z)^2/[(s+y)(s+z)^2]$. This is the displayed square. Subtract the same anchor $1/(s+1)$ from both features. In the measure weighted by $s+Y$ the conditional mean of $1/(s+Y)$ is $1/(s+\bar Y)$. Thus both the ordinary and transformed projections use the same conditional mean of the target. Sum over tasks to finish.
\end{proof}

\lead{A count forecast.}
Let a machine have failure rate $y>0$ and predict rate $z>0$ over a unit interval. Under a Poisson model, subtracting the two negative log likelihoods and using the mean count $y$ gives $y\ln(y/z)-y+z$ in nats. This is the case $\phi(x)=x\ln x$ and $d\nu(s)=s\,ds$, since $\int_0^\infty 2s/(s+x)^3\,ds=1/x$. No normalization across machines is required. At $y=0$ the loss is $z$ by continuity. A predicted zero with positive target has infinite loss.

The conditional identity also holds for finite labels with general observations by taking conditional expectations coordinatewise. In the logarithmic case use the convention in \eqref{eq:breg} or condition the log score directly. Neither the finite partition algorithms nor a quadratic representation for every Bregman divergence follows from the first identity alone.

\clearpage
\sect{Bounding a shared fit}{How close is a shared fit to the optimum?}\label{sec:bounds}

A feasible fit immediately supplies an upper bound. The difficult question is how much better another fit could be. Corollary~\ref{cor:support} answers it when a supporting plane touches a feasible prediction. For curved families a plane may touch only an average of incompatible predictions. We will work in the parameters that produce those predictions. The idea is to divide the directions in which a tangent can overestimate the loss, keeping every other parameter free.

\subsection{First see it in one dimension}
Suppose a speed $x$ lies in $[a,b]$ and its loss obeys $F''(x)\ge-\lambda$. Add the quadratic $\lambda(x-a)(x-b)/2$. The resulting function $G$ is convex and lies below $F$. At every point,
\[
 0\le F(x)-G(x)\le\lambda(b-a)^2/8.
\]
The bound follows by completing the square around the midpoint. A tangent to $G$ gives a lower bound throughout the interval. Evaluating $F$ at the same point gives a feasible upper bound. Halving the interval quarters the largest possible correction.

\begin{center}
\begin{tikzpicture}[x=2.15cm,y=1.48cm,font=\small]
\draw[->] (-1.13,0)--(1.24,0) node[right] {$x$};
\draw[->] (-1.08,-.04)--(-1.08,1.86) node[above] {Loss};
\draw[gray!60,dashed] (-1,0)--(-1,1.16) (1,0)--(1,1.56);
\draw[very thick,greenblue,domain=-1:1,samples=60] plot (\x,{1.55-.55*\x*\x+.20*\x+.36*\x*\x*\x*\x});
\draw[very thick,copper,domain=-1:1,samples=60] plot (\x,{1+.20*\x+.36*\x*\x*\x*\x});
\draw[ink,dashed,domain=-1:1] plot (\x,{1+.20*\x});
\draw[<->] (0,1.02)--(0,1.53);
\node[ink,anchor=west] at (1.38,.19) {Maximum correction $\lambda(b-a)^2/8$};
\node[below] at (-1,0) {$a$}; \node[below] at (1,0) {$b$};
\node[greenblue,anchor=west] at (1.38,1.45) {Actual loss $F$};
\node[copper,anchor=west] at (1.38,1.03) {Convex lower bound $G$};
\node[ink,anchor=west] at (1.38,.61) {Tangent to $G$ (dashed)};
\end{tikzpicture}
\end{center}

\subsection{Which spectrum matters?}
On one fixed observation and architecture branch, let $u$ be all parameters or training controls shared by the receivers. Let $K$ be their nonempty compact convex domain, translated so $\norm u\le B_0$. We require a twice continuously differentiable extension to a neighborhood of $K$. A row $r$ identifies one observation, time, ray or scored prefix with a fixed weight $\omega_r\ge0$. Its output $s_r(u)$ is a color vector or a vector of logits. Write
\[
 F(u)=\sum_r\omega_r\,\ell_r(s_r(u)),\qquad
 J_r=D s_r,\quad g_r=\nabla\ell_r,\quad W_r=\nabla^2\ell_r .
\]
Use the full risk of Theorem~\ref{thm:lift}. For logits this is KL to the predicted softmax, evaluated directly, so no numerical integration or probability floor is needed. The natural derivatives are
\[
\begin{array}{c|cc}
 &g_r&W_r\\ \hline
 \text{Squared error}&2(s_r-y_r)&2I\\
 \text{KL in bits},\ q_r=\sm(s_r)&(q_r-p_r)/\ln2&
 (\diag q_r-q_rq_r^\top)/\ln2 .
\end{array}
\]
These follow by differentiating the squared norm and log-sum-exp. Both $W_r$ are positive semidefinite. The chain rule now gives
\begin{equation}\label{eq:curvature}
 \nabla^2 F=\underbrace{\sum_r\omega_r J_r^\top W_rJ_r}_{G(u)}
   +\underbrace{\sum_{r,j}\omega_r g_{rj}\nabla^2s_{rj}}_{C(u)} .
\end{equation}
The first matrix is the Gram matrix of the array of weighted output derivatives, unfolded along the shared parameter index. The second contracts the tensor of output second derivatives with the loss gradients. The target spectrum in \eqref{eq:spectrum} measures demand. Equation~\eqref{eq:curvature} measures the curvature of realizing it. Fast decay of the target spectrum alone does not justify a small search.

\lead{A checkable hypothesis.}
Choose a positive semidefinite matrix $B$ such that
\begin{equation}\label{eq:minor}
 \nabla^2 F(u)\succeq -B\qquad(u\in K).
\end{equation}
For example enclose $G+C$ entrywise by a symmetric midpoint $M$ and symmetric nonnegative radius $R$. Put $D_{ii}=\sum_j R_{ij}$ with $D$ diagonal. Then $B=(D-M)_+$ works, where positive part clips negative eigenvalues to zero. Indeed $2|x_ix_j|\le x_i^2+x_j^2$ gives $x^\top(\nabla^2 F-M)x\ge-x^\top D x$. To use approximate eigenvectors, verify the final matrix inequality or add a certified operator-norm error times $I$. A Hessian at a single checkpoint does not suffice.

\subsection{A computable interval for the optimal loss}
The symbol $B$ here denotes curvature. We reserve $\mathbf b$ for the vector of resource budgets. Write $B=\sum_i\lambda_i v_iv_i^\top$ with orthonormal $v_i$ and nonnegative eigenvalues. Pick a cutoff $\tau\ge0$. Only for directions with $\lambda_i>\tau$ divide the coordinate $t_i=v_i^\top u$ into intervals. Intersect the slabs with $K$ and discard empty cells. In a cell $S$ let $[a_i,b_i]$ be its coordinate intervals. Set
\begin{align}
 \Phi_S(u)&=F(u)+\tfrac{\tau}2(\norm u^2-B_0^2)
       +\tfrac12\sum_{\lambda_i>\tau}(\lambda_i-\tau)(t_i-a_i)(t_i-b_i),\label{eq:under}\\
 \Delta_S&=\tfrac{\tau B_0^2}{2}
       +\tfrac18\sum_{\lambda_i>\tau}(\lambda_i-\tau)(b_i-a_i)^2.\label{eq:width}
\end{align}
The first correction pays for all the directions left unsplit. Each term in the sum pays for one subdivided direction. For a feasible $u_S$ define
\[
 g_S=\max_{y\in S}\langle\nabla \Phi_S(u_S),u_S-y\rangle .
\]
Computing $g_S$ requires one linear minimization. Any certified upper bound on it can replace its exact value.

\begin{theorem}[Spectral bounds for a shared fit]\label{thm:shared}
Under \eqref{eq:minor} each $\Phi_S$ is convex. For $D_K^*=\min_{u\in K}F(u)$,
\begin{equation}\label{eq:certificate}
\boxed{\quad L=\max\{0,\min_S(\Phi_S(u_S)-g_S)\}
 \ \le D_K^*\le\ U_{\rm fit}=\min_S F(u_S).\quad}
\end{equation}
If $S_0$ minimizes the unclipped lower bound, then
\[
 U_{\rm fit}-L\le g_{S_0}+F(u_{S_0})-\Phi_{S_0}(u_{S_0})
 \le g_{S_0}+\Delta_{S_0}.
\]
It suffices to refine cells whose lower bound is below the best feasible cost. Both endpoints use the same parameter-sharing constraints.
\end{theorem}
\begin{proof}
The added Hessian has eigenvalues $\max(\tau,\lambda_i)$ in the basis $v_i$, so it dominates $B$. Each added term is nonpositive on $S$. Completing the square on each interval gives $0\le F-\Phi_S\le\Delta_S$. Convexity puts the tangent plane below $\Phi_S$, so its minimum $\Phi_S(u_S)-g_S$ bounds every cost in $S$. Take the minimum over the cover and use nonnegativity. The feasible point in $S_0$ alone proves the stated width. Discarding a cell already bounded above the incumbent cannot remove a better solution.
\end{proof}

\lead{When the calculation terminates.}
Suppose nonempty cells, feasible points and their linear minima are computable, with arbitrarily accurate certified function and gradient bounds. On a box the linear minimum is a corner. For intersections of linear slabs and boxes it is a linear program. The gap can be made arbitrarily small for a smooth convex $\Phi_S$. Indeed, let its gradient be $L_S$-Lipschitz, its domain diameter $d_S$, and $y$ minimize the current linearization. Integrating the derivative along the segment to $y$ gives a decrease at least $\alpha g_S-L_Sd_S^2\alpha^2/2$ for a step $\alpha\in[0,1]$. While $g_S>\delta>0$, choosing $\alpha=\min(1,\delta/(L_Sd_S^2))$ gives a fixed positive decrease. Use a full step if the denominator vanishes. A bounded-below function permits only finitely many such steps. With inexact evaluations use strict tolerances and bound the tangent minimum outwards.

If each retained coordinate of full width $w_i$ has $m_i$ equal bins, the gap with $g_S\le\delta$ is at most
\[
 \delta+\frac{\tau B_0^2}{2}
 +\sum_{\lambda_i>\tau}\frac{(\lambda_i-\tau)w_i^2}{8m_i^2}.
\]
There are at most $\prod_{\lambda_i>\tau}m_i$ cells. To reach tolerance $\eps$, take $\delta\le\eps/3$, $\tau B_0^2/2\le\eps/3$ and, for the $r$ retained directions, take
$m_i\ge\max(1,w_i\sqrt{3r(\lambda_i-\tau)/(8\eps)})$ rounded up. If $r=0$ omit the last term. The count concerns scalar subdivisions. Computing $B$ and solving each convex problem still depend on the full model size.

\lead{How to read the guarantee.}
For $\lambda_i\le A i^{-p}$ with $p>0$, at most $(A/\tau)^{1/p}$ coordinates exceed a positive threshold. A slow decay or a loose enclosure can leave every direction active. At $\tau=0$ the construction converges under uniform refinement of all positive modes. The one-dimensional loss $F(x)=2-x^2$ on $[-1,1]$ has $B=2$ and constant corrected function one, attaining the maximum correction at $x=0$. Thus the $1/8$ coefficient in the per-interval estimate cannot be reduced using curvature alone.

\subsection{Why a large shared head can stay continuous}
Write $u=(x,z)$ where $x$ determines geometry or contextual features and $z$ is a common readout. Suppose each row is $s_r=A_r(x)z+b_r(x)$ and the loss is convex in that row. The readout Hessian $F_{zz}$ is the sum $\sum_r\omega_r A_r^\top W_r A_r$. Its least eigenvalue can be positive even if each viewpoint or question alone leaves almost every parameter unidentified.

\begin{cor}[Splitting only the nonlinear block]\label{cor:schur}
Suppose uniformly on a cell
\[
 F_{xx}\succeq-H,\quad F_{zz}\succeq\mu I,\quad
 F_{xz}F_{xz}^\top\preceq M,\qquad H,M\succeq0,\quad\mu\ge0.
\]
For any $\eta\ge0$ with $\mu+\eta>0$ one may take
\[
 B=\diag\big(H+M/(\mu+\eta),\,\eta I\big).
\]
When $\mu>0$, choose $\eta=0$. Subdivision then involves only $x$. When $\mu=0$, using $\tau=\eta>0$ keeps the whole readout below the splitting threshold.
\end{cor}
\begin{proof}
For increments $a,b$ in the two blocks, add $\eta\norm b^2$ to the Hessian quadratic form. The cross term and the resulting readout term together are at least $-\norm{F_{zx}a}^2/(\mu+\eta)$ by completing the square. Apply the assumed bounds. The $z$ block has eigenvalue exactly $\eta$ in this certificate.
\end{proof}
Small $\eta$ can enlarge the cost of splitting $x$. For a softmax head first remove row-constant logits and unused coordinates. On the remaining subspace a uniform lower bound on the weighted design Gram and on the positive class probabilities gives a positive $\mu$ by the variance argument in Section~\ref{sec:head}. The general construction also permits $\mu=0$.

\lead{A useful special case.}
If $s_r=L_ru+f_r(Pu)$ with a single common matrix $P$, the second term of \eqref{eq:curvature} is $P^\top C_0(u)P$ by the chain rule. If $C_0(u)\succeq-\kappa I$ throughout the domain, $B=\kappa P^\top P$ works. Its nonzero eigenvalues are the squared singular values of $P$ times $\kappa$. This is one explicit route from the shared parameter map to a search dimension bounded by $\rank P$, independent of the number of receiver rows.

\subsection{Serving several endpoints with one fit}
An average can hide a poor outcome at one receiver. Suppose the objective is
$D_{\max}^*=\min_{u\in K}\max_{1\le j\le J}F_j(u)$ for finitely many nonnegative losses in the same units. An encoder, a decoder and the constraints on their parameters are shared across endpoints.

\begin{cor}[Worst-case receivers]\label{cor:endpoints}
Use a common finite cell cover. On each cell $S$ suppose differentiable convex functions $\Phi_{j,S}$ satisfy $0\le F_j-\Phi_{j,S}\le\Delta_{j,S}$.
For any $u_S\in S$ and probability vector $\alpha_S$ define
\[
 \ell_S=\min_{v\in S}\sum_j\alpha_{Sj}
   \left[\Phi_{j,S}(u_S)+
     \langle\nabla\Phi_{j,S}(u_S),v-u_S\rangle\right],
 \qquad U_S=\max_j F_j(u_S).
\]
Then $[\min_S\ell_S]_+\le D_{\max}^*\le\min_S U_S$. For any $\delta>0$ one can choose feasible points and weights, under the effective assumptions of Theorem~\ref{thm:shared}, so that
\[
 U_S-\ell_S\le\max_j\Delta_{j,S}+\delta .
\]
\end{cor}
\begin{proof}
Every affine tangent bounds its endpoint from below throughout the cell. Their weighted average is bounded by the maximum loss there. The feasible point supplies the upper bound. For $J=1$ use Theorem~\ref{thm:shared}. Otherwise put
$H_t=t\ln\sum_j\exp(\Phi_{j,S}/t)$ with $t>0$.
The gradient is the softmax-weighted sum of the endpoint gradients. Its Hessian is the weighted sum of their Hessians plus the covariance of their gradients divided by $t$. It is positive semidefinite and bounded on a compact cell under the smoothness assumptions above. Find a point with tangent gap at most $\delta/2$ for $H_t$. With the resulting softmax weights, $H_t=\sum_j\alpha_{Sj}\Phi_{j,S}+tH_e(\alpha_S)$ and $H_e(\alpha_S)\le\ln J$. Since $H_t\ge\max_j\Phi_{j,S}$, the remaining gap is at most $t\ln J+\max_j\Delta_{j,S}$. Choose $t\ln J\le\delta/2$.
\end{proof}

A single curvature matrix for all endpoints can be obtained by summing valid positive semidefinite bounds, or by intersecting their separate subdivisions. This proof never differentiates a maximum at a tie. For instance, the two squared losses $(u-1)^2$ and $(u+1)^2$ separately achieve zero. Their joint worst loss is at least their equal mixture $1+u^2$, and $u=0$ attains one. This is the obstruction that would disappear if the endpoints could choose independent parameters.

\sect{Two worked fits}{Two worked fits and their extensions}\label{sec:examples}

Both examples have four observations and exactly two unknowns. The first parameter $x$ changes how the model weights what it sees. The second, $z$, tells all four observations how to use the result. An optimizer can propose any pair. To bound the optimum we must also rule out better pairs everywhere else.

\subsection{A moving Gaussian and a two-frame question}
\lead{Scene.} One isotropic Gaussian moves transversely at speed $x\in[-1,1]$. Its width and on-axis integrated optical thickness are both one. Parallel rays sample the one-dimensional transverse locations $b_i$ at times $t_i$. For a single color $z\in[0,1]$ on black,
\[
 g_i(x)=\exp(-(b_i-t_ix)^2/2),\qquad
 a_i(x)=1-e^{-g_i(x)},\qquad F_{\rm scene}=\tfrac14\sum_i(za_i-y_i)^2 .
\]
The transverse Gaussian factor multiplies the common axial integral. Integrating the remaining absorption against its own transmittance gives the stated hit probability. Thus the unknowns are an actual speed and a color.

\lead{Video.} The first context supplies a constant feature $a_1=1$. The other three attend to two frames with scalar values $+1,-1$ and scores $\pm(b_i+t_ix)$. The weighted mean is $a_i=\tanh(b_i+t_ix)$. One shared head $z\in[-1,1]$ gives binary logit $za_i$. With $x\in[-1,1]$ and deterministic labels,
\[
 F_{\rm video}=\frac1{4\ln2}\sum_i
 \left[\ln(1+\exp(za_i))-y_i za_i\right].
\]
This small attention model tests the coupling of evidence selection and readout. It contains no pretrained language model.

\begin{center}
\begin{tabular}{@{}ccrrrr@{}}
\toprule
& &\multicolumn{2}{c}{Moving Gaussian}&\multicolumn{2}{c}{Two-frame head}\\
\cmidrule(lr){3-4}\cmidrule(l){5-6}
Row & $t_i$ & $b_i$ & $y_i$ & $b_i$ & $y_i$\\
\midrule
1 &0 &0&0.5&0&1\\
2 &0.25 &$-0.5$&0.2&$-1$&1\\
3 &0.5 &0.5&0.5&$-0.5$&1\\
4 &1 &0&0.6&1&0\\
\bottomrule
\end{tabular}
\end{center}

\lead{First bounds.}
For either task let $r_i,w_i$ be the first two derivatives of its individual loss with respect to $za_i$, before averaging. Differentiating gives
\begin{align*}
 F_{xx}&=\tfrac14\sum_i\big[w_i(za_i')^2+r_i za_i''\big],\\
 F_{xz}&=\tfrac14\sum_i\big[w_i za_i'a_i+r_i a_i'\big],\qquad
 F_{zz}=\tfrac14\sum_i w_i a_i^2 .
\end{align*}
For the scene $|g_i'|\le1$, $|g_i''|\le1$ by maximizing $|d|e^{-d^2/2}$ and $|d^2-1|e^{-d^2/2}$ for $d=b_i-t_ix$. In fact $|a_i'|\le e^{-1/2}<2/3$, $a_i\le1-e^{-1}<2/3$ and $|a_i''|\le2$. Thus $F_{xx}\ge-4$ and $|F_{xz}|\le2$ since $|2a_i'(2za_i-y_i)|\le16/9$. The fixed central ray gives $F_{zz}\ge1/8$.

For video $|a_i'|\le1$, $|a_i''|\le2$, $|r_i|\le1/\ln2$, $0<w_i\le1/(4\ln2)$. Hence $F_{xx}\ge-4$ and $|F_{xz}|\le 5/(4\ln2)<2$. The constant row gives $F_{zz}\ge e/[4(1+e)^2\ln2]>1/16$. Corollary~\ref{cor:schur} therefore allows $B=\diag(36,0)$ and $\diag(68,0)$ respectively. With $n$ equal intervals of $x$ the worst corrections are $18/n^2$ and $34/n^2$. No grid on $z$ is needed.

\subsection{A tighter bound from the same shared head}
For each interval $I$ of $x$, test a candidate $z_0$ by enclosing $F_z(I,z_0)$. If the upper endpoint is negative, all minimizing readouts for $x\in I$ lie above $z_0$. If the lower endpoint is positive, they lie below it. Both conclusions follow from convexity in $z$ and remain valid at a constrained optimum. Keep a closed interval $J$ containing all conditional minimizers. Minimizing on $I\times J$ preserves the minimum on the original strip, even though it can discard other feasible pairs.

On that rectangle, let $a$ bound $F_{xx}$ from below, $b$ bound $|F_{xz}|$ from above, and $\mu>0$ bound $F_{zz}$ from below. Completing the square in the $z$ increment shows that the scalar correction
\[
 k_I=[b^2/\mu-a]_+
\]
suffices. Use the smaller of this and the original global coefficient. A zero correction certifies joint convexity on the retained rectangle. All derivatives above are enclosed by interval evaluation. Bisection proposes a point for the convex lower model. Only feasibility, its loss and its tangent over the rectangle enter the final certificate.

\begin{center}
\begin{tabular}{@{}llrr@{}}
\toprule
Loss & Curvature bound & Intervals & Certified optimum interval\\
\midrule
Scene MSE & Global &256& $[0.0182048344,\ 0.0184794926]$\\
 & Local &8& $[0.0184793190,\ 0.0184793191]$\\
Video bits & Global &256& $[0.9230799899,\ 0.9235987887]$\\
 & Local &32& $[0.9235987248,\ 0.9235987249]$\\
\bottomrule
\end{tabular}
\end{center}

The local calculation uses ten bisections per readout endpoint and outward decimal interval evaluations at 40 digits. It bounds the minimum of each tangent at the four rectangle corners. The code uses floating point to find trial points. It then checks the loss and tangent independently, rounding outwards. The reported precision describes these two analytic examples only. Fewer intervals do not necessarily imply less elapsed time, because each local bound costs more.

\subsection{From one moving center to a dynamic RGB scene}
Consider finitely many calibrated rays with times and a compact family of moving, anisotropic Gaussian components. View-dependent colors may be linear combinations of prescribed angular basis functions with shared coefficients. To make the argument precise, write the color of component $k$ as $C_{ik}(u,x)z+b_{ik}(u,x)$, with geometry and motion in $x$. The model must enforce any required color range on the chosen domain. A nonlinear color transform can instead be placed in the nonlinear block.

For ray $i$, let $\rho_{ik}$ be its nonnegative density on a common finite depth interval, $A_i$ the integral of total density up to the current depth and $T_i=e^{-A_i}$. Then the full color response is affine in $z$ for fixed $x$, with design
\[
 W_i(x)=\int T_i\sum_k \rho_{ik} C_{ik}\,du.
\]
No restriction on relative camera motion, common transmittance or component density ratios is needed for this formula. Section~\ref{sec:rays} uses those extra hypotheses to obtain closed forms. Here the price of generality is a curvature computation.

\lead{Computing the required derivatives.}
Write $R_i$ for the integrand factor multiplying $T_i$, including colors. Subscripts $a,b$ below denote parameter derivatives, suppressing the ray index. Direct differentiation gives
\begin{align*}
 (TR)_a&=T(R_a-A_aR),\\
 (TR)_{ab}&=T\{R_{ab}-A_aR_b-A_bR_a+(A_aA_b-A_{ab})R\}.
\end{align*}
For a Gaussian $\rho=h e^{-\psi}$, $\psi=d^\top Qd/2$, apply the same rules with $A=\psi,R=h$. This allows zero amplitude. If the trajectory, precision, amplitude and color maps have continuous bounded derivatives through order two on compact depth and parameter domains, differentiation commutes with integration by bounded convergence. Enclosing the integrands on depth subintervals and summing interval lengths times their ranges gives valid bounds. For partial optical depths include the current partial interval. Uniform continuity permits refinement when effective range enclosures are available.

\subsection{From two frames to many video questions}
For a fixed set of questions, prefixes and masks, stack the final hidden rows $h_i(x)$ and write the head as
$s_i(x,z)=W(z)h_i(x)+b_i(x)$
with $W$ affine in the same $z$ for every row. One head for the entire vocabulary can remain continuous under Corollary~\ref{cor:schur}. If an embedding is tied to the input and affects $h_i$, put that shared parameter into $x$. Freezing one occurrence and optimizing its other occurrence independently could change the optimum.

There is a direct construction of derivative bounds for a smooth finite computation. For an elementary map $v=f(u)$ propagate
\[
 v_a=Df\,u_a,\qquad
 v_{ab}=D^2 f[u_a,u_b]+Df\,u_{ab}.
\]
Apply the product rule to matrix products. For the scalar functions used in attention and normalization, the first and second derivatives are $e^t,e^t$ for the exponential and $-\tfrac12t^{-3/2},\tfrac34t^{-5/2}$ for inverse square root. Division uses the reciprocal derivatives $-t^{-2},2t^{-3}$. Softmax denominators are positive and normalization needs a positive stabilizer. On compact domains with effective bounds away from singularities, interval propagation and \eqref{eq:curvature} give a valid $B$. An inexpensive empirical Jacobian spectrum alone provides no such guarantee.

\begin{cor}[Scope of the global interval]\label{cor:global}
Suppose a fixed budget permits finitely many branches, each with the effective compact convex parameter domain, derivative enclosures and cell operations of Theorem~\ref{thm:shared}. Branches together describe exactly the feasible predictors, and all evaluation weights are fixed within a branch. Then for every $\eps>0$ the finite-sample optimum in \eqref{eq:risk} admits a computable interval of width at most $\eps$. This applies to the dynamic ray and video computations just described when these assumptions hold. For pure scene RMSE take square roots of both endpoints.
\end{cor}
\begin{proof}
A finite continuous Hessian enclosure supplies \eqref{eq:minor}. Apply Theorem~\ref{thm:shared} in each branch with error targets including numerical tolerances. The minima of the lower and upper endpoints bound the union optimum. The branch with smallest lower endpoint bounds their difference by $\eps$. For an RMSE tolerance $\delta$, a squared-loss width of $\delta^2$ suffices since $\sqrt b-\sqrt a\le\sqrt{b-a}$ for $0\le a\le b$.
\end{proof}

\lead{What counts as a branch?}
A preselected observation pattern, a legal Gaussian count, or a finite parameterized update sequence can define one. A hard router whose decisions depend on the parameters requires proof of its feasible regions, including ties. Splitting the cases without enforcing the routing conditions is only a relaxation. Finite training can be included by taking the controls of a smooth unrolled optimizer as parameters. If only the final weights are optimized freely, the lower bound survives for constrained training. Its upper bound requires a training path that reaches the witness.

\lead{Continuous time.}
If the scored integrand is uniformly $L$-Lipschitz in time for every feasible fit, replacing each time bin of radius at most $h$ by its center and preserving its probability mass changes every expected loss by at most $Lh$. Integrate the pointwise difference in each bin and sum. Taking infima changes the optimum by at most the same amount. Widen the finite interval by $Lh$ on each side. A deployment distribution with unknown sampling error requires its own justification.

\sect{Restricted realization}{Restricted realization and continuous attenuation}\label{sec:fit}
Fold square roots of observation weights into the rows of all targets and maps. Remove known offsets before centering. If parameters are tied across outputs, stack the outputs and use the actual parameter map. Giving every output a private coefficient vector would enlarge the model.

\begin{prop}[Radius and spatial constraints]\label{prop:fit}
Let $P=AA^\dagger$, $K=AA^\top$, and $b>0$. For $U$ with $k$ orthonormal columns the squared distance to $\operatorname{im}A$ is $k-\norm{PU}_F^2$. For a weighted target $Y$,
\[
 d_b^2(Y,A)=\min_{\norm{D}_F\le b}\norm{Y-AD}_F^2
 =\sup_{\lambda\ge0}\{\tr[Y^\top\lambda(K+\lambda I)^{-1}Y]-\lambda b^2\},
\]
where zero denotes a right limit. For any family of outputs $Z$ satisfying $\tr(Z^\top L_jZ)\le c_j$ for given $L_j\succeq0$, and $L=\sum_j\eta_jL_j$ with $\eta_j\ge0$,
\[
 \inf_Z\norm{Y-Z}_F^2
 \ge\tr[Y^\top L(I+L)^{-1}Y]-\sum_j\eta_jc_j .
\]
\end{prop}
\begin{proof}
The first assertion is Pythagoras. Add $\lambda(\norm D_F^2-b^2)$ to the objective. At a positive singular value $\sigma_i$ the minimizing right coefficient row is $\sigma_i u_i^\top Y/(\sigma_i^2+\lambda)$, using the left singular vector $u_i$. Substitution gives the displayed expression. If the least-norm unconstrained solution is feasible use the zero limit. Otherwise its regularized norm decreases continuously to zero and equals $b$ for some positive multiplier. At that multiplier the penalty vanishes. For the last bound add the weighted constraint violations and minimize over every matrix. Completing the square gives $Z=(I+L)^{-1}Y$, proving the inequality and equality when this output is feasible with zero weighted violation.
\end{proof}
The triangle inequality at fixed feasible coefficients, in both directions, gives
$|d_b(Y,A)-d_b(Y',A')|\le\norm{Y-Y'}_F+b\norm{A-A'}_{\op}$.
For $A=\diag(1,\eps)$ and $Y=e_2$, any $\eps>0$ gives zero angle yet distance $[1-b\eps]_+$. With free choice of a rank-$k$ subspace in $\operatorname{im}A$, the optimal residual is $\tr G-\sum_{i\le k}\lambda_i(PGP)$ by Proposition~\ref{prop:gap} on that space. A finite-radius distance cannot be substituted for an unrestricted angle. For $Z=AD$ a uniform valid $c_j$ is $b^2\sup_A\norm{L_j^{1/2}A}_{\op}^2$. Taking $L_j=vv^\top$ tests a combination of rows, including a difference after undoing the row weights.

\subsection{Two continuous rays}
On a common depth interval write $\rho_{ik}(u)$ for the density of component $k$ on ray $i$, including the length Jacobian. Define
\[
 A_i(u)=\int_0^u\sum_k\rho_{ik}(v)\,dv,\qquad
 F_i=\int e^{-A_i(u)}\sum_k\rho_{ik}(u)c_k(u)\,du .
\]
The background is black. Densities are nonnegative locally integrable functions, with a finite number of components. A finite interval can be extended by zero. Infinite intervals follow by truncation for bounded colors. For a moving Gaussian one may take
\[
 \rho_{ik}=L_i a_{ik}\exp(-d_{ik}^\top Q_{ik}d_{ik}/2),\qquad
 d_{ik}=o_i+uL_i v_i-\mu_k(t_i),\quad 0\le u\le1.
\]
For constant colors the linear coefficients are $W_{ik}=\int e^{-A_i}\rho_{ik}$. Box constraints remain necessary for a feasible upper bound.

\begin{theorem}[Two-ray comparison]\label{thm:two}
If $\rho_{ik}\le R\rho_{jk}$ in both directions almost everywhere for each component, $R\ge1$, and each shared channel lies in $[0,1]$, then
\[
 |F_i-F_j|\le\gamma=(R-1)/(R+1).
\]
A uniform color discrepancy $\delta_c$ increases the bound by at most $\delta_c$.
\end{theorem}
\begin{proof}
Accumulate from far to near. The brightnesses $x,y$ of the suffix, starting at zero, satisfy $x'=\sum_k\rho_{ik}(c_k-x)$ and the corresponding equation for $y$, by differentiating the integral with reversed depth. Write $a=R/(R+1)$, $b=1/(R+1)$ and
\[
 g(x)=\begin{cases}
 b(x/a)^R,&0\le x\le a,\\
 1-a((1-x)/b)^{1/R},&a\le x\le1 .
 \end{cases}
\]
This increasing convex function has $g(a)=b$, $g'(a)=1$. It satisfies $xg'\ge Rg$ and $(1-x)g'\le(1-g)/R$. On the left the first is equality and the gap in the second has derivative $g'[(1-1/R)-(R-1)(1-x)/x]\le0$. On the right the second is equality and the first gap has derivative $g'[(1-1/R)x/(1-x)-(R-1)]\ge0$. Both gaps vanish at $a$. At $R=1$ use $g(x)=x$.

At $c=0,1$ respectively the two inequalities imply
$\rho_{jk}(c-g(x))\ge g'(x)\rho_{ik}(c-x)$.
Interpolate in $c$. Hence $(y-g(x))'\ge-(\sum_k\rho_{jk})(y-g(x))$. The integrating factor yields $y\ge g(x)\ge x-\gamma$ by the tangent at $a$. Finite depth with finite mass keeps $x<1$. Swap rays and take limits. Finally the sum of all attenuation weights is $1-e^{-A_i(\infty)}\le1$, proving the discrepancy estimate.
\end{proof}

\lead{Geometry and sharpness.}
If corresponding log amplitudes including lengths differ by at most $b_0$, displacements have norms at most $D$ and differences at most $h$, and precision norms and differences are at most $M$ and $k_0$, take
$\ln R=b_0+MDh+k_0D^2/2$.
Indeed subtract the quadratic forms by changing the vector first, then the matrix. A speed cap gives $h=\norm{o_i-o_j}+\norm{L_iv_i-L_jv_j}+v_{\max}|t_i-t_j|$. These bounds must hold throughout any family being optimized. Setting positive and negative coefficient differences separately to white gives $\norm{W_{i:}-W_{j:}}_2^2\le2\gamma^2$, since each sign has total magnitude at most $\gamma$.

For parallel rays separated by $d$, center two equal isotropic Gaussians of width $\sigma$ on their respective rays at equal depth, one white and one black. Then $R=\exp(d^2/(2\sigma^2))$ and the outputs are $(a,b)(1-e^{-\tau})$ at common thickness $\tau$. The RMSE against $(1,0)$ is at least $(1-\gamma)/2$ by the row difference and Cauchy--Schwarz. The limit $\tau\to\infty$ realizes this infimum. Hard sorting and unconstrained view-dependent colors require separate bounds.

\sect{Joint attenuation}{Simultaneous readout under attenuation}\label{sec:rays}

There are $m\ge2$ positions, with position $i$ requesting label $i$. Assume $\rho_{ik}\le R\rho_{jk}$ for all ordered pairs and shared probability vectors $c_k(u)$ on these labels. Write
\[
 a_{ij}=\sum_k\rho_{ik}c_{kj},\qquad P_{ij}=\int e^{-A_i}a_{ij},\qquad
 s_i=\sum_jP_{ij}=1-e^{-A_i(\infty)} .
\]
Integrals without displayed differentials are over depth. With depth-independent rates $\rho_{ik}=\exp z_{ik}$ and colors, integration to infinity gives $P_{i:}=\sum_k\sm(z_i)_kc_k^\top$. This identity applies to mixtures of distributions, including a direct vocabulary softmax. It requires control of other paths if used inside a larger model.

\begin{theorem}[Weighted correct responses]\label{thm:water}
Set $h_i=a_{ii}$, $H_i(u)=\int_0^u h_i$, $t=\sum_i H_i(u)$, $T_h=t(\infty)$, $\beta=1-1/R$. For nonnegative weights of sum one define
\[
 B(t)=\max_{x_i\ge0,\ \sum_i x_i=t}\sum_i w_i f(x_i),\qquad
 f(x)=\int_0^x e^{-\beta y}\,dy .
\]
Then
\[
 \sum_iw_iP_{ii}\le e^{-T_h/R}B(T_h)+R^{-1}\int_0^{T_h}e^{-t/R}B(t)\,dt .
\]
This bound is attained when arbitrary depth profiles subject to the ratios and $T_h$ are allowed. For equal weights, $d=\tr P/m$, $s=\sum_i s_i/m$ satisfy $d\le\alpha s$ with $\alpha=R/(R+m-1)$.
\end{theorem}
\begin{proof}
Nonnegativity and sharing imply $a_{ij}\ge h_j/R$, hence $A_i\ge t/R+\beta H_i$. Each $H_i$ as a function of $t$ is well defined and 1-Lipschitz since its increments lie between zero and those of $t$. Thus the weighted diagonal is at most $\int_0^{T_h}e^{-t/R}\,d(\sum_i w_if(H_i(t)))$. Integration by parts leaves a nonnegative boundary term and a positive integral. Bound both with $B$. The boundary at infinity is zero since $B(t)\le t$.

For $\beta>0$ choose $\nu(t)$ so $x_i(t)=\beta^{-1}[\ln(w_i/\nu(t))]_+$ sum to $t$, omitting zero weights. Equal marginal derivatives on active indices and concavity give optimality. The water level decreases with $t$, so each $x_i$ is nondecreasing, with slope at most one because their sum is $t$. Use depth $t$ and one-hot component $i$ of rate $x_i'(t)$ on row $i$ and $x_i'(t)/R$ elsewhere. All inequalities become equalities. At $R=1$ allocate to a largest weight.

With equal weights $x_i=t/m$ is optimal. At infinite depth the integral is $\int_0^\infty e^{-(1/R+\beta/m)t}dt/m=\alpha$. Append a virtual infinite layer with own rate $R$ and other rates one to any finite configuration. Its additional average success is $\alpha(1-s)$, proving $d\le\alpha s$ after truncation and passage to the limit. This extension is used only in the inequality.
\end{proof}
For example at weights $(3/4,1/4)$ and $R=3$, the first row is served alone until $t=(3/2)\ln3$ and the two rates then coincide. Integrating gives $0.822169$ to six decimals, above the symmetric value $0.75$.

\begin{cor}[Finite thickness]\label{cor:thickness}
Against $I_m$, average squared error over all $m^2$ entries and log loss over the rows. With $s\le s_*\le1$ and misses scored as an additional class,
\[
 D_{\MSE}\ge\frac{(1-\alpha s_*)^2+(1-\alpha)^2s_*^2/(m-1)}{m},
 \qquad D_{\log}\ge-\log_2(\alpha s_*).
\]
\end{cor}
\begin{proof}
Averaging diagonal and off-diagonal entries separately gives $[(1-d)^2+(s-d)^2/(m-1)]/m$. It decreases in $d\le s$. After substituting $d=\alpha s$ it decreases in $s\le1$ since $\alpha^2+(1-\alpha)^2/(m-1)\le\alpha$. Apply Jensen to $-\log_2$ for log loss. If colors sum to less than one, complete the missing mass uniformly while preserving physical attenuation. The row sum increases toward at most one, and its centered part is unchanged. The squared distance to a unit target therefore decreases and diagonal probabilities only increase. Both lower bounds survive.
\end{proof}
An average thickness cap $A$ gives $s_*=1-e^{-A}$ by concavity. At $s_*=1$ the RMSE bound is $\sqrt{m-1}/(R+m-1)$. A columnwise range bound alone yields $2\sqrt{m-1}/(m(R+1))$, by minimizing $(1-x)^2+(m-1)[x-\gamma]_+^2$ per column. For $m>2,R>1$ the simultaneous bound is strictly stronger.

\subsection{Ordinary RGB and unequal transmittance}
Allow $c_k\in[0,1]^m$ with physical absorption $\sum_k\rho_{ik}$ independent of the color sum. Write $b_{ik}=e^{-A_i}\rho_{ik}$, $F=\int\sum_k b_{:k}c_k^\top$, $d\bar s=(\sum_{ik} b_{ik}/m)\,du$ and
\[
 D(u)=R\exp(\max_i A_i(u)-\min_i A_i(u)),\quad
 x_l(D)=\frac{lD}{lD+m-l},\quad g_m(D)=\max_{0\le l\le m}(x_l(D)-l/m).
\]
\begin{prop}[Contrast]\label{prop:contrast}
Against $I_m$, $\RMSE\ge[m-1-m\int g_m(D(u))\,d\bar s]_+/(m\sqrt{m-1})$.
\end{prop}
\begin{proof}
Normalize a nonzero $b_{:k}$ to a probability $p$ by its sum. The largest coordinate is at most $D$ times the smallest. A set $S$ of size $l$ therefore has $p(S)\le x_l(D)$ by comparing the outside average with the inside average. For $J=I-\one\one^\top/m$ the maximum of $p^\top Jc$ on the cube is $\max_S(p(S)-|S|/m)$. Integrate, use $\langle J,I\rangle=m-1$ and $\norm J_F=\sqrt{m-1}$, and divide the Frobenius distance by $m$.
\end{proof}

\begin{theorem}[Exact three-ray RGB frontier]\label{thm:hull}
Take three parallel rays through an equilateral triangle of side $d_0>0$, with identical axial intervals. Require the same transmittance at every depth, a hit probability at most $s_*<1$, common cube colors, and the component ratio bound $R$. Put $v_l=(x_l(R),(l-x_l(R))/2)$ for $0\le l\le3$, with $m=3$. If the constructions below are feasible, then
\begin{equation}\label{eq:hull}
 d_*^2=\inf_F\frac{\norm{I_3-F}_F^2}{9}
 =\frac13\min_{(x,y)\in s_*\operatorname{conv}\{v_0,v_1,v_2,v_3\}}
 \big((1-x)^2+2y^2\big).
\end{equation}
At most six isotropic Gaussians attain the optimum, even against arbitrary numbers of admissible competitors.
\end{theorem}
\begin{proof}
Let $x,y$ be the averages of the diagonal and off-diagonal entries. Jensen bounds the loss below by the displayed quadratic at these means. Decompose any color into binary vertices of the cube, for instance by independent coordinate rounding in expectation. A vertex lighting $S$, $|S|=l$, contributes per unit mass $\norm{b_{:k}}_1/3$ the pair $(p(S),(l-p(S))/2)$. Equal transmittance gives $p(S)\le x_l(R)$. Replacing that pair by $v_l$ increases the first coordinate without exceeding one in total, and decreases the second without going negative. Fill unused mass up to $s_*$ with $v_0$. This proves the lower bound. The point $(1,0)$ is outside the scaled hull, so the closest point lies on a segment between two vertices, including the degenerate cases.

Place the three transverse ray locations $r_i$ at equal radius about zero. For $R>1$ choose $\sigma=d_0/\sqrt{2\ln R}$ and a common axial center. Use a black or white center at zero for $l=0,3$. For $l=1$ place a component of color $e_i$ at each $r_i$. For $l=2$ place a component of color $\one-e_i$ at each $-r_i$. In the latter case squared distances are $4d_0^2/3$ to ray $i$ and $d_0^2/3$ to both others. In each group the favored density ratio is exactly $R$. Equal peaks within a group give equal total rates across rays. The groups have proportional axial profiles. Choose group peaks to split total thickness $-\ln(1-s_*)$ in the optimal segment proportions. Integration under the common transmittance preserves these proportions. All diagonal entries coincide and all off-diagonal entries coincide, attaining Jensen equality. If $R=1$ the hull is a gray segment and central black and white components suffice. At $s_*=0$ use zero density.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.93, font=\small]
\begin{scope}
\draw[->] (0,0)--(4.65,0) node[right] {$x$};
\draw[->] (0,0)--(0,3.05) node[above] {$y$};
\filldraw[fill=greenblue!9,draw=greenblue,thick] (0,0)--(2.4,.56)--(3.42857,1.6)--(4,2.8)--cycle;
\foreach \x/\y/\label/\pos in {0/0/0/below,2.4/.56/1/below,3.42857/1.6/2/right,4/2.8/3/above}{
\fill[greenblue] (\x,\y) circle (2pt) node[\pos] {$v_{\label}$};}
\draw[dashed,copper] (4,0) -- (2.4,.56);
\fill[copper] (4,0) circle (2pt) node[below] {$(1,0)$};
\end{scope}
\begin{scope}[shift={(8,1.47)}]
\draw[greenblue,thick] (90:1.57)--(210:1.57)--(330:1.57)--cycle;
\draw[copper,thick,dashed] (270:1.57)--(30:1.57)--(150:1.57)--cycle;
\foreach \ang/\lab in {90/1,210/2,330/3}{
\fill[greenblue] (\ang:1.57) circle (2.7pt) node[anchor=\ang+180] {$r_{\lab}$};}
\foreach \ang/\lab in {270/1,30/2,150/3}{
\fill[copper] (\ang:1.57) circle (2.7pt) node[anchor=\ang+180] {$-r_{\lab}$};}
\end{scope}
\end{tikzpicture}
\caption{Unscaled hull at $R=3$ (left) and transverse Gaussian centers (right). The solid triangle carries unit colors. Each dashed vertex lights the two channels other than its index. The axes at left have unequal drawing scales.}
\end{figure}

\lead{A supporting-plane test.}
The unit-color solution $F_*=s_*[(R-1)I+\one\one^\top]/(R+2)$ attains Corollary~\ref{cor:thickness}. To check it for the entire cube, write $a=1-Rs_* /(R+2)$ and $b=s_* /(R+2)$. It suffices that $q_1=\max_{0\le l\le3}q_l$ where $q_l=(a+b)x_l(R)-lb$. Indeed $I-F_*$ has diagonal $a$ and other entries $-b$. Its inner product with any feasible $F$ is at most $3s_*\max q_l$ by the subset calculation. At $F_*$ this is $3s_*q_1$. Expanding the squared distance proves the test. As $s_*\to1$, Proposition~\ref{prop:contrast} also gives the sharp limit $\sqrt2/(R+2)$ since $g_3(R)=2(R-1)/(3(R+2))$.

\begin{cor}[Perturbing the transmittance]\label{cor:depth}
Keep the ratio and average hit caps and allow unequal transmittances. If the symmetric witness is still feasible and every configuration satisfies
$\int\max_l(x_l(D(u))-x_l(R))\,d\bar s\le\kappa_*$, then
\[
 [d_*-\kappa_*/\sqrt2]_+\le E^*_{\RMSE}\le d_* .
\]
If the oscillation of cumulative depth is uniformly at most $\eps$, one may take $\kappa_*=s_*\eps/4$.
\end{cor}
\begin{proof}
First replace each subset pair by $v_l(D(u))$, which can only reduce the mean-based error. Returning to $v_l(R)$ moves the final pair by $(-h,h/2)$ for $0\le h\le\kappa_*$. Its norm in the metric of \eqref{eq:hull} is $h/\sqrt2$. Use the triangle inequality, then the symmetric witness. The derivative of $x_l$ with respect to $\ln D$ is $x_l(1-x_l)\le1/4$.
\end{proof}

\sect{Shared readout heads}{Shared components and language model outputs}\label{sec:head}

\subsection{Component count and separation}
\begin{theorem}[Two losses, one attaining mixture]\label{thm:mixture}
In Theorem~\ref{thm:water} suppose at most $N\ge1$ shared distribution vectors are used and each is constant over depth. Let $n=\min(N,m)$ and $r=(R-1)/(R+n-1)$. Then
\[
 \frac{\tr P}{m}\le\frac{nR}{m(R+n-1)},\qquad
 D_{\log}\ge\log_2(m/n)+\log_2(1+(n-1)/R).
\]
If $P\one=\one$, then also
\[
 D_{\MSE}\ge\frac{m-n+(n-1)(1-r)^2}{m^2}.
\]
When $n$ divides $m$, a single normalized mixture attains all three bounds.
\end{theorem}
\begin{proof}
Write $P=WC$ with each row of $C$ a fixed shared distribution. For fixed $W$ the trace can only increase if each component $k$ places its mass on one label maximizing $W_{ik}$. This selects $j\le n$ distinct labels. Restrict to those positions and labels, preserving all rates and attenuation. Theorem~\ref{thm:water} bounds the trace by $jR/(R+j-1)$, also valid at $j=1$ by the row sum. This is nondecreasing in $j$. Jensen proves the log bound for the original mixture.

Let $U=\one\one^\top/m$ and $J=I-U$. With row normalization $\one$ lies in the column space of $P$, so $\rank JP\le n-1$. Also $x=\tr(JP)=\tr P-1\le(n-1)r$. For $n>1$,
\[
 \norm{I-P}_F^2\ge\norm{J-JP}_F^2
 \ge m-1-2x+x^2/(n-1).
\]
Here $|\tr JP|$ is bounded by the sum of singular values and hence by $\sqrt{n-1}\norm{JP}_F$. The quadratic decreases up to $n-1$. Substitute the trace bound. For $n=1$, $JP=0$ directly.

Make $n$ equal groups of positions. Each component distributes uniformly within its group. Give it rate $R$ there and one elsewhere, integrated to infinity. For $Q$ the group averaging projector, direct substitution gives
$P=U+r(Q-U)$.
All diagonal entries equal $nR/[m(R+n-1)]$. On the constant direction, the $n-1$ group contrasts and the $m-n$ within-group contrasts, the eigenvalues are respectively $1,r,0$. This attains both losses.
\end{proof}
For $m=6,n=3,R=3$ the mean correct probability is $0.3$, the log loss is $\log_2(10/3)$ bits and MSE is $3.72/36$. If $n$ does not divide $m$, the inequalities persist without this equality claim. A Gaussian whose color varies with direction may supply multiple vectors. Intermediate transformer values can be signed and pass through residual connections. Neither a Gaussian count nor a visual token count automatically bounds $N$ in this theorem.

\subsection{A direct test of the final logits}
For $m$ contexts with common finite logits $Z=(z_{ik})$ define $D_{ij}=\max_k(z_{ik}-z_{jk})$.
\begin{prop}[Row shifts]\label{prop:gauge}
The smallest simultaneous rate ratio after row shifts is $R_*=\exp(\delta_*)$, where
\[
 \delta_*=\min_a\max_{i,j}(D_{ij}-a_i+a_j)
 =\max_{\text{directed cycles }\Gamma}
 \frac1{|\Gamma|}\sum_{j\to i\in\Gamma}D_{ij}.
\]
\end{prop}
\begin{proof}
Row shifts preserve softmax. Take logarithms of the rate constraints and sum around any cycle. Conversely subtract the maximum cycle mean from every directed edge and connect a source to every vertex at zero cost. No positive cycle remains. The maximum path weights $a_i$ are finite since repeated cycles may be deleted. Extending a path gives $a_i\ge a_j+D_{ij}-\delta_*$ with $\delta_*$ set to the cycle mean. These are all required inequalities.
\end{proof}
For rows $(0,0,0),(-2,1,1),(-1,-1,2)$, every two-cycle has mean $1.5$ but the maximum three-cycle has mean $2$. Optimizing shifts independently for each pair can underestimate the common ratio.

For a head $z_{ik}=h_i^\top v_k/\sqrt p+b_k$, with $H,V$ containing the feature and word rows, the shift $a_i=h_i^\top\bar v/\sqrt p$ gives
\[
 \delta_*\le\max_{i,j}\norm{h_i-h_j}\max_k\norm{v_k-\bar v}/\sqrt p .
\]
Use divisor one for an unscaled head. For $m$ distinct correct words keep only their columns and order them by correct row. This can only improve probabilities. On this square matrix put
\[
 M=\frac{\tr(JZ)}{m-1}
 =\frac{\langle JH,JV\rangle_F}{(m-1)\sqrt p}
 \le\frac{\norm{JH}_F\norm{JV}_F}{(m-1)\sqrt p}.
\]
The mean log loss of the original head satisfies
\[
 D_{\log}\ge\log_2(1+(m-1)e^{-M}).
\]
Indeed, average the exponentials of incorrect minus correct logits within each row by Jensen. Apply Jensen again to the convex decreasing log expression in the resulting mean margin. Its mean margin is $M$ by expansion. Equivalently this is the average of all correct-minus-other differences within columns, unchanged on average by row shifts. Hence $M\le\delta_*$. Errors equal within rows and constant margins across rows give equality for the restricted vocabulary.

For the equal-group construction use group scores $(\ln R)(I_n-\one\one^\top/n)$ and repeat rows within each group. Its Gram factorization in $n-1$ dimensions is a centered simplex. Conversely, for $R>1$ any bilinear head with shared class biases generating those group probabilities must have dimension at least $n-1$. Keep one row per group and center both sides. Bias and arbitrary row shifts vanish, leaving rank $n-1$. This dimension claim concerns those probabilities. Other minimizers could exist.

If each true posterior assigns mass at least $1-\eta$ to its designated label, dropping other nonnegative terms gives cross entropy at least $(1-\eta)L_0$ for any valid deterministic-label bound $L_0$. Subtract the mean posterior entropy and clip below at zero for conditional excess loss. Only then add the information term in \eqref{eq:obs}. Autoregressive comparisons require the same scored prefix convention.

\subsection{A shared trainable head}
Weight contexts by $\pi_i>0$ summing to one, set $p_i$ to their conditional posteriors and use logits $z_i=z_{0i}+\cA_i\theta$, $\norm\theta\le b$. For a tied word update with row-vectorized coefficients $S\theta$, a binary contrast design row is $((e_a-e_b)^\top\otimes h_i^\top)S$. With $S=I$, pairwise row inner products factor into word-contrast and feature inner products by the tensor product identity. Both factors of a trainable low-rank update cannot in general be absorbed into a fixed linear $S$.

\begin{prop}[Readout certificate]\label{prop:dual}
Write $\langle u,v\rangle_\pi=\sum_i\pi_i u_i^\top v_i$ and $\cA_\pi^*u=\sum_i\pi_i\cA_i^\top u_i$. With all true classes allowed and $H_e$ in nats, the minimum additional loss in bits satisfies
\[
 D_{\rm read}^*\ln2=\max_{q_i\in\Delta_i}
 \left\{\sum_i\pi_i[H_e(q_i)-H_e(p_i)]
 +\langle q-p,z_0\rangle_\pi-b\norm{\cA_\pi^*(q-p)}\right\}.
\]
At a feasible $\theta$ with $q_i=\sm(z_i)$ and $g=\cA_\pi^*(q-p)$ the gap in bits equals $(g^\top\theta+b\norm g)/\ln2$.
\end{prop}
\begin{proof}
Nonnegative KL gives $\ln\sum_j e^{z_j}\ge q^\top z+H_e(q)$ with equality at softmax. Minimize the affine lower expression on the parameter ball. At its primal optimum the gradient of the original convex loss minimizes its linearization there, so $g^\top\theta=-b\norm g$. The bound is attained. The same subtraction before optimality gives the gap. No positive lower bound on $p_i$ is needed.
\end{proof}

For positive posteriors let the ideal logits be row-centered $\ln p_i$. Subtract centered offsets and stack with weights $\sqrt{\pi_i}$ to obtain $Y$, using the corresponding centered weighted design $A$. Suppose all ideal and feasible rows have range at most $D$ and at most $m$ entries. Then
\[
 \frac{e^{-D}}{2m\ln2}d_b^2(Y,A)\le D_{\rm read}^*
 \le\frac{d_b^2(Y,A)}{4\ln2}.
\]
The log-sum-exp Hessian is categorical variance. On a centered direction its quadratic form is at least the smallest probability times squared norm, by minimizing squared error around a constant. The smallest probability is at least $e^{-D}/m$ along the segment. The upper bound follows by measuring from the range midpoint and using range at most $\sqrt2$ times the norm. Integrating the Hessian with the Taylor weight gives the factors above.

For example take equal-weight binary rows $e_1,e_2,(e_1+e_2)/\sqrt2$ with zero offset and positive-class probabilities $\one/2+c(1,1,-\sqrt2)^\top$ for $0<c<1/(2\sqrt2)$. The gradient at zero is zero because the target deviation is orthogonal to both columns. Thus the optimum for any radius is $1-\sum_i h_2(p_i)/3$ bits although each row alone can be fitted with sufficient radius.

\sect{Budgets and validation}{Resource budgets and the limits of fitting bounds}\label{tech:sec:budget}

\subsection{From an input perturbation to a family of outputs}
Consider a pre-normalized block with fixed masks, lengths and position operators of norm at most one. Use the maximum Euclidean token norm. The map $x\mapsto\Gamma x/\sqrt{\norm x^2/d+\eps}$ has output norm at most $H=\sqrt d\norm\Gamma_{\op}$ and derivative norm at most $D_0=\norm\Gamma_{\op}/\sqrt\eps$. Indeed, before multiplication by $\Gamma$, the tangential and radial derivatives are $1/s$ and $\eps/s^3$ for $s^2=\norm x^2/d+\eps$.

For a bias-free head of dimension $d_h$ with projections $Q,K,V$ use operator norms. Normalized inputs differing by at most $\delta$ give score differences at most $2H\norm Q\norm K\delta/\sqrt{d_h}$ by telescoping the dot product. The softmax derivative from maximum norm to $\ell^1$ is at most one, since its output norm is the mean absolute deviation of the perturbation under the current probabilities, bounded by its standard deviation. Splitting the output difference into changed values and changed probabilities gives the head constant
\[
 L_a=\norm V(1+2H^2\norm Q\norm K/\sqrt{d_h}).
\]
Concatenation, output map $O$ and the residual sum give $1+D_0\norm O(\sum_a L_a^2)^{1/2}$. A normalized feedforward sublayer contributes $1+D'_0L_{\rm ff}$. Multiply through all layers including final normalization for $L_h$. With the same target word pair and row selection, $\norm S\le s_0$ and input separation $d_{ij}$, the contrast row difference is at most $\sqrt2s_0L_hd_{ij}$ by the tensor product formula. Squaring after multiplying by $b$ gives a test in Proposition~\ref{prop:fit}. Offsets that change across the family must be bounded separately. These products may be large. Varying masks or discontinuous routing require different arguments.

\begin{prop}[Local and global enclosures]\label{prop:cover}
If the weighted output Jacobian is $H_J$-Lipschitz on a ball of radius $b$, the optimum over the ball differs from its linearized optimum by at most $cH_Jb^2/2$, with $c=1$ for RMSE or $c=\sqrt2/\ln2$ for normalized average KL in logits.
More generally, cover a branch of legal geometries or backbones by cells with feasible representatives. Assume the readout parameter set and observation distribution are fixed, and corresponding outputs differ from the representative by at most $e_j$ uniformly throughout cell $j$. If representative optima lie in $[l_j,u_j]$, then
\[
 \min_j[l_j-ce_j]_+\le E^*_{\rm branch}\le\min_j u_j .
\]
\end{prop}
\begin{proof}
The RMSE estimate is the reverse triangle inequality. The KL gradient in logits is a probability difference divided by $\ln2$, of norm at most $\sqrt2/\ln2$. Apply weighted Cauchy--Schwarz. Integrating the Jacobian change along a radius bounds the Taylor remainder by $H_Jb^2/2$. Taking infima in either direction proves the first assertion. For a cell use the same feasible readout at its representative to bound cost from below. Representatives themselves give upper bounds. The gap is at most $\max_j(u_j-l_j+ce_j)$ by choosing a cell minimizing the lower endpoint.
\end{proof}
For affine readouts a valid $e_j$ is the supremum of $\norm{\Delta z_0}+b\norm{\Delta A}_{\op}$. For continuous rays the channel difference under a log-density change bounded by $\epsilon_j$ is at most $\tanh(\epsilon_j/2)+\delta_c$ by Theorem~\ref{thm:two}. When peaks can vanish, subtract the two backward equations and use the integrating factor with $|c-x|\le1$ to get $\sum_k\int|\Delta\rho_k|+\delta_c$. Convert these channel bounds to the chosen weighted norm. For perturbed network layers the recurrence is $\delta_{l+1}\le L_l\delta_l+\epsilon_l$ by inserting the old input in the new layer. Finite covers of compact branches with effective uniform continuity and vanishing inner gaps therefore converge, possibly at exponential cost.

\subsection{Training is a feasibility condition}
Write $\mathbf b=(N,B,C,T)$ for Gaussian count, storage, rendering work and training budget, or $(K,B,C,T)$ with visual tokens in the first slot. Let $\cA^+$ cover all feasible protocols, and $\cA^-$ consist of demonstrated feasible ones. Given valid per-protocol bounds $L_a,U_a$ in the same units,
\[
 \inf_{a\in\cA^+} L_a\le D^*(\mathbf b)\le \inf_{a\in\cA^-}U_a .
\]
This follows by set inclusion and pointwise comparison. Observation and fit terms in \eqref{eq:lift} must be paired before optimization. For two endpoints under a worst-end criterion take the maximum within a protocol before minimizing. If a tested subset carries fraction $\pi_0$ of squared-loss weight, its RMSE lower bound is multiplied by $\sqrt{\pi_0}$. Overlapping subsets cannot simply be added.

For the chain, a fixed charge $b_0$ and per-channel vectors $a_\ell$ give the exact minimum of $F$ over integers $0\le q_\ell\le d$ satisfying $b_0+\sum_\ell q_\ell a_\ell\le\mathbf b$ if these charges are necessary and sufficient and include decoding, with $d$ indices. More channels than indices are redundant by Theorem~\ref{thm:chain}. A fixed-geometry linear map through $N$ RGB triples has rank at most $3N$ by factorization. Reoptimizing geometry can change that factorization. Continuous visual tokens have no finite bit capacity without a further interface constraint.

\begin{prop}[Shared training gains]\label{prop:train}
In a coordinate-forwarding protocol choose endpoints $j_i$ and training counts $t_i$ before seeing the source. Charge
$b_0+\sum_i(\sum_{\ell\le j_i}a_\ell+h_i(t_i,j_i))\le\mathbf b$.
Let $W_i(j)=\sum_{v\le j}w_{vi}$. If undelivered unit loss is one, delivered loss is at least $cR_i(t_i)$, and for each design one legal training path jointly realizes at most $C'R_i(t_i)$, the optimum lies between $\min(1,c)$ and $\max(1,C')$ times
\[
 \min_{j,t\ {\rm feasible}}\sum_i
 [W_i(L)-W_i(j_i)+W_i(j_i)R_i(t_i)] .
\]
\end{prop}
\begin{proof}
At fixed design sum the two unit estimates with the receiver weights, then minimize. For an exact example use one shared scalar gain per orthogonal mode, initially zero, with step $\alpha_i\in(0,1)$ on $(1-g_i)^2/2$ and no later rescaling. Each step multiplies $1-g_i$ by $1-\alpha_i$, hence $R_i(t)=(1-\alpha_i)^{2t}$. Independent updates achieve all these values simultaneously.
\end{proof}
A shared network update can couple many coordinates. This argument does not supply rates for supervised fine tuning or policy optimization. An unrestricted refit gives a lower bound on training-constrained performance in loss units. A training upper bound requires a reachable witness.

\subsection{Checks and remaining questions}
\begin{center}
\begin{tabular}{@{}rllr@{}}
\toprule
Thickness & Active colors & Constructed count & Optimal RMSE\\
\midrule
0.1 & White & 1 & 0.528155\\
0.5 & Cyan, magenta, yellow & 3 & 0.424394\\
1 & Both triangles & 6 & 0.367264\\
3 & Red, green, blue & 3 & 0.292702\\
\bottomrule
\end{tabular}
\end{center}
These synthetic values use $R=3$ and Theorem~\ref{thm:hull} with $s_*=1-e^{-A}$ at thickness $A$. They are obtained by minimizing the quadratic on each segment and clipping its scalar minimizer to $[0,1]$. Counts are sufficient, with no claim of minimality. At thickness one the opposite triangle takes about $30.39\%$ of the thickness.

\lead{Loss and partition checks.} The separate audit tests 175 probability pairs on a 647-interval geometric grid and also integrates on the compactified variable $s=t/(1-t)$ by a 128-point Gauss--Legendre rule. It enumerates all 52 partitions of five states. On the 16 partitions with at most two cells, its mixed objective (scene squared loss plus log loss in nats) has minimum $0.444270$ with free decoding and $0.516974$ with prescribed biased heads. 

\lead{RGB certificates.} The rational RGB audit uses four ratios, seven hit probabilities and 64 density--color vertices per case, including endpoint limits, for 1,792 supporting inequalities in the original nine coordinates. 

\lead{Depth allocation.} For the weighted example in Theorem~\ref{thm:water}, truncate at $T_h=5$. The optimum is $0.7989978453$ to ten decimals. Independently optimize schedules in which exactly one of the two labels receives unit correct rate on each equal interval, with cross rate $1/3$. After $j$ steps of size $\Delta$, with $k$ assigned to the first label, survivals are $\exp(-\Delta(k+(j-k)/3))$ and $\exp(-\Delta(j-k+k/3))$. The next reward is the selected survival times its weight times $1-e^{-\Delta}$. Taking the larger sum of immediate reward and continuation value at each state is exact for the grid by backward induction. The gap drops from $2.81\cdot10^{-4}$ at 16 intervals to $2.85\cdot10^{-7}$ at 512. These are implementation checks. They use no clinical records, model checkpoints or GPU measurements.

\subsection{Is an extra degree of freedom worth paying for?}
Suppose a larger budget permits every old solution and some new ones. For example, a moving Gaussian can have zero speed. A new input path can sometimes be disabled. This nesting needs a check when the architecture changes.

\begin{cor}[Value of an optional parameter]\label{cor:gain}
Let $[L_i,U_i]$ bound the optimum $D_i^*$ for budgets $i=0,1$, with the first feasible set contained in the second and the same loss throughout. The gain from the larger budget satisfies
\[
 \max(0,L_0-U_1)\ \le\ D_0^*-D_1^*\ \le\ U_0-L_1 .
\]
The width of this interval is at most $(U_0-L_0)+(U_1-L_1)$.
\end{cor}
\begin{proof}
Nesting gives a nonnegative difference. Subtract opposite endpoints and intersect with the nonnegative axis. Intersection cannot increase the interval width.
\end{proof}
This comparison allows both designs to refit their shared parameters. It avoids crediting a structural change for improvements that were already achievable by training the original model.

\lead{Two decisions.}
Revisit Section~\ref{sec:examples}. Fix $x=0$ for the smaller budget and optimize $z$ in both cases. In the scene this freezes the object's motion. In the video it fixes the attention scores at their offsets. At fixed $x$ the objective is convex in $z$, so one tangent at a feasible point and its true loss suffice. The audit locates that point by bisection on the derivative and rounds both bounds outwards.

\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
 & Optimum with $x=0$ & Gain from freeing $x$\\
\midrule
Scene MSE & $[0.0193889447,0.0193889448]$ & $[0.0009096256,0.0009096258]$\\
Video bits & $[0.9246321439,0.9246321440]$ & $[0.0010334190,0.0010334192]$\\
\bottomrule
\end{tabular}
\end{center}

The video example illustrates the difference between a detectable improvement and a large one. Changing the scores provably helps, yet even the best new head still incurs more than $0.92$ bits per answer. The bound therefore gives a reason to investigate the observations or features before spending more effort on those two parameters.

\lead{Conclusion.}
The common distance identifies two places where information can be lost. The curvature bounds then measure how much a joint refit can recover under explicit admissibility assumptions. The two examples show what a narrow interval means in loss units. For large dynamic scenes and video language models, the main remaining difficulty is to obtain tight curvature bounds over all allowed changes at an affordable cost. Verifying only the directions seen during one training run would leave that question open.

\clearpage
\sect{Output geometry}{How many different predictions must we search?}
\label{sec:output}
Two parameter vectors may be far apart yet give identical answers on every scored input. We now measure the size of a search in the space of predictions. We need three ingredients. A small region must give a tight lower bound. The regions must cover every legal output. Finally we must be able to optimize within them. The last step is essential, even with just one output coordinate.

\subsection{Exactly what a convex hull can hide}
Use the squared norm in Theorem~\ref{thm:lift}, including all weights. Write $d(U,A)=\inf_{z\in A}\norm{U-z}$ and $C_A=\overline{\mathrm{conv}}\,A$. For a finite cover of the nonempty feasible output set $\mathcal Z$ by nonempty subsets $A_j\subseteq\mathcal Z$, put
\[
 L_{\rm hull}=\min_j d(U,C_{A_j})^2,\qquad
 E^*=d(U,\mathcal Z)^2 .
\]
Every element of $A_j$ must be produced by one legal protocol. Convex combinations are used only for the lower bound of Corollary~\ref{cor:support}.

\begin{theorem}[Local hull gap]\label{thm:localhull}
If each $A_j$ has diameter at most $h$, then
\[
 0\le E^*-L_{\rm hull}\le h^2/2 .
\]
If every cell has affine dimension at most $d<\infty$, the sharp bound is $h^2d/(2(d+1))$. A containing ball of radius $R_j$ also gives the cell bound $R_j^2$. It suffices to use a bound for any cell attaining $L_{\rm hull}$.

More precisely, for a compact cell $A$ in a finite-dimensional affine space the worst gap over all targets equals
\[
 \sup_U\{d(U,A)^2-d(U,C_A)^2\}
 =\sup_{x\in C_A}\ \min_{\sum p_i z_i=x}
         \sum_i p_i\norm{z_i-x}^2 ,
\]
where the minimum ranges over finite probability mixtures on $A$.
\end{theorem}
\begin{proof}
For $x=\sum_i p_i z_i$ in a cell's convex hull,
\[
 \sum_i p_i\norm{U-z_i}^2
 =\norm{U-x}^2+\tfrac12\sum_{i,k}p_ip_k\norm{z_i-z_k}^2.
\]
One feasible atom costs at most this average. The variance term is at most $h^2(1-\sum_i p_i^2)/2$, and at most $R_j^2$ by centering first at the ball center. In dimension $d$ use at most $d+1$ atoms. Indeed, given more atoms, move the weights along an affine dependence until one vanishes, preserving the mean and nonnegativity. Then $\sum p_i^2\ge 1/(d+1)$. Take a sequence of means approaching the nearest hull point. The vertices of a regular $d$-simplex of side $h$ and target its barycenter attain equality. Letting $d$ grow proves sharpness of the universal constant.

For the exact statement work in the affine span, since orthogonal target offsets cancel. Let $f(x)$ be the least average of $\norm{z_i}^2$ with mean $x$. The convex hull of $(z,\norm z^2)$ over $A$ is compact by the same finite reduction in one higher dimension. Its lower boundary is $f$, so the minimum exists and the epigraph is closed and convex. The preceding identity gives the upper bound $\sup_x(f(x)-\norm x^2)$. Conversely, for any $x\in C_A$ and $\eta>0$, strictly separate $(x,f(x)-\eta)$ from the epigraph. The separating plane has a nonzero vertical coefficient since $(x,f(x))$ belongs to the epigraph. Thus an affine minorant $2\langle U,y\rangle+b\le f(y)$ has value at least $f(x)-\eta$ at $x$. For $z\in A$ we have $f(z)=\norm z^2$. Hence
\[
 d(U,A)^2-d(U,C_A)^2
 \ge \norm U^2+b-\norm{U-x}^2
 \ge f(x)-\norm x^2-\eta .
\]
Take the supremum and let $\eta$ decrease to zero.
\end{proof}
The right side is the square of Cassels' effective standard deviation \cite{convexification}. The diameter constant agrees with classical sharp variance bounds \cite{limvariance}. For a restricted target family the worst gap can be smaller. In particular, an arbitrary separating vector need not be a legal probability target.

\subsection{One linear optimization per region}
Computing a convex hull is optional. Pick a center $c_j$ for each cell. It need not be a legal prediction. For $z\in A_j$ write
\[
 t_j(z)=\norm{U-c_j}^2+2\langle c_j-U,z-c_j\rangle,\qquad
 \norm{U-z}^2=t_j(z)+\norm{z-c_j}^2 .
\]
\begin{theorem}[A feasible witness from a linear bound]\label{thm:localoracle}
Suppose $\norm{z-c_j}\le R_j$ throughout the cell. Obtain a number $l_j$ and a feasible $z_j\in A_j$ with $l_j\le\inf_{A_j}t_j$ and $t_j(z_j)\le l_j+\eta_j$. Then
\[
 \boxed{\quad [\min_j l_j]_+\le E^*\le \min_j\norm{U-z_j}^2,\qquad
  \text{width}\le R_k^2+\eta_k,\quad k\in\arg\min_j l_j .\quad}
\]
\end{theorem}
\begin{proof}
The remainder is nonnegative everywhere and at most $R_k^2$ at the witness for cell $k$. Evaluate the upper bound there.
\end{proof}
This uses Corollary~\ref{cor:support} locally at $v=U-c_j$. The error is quadratic in the covering radius even if the target is far from that cell. With $A=\{-R,R\}$ and $c=U=0$ the radius term is exact. A global linear oracle alone cannot suffice. The sets $\{-1,1\}$ and $\{-1,0,1\}$ have identical support functions and can return identical extreme points in every direction, but their optimal errors at zero differ by one.

\subsection{The spectrum of feasible outputs}
Suppose the same coefficient vector is used at every receiver, with
\[
 z=z_0+Ax+e,\qquad \norm x\le1,\qquad \norm e\le\beta .
\]
The map $A$ is a known compact linear operator between Hilbert spaces. Its rows include the evaluation weights. For example, an unfolding of the array $A_{\omega v j,i}$ stacks all tasks along the rows and uses one column per shared index $i$. Thus $A^*A=\sum_v A_v^*A_v$, with all contributions acting on the same coefficients. A nonlinear model may use this enclosure if its remainder is certified uniformly. An average covariance from sampled fits does not give such an enclosure.

Let $\sigma_i$ be the decreasing singular values, padding by zeros. Let $P_r$ project onto the first $r$ left singular vectors. For finite rank, use only existing positive axes. The projected ellipsoid $Q_r=P_r A\{x:\norm x\le1\}$ has semiaxes $\sigma_1,\ldots,\sigma_r$. Define
\[
 K_r(s)=\prod_{i=1}^r 2(1+2\sigma_i/s),\qquad s>0 ,
\]
with empty product one. This elementary estimate suffices here. For sharper ellipsoid entropy results see \cite{ellipsoids}.

\begin{theorem}[Spectral cover and accuracy]\label{thm:outcover}
There is a cover by at most $K_r(s)$ cells of radius
\[
 R=\beta+\sqrt{s^2+\sigma_{r+1}^2}.
\]
If $\beta=0$ and the feasible set contains the full ellipsoid, any radius-$R$ cover needs at least $\prod_{i=1}^k(\sigma_i/R)$ balls for each $k$ with positive axes. For $\sigma_i\asymp i^{-p}$, $p>0$, the full ellipsoid has log covering number $\Theta(R^{-1/p})$ as $R\downarrow0$.
\end{theorem}
\begin{proof}
Take a maximal collection of points in $Q_r$ separated by more than $s$. Balls of radius $s/2$ around them have disjoint interiors and lie in the ellipsoid of axes $2(\sigma_i+s/2)$. Indeed after division by $\sigma_i+s/2$ the two summands have norm at most one each. Comparing volumes gives $K_r(s)$. Maximality gives a net. Orthogonality bounds the error for $Ax$ by $\sqrt{s^2+\sigma_{r+1}^2}$. Add $z_0$ to the centers and use the triangle inequality for $e$. Intersect the balls with the feasible set and drop empty intersections. For the lower bound project onto the first $k$ coordinates and compare volumes there.

If $\sigma_i\le C i^{-p}$, take $s=R/2$ and $r=\lceil(2C/R)^{1/p}\rceil$. The logarithm of the product is at most $r\ln 6+p\sum_{i\le r}\ln(r/i)=O_p(r)$ by integral comparison. A matching lower estimate follows by taking all axes at least $2R$. This proves the rate for the full ellipsoid.
\end{proof}

With certified cells and linear solves, Theorem~\ref{thm:localoracle} turns this into a squared-loss interval of width at most $R^2+\max_j\eta_j$. For $\beta=0$ and polynomial decay this requires at most $\exp(O(\eps^{-1/(2p)}))$ cells at tolerance $\eps$. This is an upper bound on region count. A convex ellipsoid itself can be optimized directly. A restricted subset of that ellipsoid can be harder.

\lead{Why the target spectrum cannot replace this assumption.}
Fix a single unit target $U$ and allow $m$ orthogonal unit outputs perpendicular to it. The target has rank one for every $m$, but a ball of radius below $1/\sqrt2$ can contain at most one output. Even the empirical output covariance can be misleading. Assign total mass $\xi$ to these outputs and the rest to zero. Its trace is at most $\xi$, while the same covering obstruction persists. A uniform enclosure controls rare legal protocols as well as common ones.

\lead{A shared-index bound without an SVD of the full model.}
If $Ax=\sum_i a_i x_i$, projecting onto the span of the first $r$ columns gives residual norm at most $(\sum_{i>r}\norm{a_i}^2)^{1/2}$ by Cauchy--Schwarz. When $\sum_i\norm{a_i}^2$ is large this can be loose. For any finite retained block its nonzero squared axes are the eigenvalues of the small Gram matrix $(\langle a_i,a_j\rangle)$. Identical columns across tasks are accounted for by this single matrix. In particular duplicating one receiver with its weight split among copies leaves the Gram matrix unchanged.

\subsection{Constructing the cells without enumerating protocols}
We combine dynamic programming and the merging of nearby records, familiar from discrete multiobjective optimization \cite{knapsack}, with a second pass that preserves all transitions needed by a new linear objective. Consider a finite binary tree. Leaf $i$ chooses an action $a_i$ from a list and contributes an output vector $b_i(a_i)$ with mass $w_i>0$, where $\sum_iw_i=1$. A discrete state at each node carries all information needed to check legality at its parent. Allowed triples of two child states and one parent state are given. The root must be in an accepting state. Examples of states include a total token count and a shared label required to agree across two subtrees. Assume the accepted choices are exactly the legal protocols and
\[
 z=z_0+\sum_i w_i b_i(a_i),\qquad
 \norm{(I-P_r)(z-z_0)}\le q .
\]
A leaf may affect many output coordinates. Overlap and nonorthogonal contributions are allowed. Suppose each projected leaf vector belongs to $Q_r$ above. For example, $b_i=A x_i$ with $\norm{x_i}\le1$ permits $q=\sigma_{r+1}$. Only the projected leaf bound and the root tail bound are needed. Each global choice of shared variables must be consistent in the state transitions.

\begin{theorem}[Two passes on a tree of shared decisions]\label{thm:treecover}
Let $H$ count the maximum number of nodes on a root-to-leaf path, including the leaf. Given $s>0$, use at most $K=K_r(s/H)$ records per node and state. For a nonempty feasible family, exact operations give a feasible protocol and a lower bound within $s^2+q^2$ of its cost. For $n$ nodes, at most $S$ states per node, at most $P$ allowed triples per internal node and $M$ listed leaf actions including state choices, the first pass uses at most
\[
 O\big((M+nPK^2)K\big)
\]
projected distance comparisons. The second can use $O(SK(M+nPK^2))$ scalar comparisons and additions, in addition to computing leaf inner products. These counts exclude vector arithmetic and the cost of producing the state description.
\end{theorem}
\begin{proof}
At each node store representatives of the projected, mass-normalized partial sums. Process each state separately. At a leaf, map each projected vector to the first stored representative within $s/H$, creating one if necessary. At an internal node form all legal child record pairs. Average their representatives using the child subtree masses as weights, and apply the same rule. Save the transition of each candidate to its new record, including candidates that merged. Every representative lies in $Q_r$ by convexity. Separation and the packing argument of Theorem~\ref{thm:outcover} give the stated record count.

If a node has height $h$ in nodes, the true normalized projected sum of every represented assignment differs from its representative by at most $hs/H$. At a leaf this is the rule. At a parent the errors average to at most $(h-1)s/H$ before the new merge. Hence each accepting root record $j$ defines a cell with center $c_j$ equal to $z_0$ plus its representative. The squared radius is at most $s^2+q^2$ by orthogonality.

For each such root record, fix its center throughout a second pass. Give each leaf action cost $2w_i\langle c_j-U,b_i(a_i)\rangle$. Minimize the sum by keeping the least cost at each record over all saved incoming transitions. Induction gives the exact minimum because compatibility depends only on the states and the record transitions are fixed. Backtracking yields one legal assignment in cell $j$. Add the constant $t_j(z_0)$ to obtain $\inf_{A_j}t_j$. Theorem~\ref{thm:localoracle} proves the claim. There are at most $M+nPK^2$ candidates. Each is compared to at most $K$ representatives in the first pass, then processed once per accepting root record in the second.
\end{proof}

\lead{What the dimension bound buys.}
For a balanced tree with bounded state and action counts, fixed $r$, bounded axes, $q=0$ and $s=\sqrt\eps$, the number of comparisons is
$O_r(n(1+\log(n+1)/\sqrt\eps)^{3r})$.
The exponent depends on retained output directions. The number of inputs still matters. If state size grows exponentially, the advantage can disappear. For algebraic data and exact comparisons the construction is effective. One can also use comparison slack, merging within distance $\delta$ and creating a record only when separation exceeds $\delta/2$. With $\delta=s/H$ this replaces $K$ by $K_r(s/(2H))$. Linear solve and evaluation errors must be enclosed separately.

\lead{Using reachable coordinate ranges.}
For each record and each of $m$ output coordinates, propagate its least and greatest attainable sum. At an incoming transition add the two child extrema, then take extrema over incoming transitions. This costs $O(m(M+nPK^2))$ operations. Exactness follows because the same transition allows every pair of assignments in the two child records. Let $B_j$ be the resulting root box and $p_j$ the coordinatewise clipping of $U$ to $B_j$. A second tangent centered at $p_j$ has minimum at least $d(U,B_j)^2$, since $\langle p_j-U,z-p_j\rangle\ge0$ for $z\in B_j$. Maximize the two lower bounds \emph{within} each record before taking the global minimum. Keep the better feasible witness. The original guarantee survives even though the box can contain impossible combinations.

\lead{What an application must supply.}
With fixed opacity, order and geometry, a choice of color at a Gaussian contributes a known vector of weighted pixel changes. Use a finite palette and rescale each vector by $1/w_i$. A video model with a finite choice of evidence per segment and additive responses in the scored space can use the same tree with a token budget. Additivity of logits alone does not give additivity of the lifted log-loss coordinates. Moving occluders, shared nonlinear attention and unrestricted training require a different construction or a certified approximation. A large table of all assignments would satisfy the formal state condition while forfeiting the computational gain.

\subsection{When the final prediction is nonlinear}
An additive representation can feed a nonlinear loss, even when the lifted output does not add. In Theorem~\ref{thm:treecover} let $z$ denote this intermediate vector.

\begin{cor}[Smooth readout and continuous actions]\label{cor:smoothout}
Suppose the composite risk $F(z)$ is differentiable and
$-aI\preceq\nabla^2 F\preceq bI$ on the segments from each center to its represented points, with $a,b\ge0$. A second pass with direction $\nabla F(c_j)$ gives an interval of width at most
\[
  (a+b)(s^2+q^2)/2 .
\]
If instead of a finite list, each leaf has a continuous choice with an effective $\delta$-net of legal contributions for each state, and $F$ is $G$-Lipschitz on the true and discretized outputs, add $G\delta$ to the width by reducing the lower endpoint. The states must capture all compatibility constraints. The projected leaf and tail bounds must hold for the chosen nets.
\end{cor}
\begin{proof}
Put $R^2=s^2+q^2$. Taylor's theorem bounds the error of the affine expansion by $[-aR^2/2,bR^2/2]$. Minimize that affine function in the record as before, subtract $aR^2/2$ for a lower bound and evaluate the same minimizing assignment for the upper bound. For the continuous case replace each leaf by a net point with the same state. The root changes by at most $\sum_i w_i\delta=\delta$. Legal net assignments are themselves feasible. The claimed one-sided correction follows by taking infima.
\end{proof}

For example, take $z$ to be additive logits and $F$ the cross-entropy in bits for a fixed answer distribution, possibly with the target entropy subtracted. For probabilities $p=\sm(z)$ the Hessian in any unit direction $v$ equals $\Var_{i\sim p}(v_i)/\ln2$. The range of the coordinates of $v$ is at most $\sqrt2$ by Cauchy--Schwarz. Centering at the midpoint bounds variance by one quarter of the squared range. Thus $a=0$, $b=1/(2\ln2)$ and the width is at most $(s^2+q^2)/(4\ln2)$. This bound needs no lower probability cutoff. Effective evaluation of tangent costs to a certified tolerance adds the corresponding linear optimization gap. The argument applies to a fixed linear head on additive features. It does not imply additivity through attention.

\clearpage
\subsection{When a feasible witness can certify itself}
One further direction in Corollary~\ref{cor:support} can settle a nonzero interval.

\begin{prop}[Filtering additive alternatives]\label{prop:filter}
Write $z=z_0+\sum_{i=1}^n y_i$ with finite lists of increments and a finite-state legality test in the given order. Given a legal output $w$, let $d=w-U$ and $m_i=\min_{y_i}\langle d,y_i\rangle$. At step $k$ keep only distinct pairs of state and partial sum $x=\sum_{i\le k}y_i$ satisfying
\[
 \langle d,z_0+x-w\rangle+\sum_{i>k}m_i<0 .
\]
The smallest cost among surviving accepted outputs and $w$ is the exact optimum. If at most $B$ pairs survive at any step, and there are at most $J$ extensions per state, at most $nJ\max(1,B)$ extensions are tested.
\end{prop}
\begin{proof}
A strict improvement needs $2\langle d,z-w\rangle+\norm{z-w}^2<0$. The left side of the filter bounds $\langle d,z-w\rangle$ from below for every completion. No improving path is discarded. Equal sums in the same state have identical legal continuations and costs. Counting extensions proves the assertion.
\end{proof}
The filter also works with any smaller certified suffix bound. One sufficient condition for a small surviving set can be read from the directional costs. Put $\Delta=\langle d,w-z_0\rangle-\sum_i m_i\ge0$. Suppose each list has a unique minimizing choice and every other choice costs at least $\lambda>0$ more in this direction. Every surviving prefix then has fewer than $\Delta/\lambda$ nonminimizing choices, by subtracting $\sum_{i\le k}m_i$ in the filter. For lists of size at most $J_0$ and at most $S$ states, the count at depth $k$ is at most
\[
 S\sum_{0\le j\le k,\ j<\Delta/\lambda}\binom{k}{j}(J_0-1)^j .
\]
When $\Delta=0$ the witness is already optimal. A bounded ratio gives polynomial growth, while the general count can still be exponential.

\lead{A reproducible check.}
Take 64 signs with an even number of positive signs. The four vectors
\[
 (23,6,2),\quad(12,-5,-1),\quad(18,4,-2),\quad(8,-7,1)
\]
repeat in this order 16 times. Divide the signed sum and the target $(448,-576,192)$ by 2048. Use a balanced tree, parity as the state and the first $r$ coordinates for merging. Each normalized leaf vector is its signed vector divided by 32. We use coordinate projections here, with the largest discarded leaf norm as $q$. The projected vectors lie in an ellipsoid with axes $\sqrt r$ times the coordinate maxima. The table reports squared costs multiplied by $2048^2$.
\begin{center}\small
\begin{tabular}{@{}ccrrrr@{}}
\toprule
$r$ & $s$ & Root records & First lower & With box tangent & Feasible cost\\
\midrule
1 & $1/2$ & 9 & 61440 & 97344 & 200704\\
2 & $1/2$ & 24 & 126048 & 145424 & 191824\\
2 & $1/4$ & 106 & 174092 & 174208 & 191744\\
3 & $1/4$ & 157 & 173836 & 174860 & 191604\\
\bottomrule
\end{tabular}
\end{center}
The last witness is $(390,-164,56)/2048$. The filter keeps at most 537 partial pairs and ends with 261 distinct accepted sums to check. None beats the witness. A separate enumeration by the four positive counts confirms $191604/2048^2$. The $2^{63}$ legal sign strings have many collisions. This is a test of the certificates, not a runtime claim for generic inputs. The partitions are not nested, so individual lower bounds need not improve with $r$.

\subsection{What extends to a general risk function?}
\begin{cor}[Transfer and coupled tasks]\label{cor:outtransfer}
Suppose a proxy output family and the true family approximate one another within distance $\gamma$ in both directions, with witnesses recoverable from proxy protocols. If $[L,V]$ bounds the proxy squared optimum, the true squared optimum lies in
\[
 \left[\big(\sqrt L-\gamma\big)_+^2,\quad
       \big(\sqrt V+\gamma\big)^2\right]\qquad (0\le L\le V).
\]
For general task risks put $R(a)=(R_v(a))_v$. Suppose a finite list of feasible representatives $a_j$ covers all risk vectors to sup-norm error $h$. If $\rho$ has a known modulus of continuity $\omega$ on the risk range, then $W=\min_j\rho(R(a_j))$ gives $W-\omega(h)\le E^*_\rho\le W$.
\end{cor}
\begin{proof}
Apply the triangle inequality in each direction and take infima before squaring. For the second claim, every feasible risk has a representative costing at most $\omega(h)$ more. Take the infimum and use feasibility of the list.
\end{proof}

For additive risk vectors store a feasible assignment at each record in Theorem~\ref{thm:treecover}. At the root each cell has sup-norm diameter at most the Euclidean bound $2\sqrt{s^2+q^2}$. For the maximum of squared endpoint losses a quadratic guarantee from hull distance alone would be false. Take scalar predictions $\{-a,a\}$ and targets $-1,1$. For $a>0$ the best worst loss is $(1+a)^2$, whereas the convexified choice zero costs one. The gap is linear to first order. The two endpoints must share the same witness.

\lead{Limits of computability.}
The definition in Section~1 alone supplies no algorithm. For any program, allow a natural number $k$ as a protocol. Its scalar prediction is zero if the program halts within $k$ steps and one otherwise. At target zero every individual cost is computable, yet a uniform interval algorithm of width below one would decide halting. Even the containing set $\{0,1\}$ is known. What fails is effective access to its inhabited cells. Thus spectral decay controls the number of regions, while the feasible decision structure determines whether their contents can be certified.

\begin{theorem}[Uniform computation and effective output covers]\label{thm:equiv}
Let $\mathcal Z\ne\varnothing$ lie in a known bounded box in $\R^m$. The following procedures are equivalent for values.
\begin{enumerate}
\item Given a rational target and a rational tolerance, enclose its optimal squared distance to $\mathcal Z$ to that tolerance.
\item Given rational $h>0$, produce a finite rational set $Q$ within Hausdorff distance $h$ of $\overline{\mathcal Z}$.
\end{enumerate}
This concerns all targets in one fixed geometry. The log-loss lift can change geometry with the posterior. Neither procedure need recover a legal protocol.
\end{theorem}
\begin{proof}
Given $Q$, compute its nearest distance and widen by $h$ on either side, clipping below at zero before squaring. A known bound on target and output norms makes the resulting width tend effectively to zero. Conversely, take a rational grid covering the box within Euclidean radius $h/4$. Compute each grid point's distance to absolute error at most $h/8$ by taking square roots of sufficiently narrow nonnegative squared intervals. Retain points with estimated distance at most $h/2$. Every point of the closure is within $h/4$ of a retained point. Every retained point is within $5h/8$ of the closure. Both requirements follow.
\end{proof}

\clearpage
\sect{Nonlinear shared indices}{What survives a nonlinear computation?}
\label{sec:nonlinear}
A nearly opaque foreground can make most changes behind it irrelevant. A later attention query can amplify a small distinction between two earlier tokens. Theorem~\ref{thm:treecover} uses one direction throughout an additive computation. Here we pass a direction backwards through each transition. We keep the displacement introduced by merging records, including its sign. Discarding that displacement would generally incur a first-order loss.

The ingredients have precedents in tree approximations to control \cite{treecontrol}, backward linear bounds on computational graphs \cite{lirpa} and the use of reachability and observability in model reduction \cite{empirical}. We state the assumptions that let these ideas give a two-sided value bound and a legal decision sequence in the same computation.

\subsection{A cut through a computation graph}
Process a finite directed acyclic computation in a fixed order. At a cut, $x$ stores the values still read by later operations. A discrete state stores the budget ledger and other restrictions on future choices. An action selects a transition
\[
   x'=f_e(x)
\]
and a successor discrete state. Copy a value that is still needed. If a weight, an opacity or a selected frame is shared, choose it once and retain it until its last use. All examples scored with the same weights must use the same choices. A final transition computes the scalar objective, including its task aggregation.

Start with one fixed input. Assume finite action lists and finitely many stages. Every represented prefix in a record must admit every outgoing action of that record, and all legal choices must be represented. Terminal acceptance must be exact. These conditions hold for a fixed decision order with a sufficient discrete state. A guard depending on a real value requires a certified decision throughout the record or a legal refinement. Never route a whole record by testing only its center. The real vector may contain a parameter chosen earlier even when its exact value need not be part of the discrete state.

\lead{Forward pass.}
At a given stage and discrete state, group arriving transitions into records. Store a center $c_i$ per record and keep all incoming edges with their original actions. For an edge $e:i\to j$ write
\[
 u=x-c_i,\quad b_e=f_e(c_i)-c_j,\qquad
 x'-c_j=b_e+J_e u+r_e(u),\qquad J_e=Df_e(c_i).
\]
The vector $b_e$ is the signed displacement of the incoming center. For numerical centers, use an enclosure around a computed $b_e$ and charge the enclosure error in $r_e$. A derivative error is handled in the same way. Store a symmetric set $D_i$ containing every reachable deviation $u$ in record $i$. With $D_0=\{0\}$, a sufficient update is
\[
 D_j\supseteq\bigcup_{e:i\to j}\big(b_e+J_e D_i+\mathcal R_e\big),
 \qquad r_e(u)\in\mathcal R_e\quad(u\in D_i).
\]
Extra impossible deviations only weaken the bounds, provided the enclosures remain valid. Bounds may use independently proved invariants. Centers do not need to be legal states.

\lead{Computing the remainders.}
For a coordinate box $|u_k|\le h_{ik}$ and a twice differentiable map with
$|\partial_{kl}^2 f_{e,a}|\le H_{e,akl}$ along the relevant segments, it suffices to take
\[
 \rho_{e,a}=\tfrac12\sum_{k,l}H_{e,akl}h_{ik}h_{il},\qquad
 h_{ja}=\max_{e:i\to j}
 \left(|b_{e,a}|+\sum_k |J_{e,ak}|h_{ik}+\rho_{e,a}\right).
\]
Taylor's integral formula gives $|r_{e,a}|\le\rho_{e,a}$, and induction gives the box. The mixed entries measure interactions. For $f(x,y)=xy$ at $(0,0)$ the Jacobian vanishes, yet the remainder can attain $h_xh_y$. Even the sign of the optimal prediction may depend on that term.

\subsection{Backward directions and a feasible witness}
For a symmetric set $D$ put $m_D(v)=\sup_{u\in D}|\langle v,u\rangle|$. At an accepting scalar output request direction $p=1$. For each request $(j,p)$ and each incoming edge $e:i\to j$, choose a stored direction $q=q(e,p)$ at $i$ close to $J_e^*p$ in $m_{D_i}$. Create one if necessary. Bound the following scalar expression for all represented deviations:
\begin{equation}\label{eq:nonlinerror}
 a_e(p)\le
 \langle J_e^*p-q,u\rangle+\langle p,r_e(u)\rangle
 \le d_e(p).
\end{equation}
For example, a symmetric interval of radius
$m_{D_i}(J_e^*p-q)+\sum_a|p_a|\rho_{e,a}$ works for the box remainder. One-sided curvature can improve it. For fixed $p$ one may enclose the Hessian of $\sum_a p_a f_{e,a}$ directly, retaining cancellations between output coordinates.

\begin{theorem}[Nonlinear shared decisions]\label{thm:nonlinear}
Set $L_0(q)=0$ for every initial request. Compute, with a minimizing incoming edge stored at each step,
\[
 L_j(p)=\min_{e:i\to j}\{\langle p,b_e\rangle+L_i(q(e,p))+a_e(p)\}.
\]
Take $L=\min_{j\ {\rm accepting}}(c_j+L_j(1))$. Follow the stored choices to the input and evaluate the resulting protocol on the original graph, obtaining cost $V$. If $\mathcal P$ denotes the selected sequence of edges and requests, then
\[
 \boxed{\quad L\le E^*\le V,\qquad
 V-L\le\sum_{(e,p)\in\mathcal P}\big(d_e(p)-a_e(p)\big).\quad}
\]
Other legal witnesses can decrease the upper endpoint. A nonnegative objective permits clipping the lower endpoint at zero.
\end{theorem}
\begin{proof}
The quantity $L_i(q)$ bounds $\langle q,x-c_i\rangle$ from below for every prefix reaching $i$. This holds initially. Substituting the forward identity and the lower side of \eqref{eq:nonlinerror} proves it at $j$ after minimizing. For the selected edge, the prefix recovered at $i$ may be continued along that very edge by the legality assumption. The upper side of \eqref{eq:nonlinerror} bounds the excess over the stored value by the previous excess plus $d_e(p)-a_e(p)$. Induct to the accepting record. This also proves that the witness uses one common assignment through all shared operations.
\end{proof}

With exact arithmetic the minimum is finite. Under interval computation, a lower bound on the minimum and an edge within a certified tolerance of it suffice. Add that tolerance to the corresponding path charge and enclose the replay cost outwards. A non-smooth final maximum can be bounded directly over the last box, or smoothed with the explicit $\ln J$ correction in Corollary~\ref{cor:endpoints}.

\subsection{Which singular values count?}
There are two searches. The forward records describe reachable states. Backward records distinguish the ways their errors can affect the final decision. The spectra for these searches can differ substantially.

\begin{theorem}[A pair of spectral covers]\label{thm:paired}
At one stage and discrete state suppose all incoming center images are covered by a finite collection of patches
\[
  z_\ell+A_\ell \mathbb B+\beta_\ell\mathbb B ,
\]
where $\mathbb B$ denotes a Euclidean unit ball of the appropriate dimension. For any ranks $r_\ell$ and radii $s_\ell>0$ the required forward record count is at most
$\sum_\ell K_{r_\ell}(s_\ell;A_\ell)$, with displacement at most
$\beta_\ell+\sqrt{s_\ell^2+\sigma_{r_\ell+1}(A_\ell)^2}$ in patch $\ell$. Here $K_r(s;A)$ denotes the product in Theorem~\ref{thm:outcover} with the axes of $A$.

At a forward record $i$, suppose $D_i\subseteq B_i\mathbb B$ and the incoming backward requests $J_e^*p$ lie in $p_0+C_i\mathbb B$. Then at most $K_k(t;B_i^*C_i)$ backward records suffice to give
\[
  m_{D_i}(J_e^*p-q)\le
  \sqrt{t^2+\sigma_{k+1}(B_i^*C_i)^2}.
\]
The requests here must include those induced by the actual rounded directions at the next stage. A union of patches is handled by summing the counts.
\end{theorem}
\begin{proof}
The first assertion follows from the packing construction of Theorem~\ref{thm:outcover} applied to each patch and assigning each candidate to one covering center. For the second,
$m_{D_i}(v)\le\norm{B_i^*v}$. Apply the same construction to the image of the backward ellipsoid under $B_i^*$. The projected net points lie in the projected ellipsoid and lift to directions $q$ using the retained right singular vectors of $B_i^*C_i$ and the shift $p_0$. No inversion on the kernel is needed. Assign every request to one such point. Alternatively, greedily store actual requests separated by more than twice the stated radius in the seminorm. At most one can lie in each covering ball, giving the same count with twice the tolerance. This last construction also applies to forward images.
\end{proof}

\lead{Producing the patches.}
If a set of incoming centers lies in $x_0+B\mathbb B$ and shares a smooth transition $f$, use
\[
 z_\ell=f(x_0),\qquad A_\ell=Df(x_0)B,\qquad
 \beta_\ell=\tfrac12\sup_{x,\norm v\le1}
                \norm{D^2 f(x)[Bv,Bv]} ,
\]
where $x$ ranges over the patch. This follows by integration along radii. For backward requests, if all later directions on a given edge lie in $p_*+C\mathbb B$, use shift $J_e^*p_*$ and matrix $J_e^*C$. Combine nearby edge families only with a uniform enclosure. Counting one patch per incoming path need not save work. A valid box $h$ in $m$ coordinates gives $B=\sqrt m\,\diag(h)$, though a correlated enclosure can be much smaller.

\lead{A strict reduction.}
Let $B,C$ be orthogonal projections onto the first and last $r$ coordinates of $\R^{2r}$, respectively. Both have rank $r$, yet $B^*C=0$. All backward requests in a translate of the second subspace can use one representative with zero direction error on the first. If the second subspace is rotated towards the first by angle $\theta$ in every coordinate pair, the $r$ nonzero candidate axes are $|\sin\theta|$. The guarantee concerns the actual paired spaces. Separate rank counts cannot detect this improvement.

\begin{cor}[A quadratic accuracy regime]\label{cor:quadraticgraph}
Suppose there are $N$ stages, $\norm{J_e}\le L$, all edge Hessians have bilinear operator norm at most $H$, and forward displacements have norm at most $h$. Put $A_N=\sum_{j=0}^{N-1}L^j$. Assume the maps are $L$-Lipschitz on the relevant segments, the stored backward directions have norm at most $P$, and each direction mismatch has Euclidean norm at most $h$. Then one can certify
\[
 V-L_{\rm lower}\le N(2A_N+PH A_N^2)h^2 ,
\]
where $L_{\rm lower}$ is the lower endpoint in Theorem~\ref{thm:nonlinear}. The same estimate holds if the mismatch is controlled directly by $m_{D_i}\le A_Nh^2$ on the difference of the two directions.
\end{cor}
\begin{proof}
Starting at zero, the forward deviation radius obeys $R_{j+1}\le h+LR_j$, hence $R_j\le A_Nh$. In \eqref{eq:nonlinerror} use a symmetric bound $A_Nh^2+PH A_N^2 h^2/2$ and sum the widths. Greedy storage of actual requests gives $P=\max(1,L)^N$ by backward induction.
\end{proof}
The Lipschitz and Hessian bounds must hold on tubes containing the represented points. If $L>1$, the constant can grow exponentially with depth. Small Jacobians at the centers alone do not control it.

\lead{Counting work.}
With at most $F$ forward records per discrete state, $D$ backward records per forward record, $S$ discrete states per stage and $J$ outgoing choices per record, there are at most $NSFJ$ edges. Each is processed for at most $D$ requested directions at its destination. Linear scans cost $O(NSFJ(F+D^2))$ distance comparisons including forward construction. This excludes forming enclosures, vector operations, and the cost of discovering legal choices. If patch counts, axis bounds and retained ranks are independent of parameter count, raw parameter dimension need not enter the covering exponents. Computing the live vectors still has a cost.

\subsection{Occlusion, attention and residual paths}
\lead{Finite dynamic scenes.}
Fix scored rays at specified times. For one ray and one color channel, a front-to-back step with incoming color $C$, transmittance $T$, opacity $\alpha$ and emitted premultiplied color $b$ is
\[
  (C,T)\longmapsto (C+Tb,\ T(1-\alpha)).
\]
At a cut where $b,\alpha$ are also live variables, the exact second-order remainder against direction $(p_C,p_T)$ is
\[
 \Delta T\,(p_C\Delta b-p_T\Delta\alpha).
\]
For fixed color $c$ with $b=c\alpha$ its absolute value is at most
$|cp_C-p_T|h_T h_\alpha$. This preserves a cancellation lost by separately bounding the two products. If $c$ varies, first compute $b=c\alpha$ with its own product remainder. If the future layers are fixed and all channel intensities including the background lie in $[0,1]$, their final contribution has form $T B$ with $B\in[0,1]$. Replacing that remaining stack changes final color by at most $T$. This attenuation does not suppress a shared parameter's effects on other rays.

For a projected Gaussian use
$\alpha=o\exp(-\tfrac12 v^\top Qv)$, where $v$ is pixel displacement and $Q$ is inverse projected covariance. Along a line in the live variables, with $g=v^\top Qv/2$,
\[
 g'=v'^\top Qv+\tfrac12 v^\top Q'v,\quad
 g''=v'^\top Qv'+2v'^\top Q'v,\quad
 \alpha''=e^{-g}\{o((g')^2-g'')-2o'g'\}.
\]
These identities follow by differentiating with symmetric $Q$. They bound the interaction of motion, scale and opacity on compact boxes. For a nonlinear projection, propagate derivatives through it first. If $Q=S^{-1}$ then $Q'=-QS'Q$ and $Q''=2QS'QS'Q-QS''Q$ by differentiating $QS=I$. Use the line formulas at the Gaussian gate with $Q$ as an input and the chain rule between gates. Uniform bounds require positive depth and a lower eigenvalue bound for $S$, or other explicit enclosures. Different rays can have different orders. A common trajectory must satisfy all order tests, including the renderer's tie rule. A fixed positive separation permits local order certification. Sorting once at an approximate center does not handle an unresolved crossing.

\lead{One attention head.}
For a fixed mask let $w_i=e^{s_i}/\sum_j e^{s_j}$ and $y=\sum_i w_i v_i$. Along a segment suppose
$\max_i |s_i'|\le a$, $\max_i |s_i''|\le b$, and the value vectors and their first two derivatives have norms at most $V_0,V_1,V_2$. With expectations under $w$, differentiating gives
\[
 w_i'=w_i(s_i'-\E s'),\quad
 w_i''=w_i\big((s_i'-\E s')^2-\Var(s')+s_i''-\E s''\big).
\]
Cauchy--Schwarz gives $\sum_i|w_i'|\le a$ and
$\sum_i|w_i''|\le2a^2+b$, so
\[
 \norm{y'}\le aV_0+V_1,\qquad
 \norm{y''}\le(2a^2+b)V_0+2aV_1+V_2 .
\]
For scaled dot products on linear query and key paths, $s_i''=2\langle q',k_i'\rangle/\sqrt{d_h}$. Common score shifts cancel before bounding. Concatenate heads by summing squared norm bounds, then apply the output projection. For variable projection matrices include their bilinear product terms.

\lead{Normalization and residuals.}
For $N(x)=\Gamma x/s$ with $s^2=\norm{x}^2/d+\epsilon_0$ and $\epsilon_0>0$, direct differentiation gives
\[
 D^2N(x)[v,v]=\Gamma\left(
 -\frac{2v\langle x,v\rangle+x\norm v^2}{d s^3}
 +\frac{3x\langle x,v\rangle^2}{d^2s^5}\right).
\]
Since $\norm{x}\le\sqrt d\,s$, its norm is at most $6\norm\Gamma_{\op}\norm v^2/(\sqrt d\,\epsilon_0)$. Centering first is an orthogonal projection and obeys the same bound. A residual $x+f(x)$ has Jacobian $I+Df$ and the second derivative of $f$. In the backward pass add the two incoming directions before merging. For composition $g\circ f$ the second derivative bound is $H_g L_f^2+L_gH_f$ by the chain rule. These rules include fixed-mask residual attention with smooth activations on bounded inputs. They give no depth-independent contraction. The model must retain every key and value still needed by a later query, or certify a replacement.

\subsection{From legal finite decisions to continuous budgets}
\begin{cor}[Effective nonlinear interval]\label{cor:nonlinearbudget}
Fix a budget and a nonempty finite-horizon graph. Assume arbitrarily fine finite restrictions consisting of legal protocols can be constructed. Suppose every full protocol has a restricted counterpart with the same discrete transitions and action errors at most $\delta_i$ at stage $i$. For that pairing assume
\[
 \norm{x_i-\tilde x_i}\le L_i\norm{x_{i-1}-\tilde x_{i-1}}+M_i\delta_i
\]
on valid tubes, starting from a common input. For a final $G$-Lipschitz cost and a restricted interval $[L,V]$ from Theorem~\ref{thm:nonlinear}, one has
\[
 \boxed{\quad L-G\sum_{i=1}^N M_i\delta_i
                \prod_{j=i+1}^N L_j\ \le E^*(\mathbf b)\le V.\quad}
\]
If the sum tends effectively to zero and the restricted graphs admit arbitrarily accurate enclosures and evaluations, the interval can be made arbitrarily narrow. The same conclusion holds for a finite union of certified branches with common budgets and objective.
\end{cor}
\begin{proof}
Iterating the deviation inequality and applying the final Lipschitz bound controls the cost increase for each paired path. Taking infima proves the lower bound. Every restricted witness remains legal. For each finite restriction the graph can at worst retain every prefix separately and evaluate its exact objective to any requested tolerance. With uniform smoothness, Corollary~\ref{cor:quadraticgraph} gives the alternative of merging. Take minima of the lower and upper endpoints over branches.
\end{proof}

The discretization concerns \emph{choices}, not every intermediate activation. On a product of compact coefficient boxes under fixed order and masks, ordinary coordinate nets work if all combinations are legal. For a jointly constrained budget, independent rounding may violate the budget. One needs feasible nets or a repair map with a proved error charge. Training steps may be unrolled, with parameters, optimizer state and randomness handled under the specified protocol. For an expected loss, trajectories with different observed histories may branch only according to permitted information. Optimizing the random seed separately for each example would change the problem.

For finitely sampled dynamic Gaussian rendering these hypotheses give value intervals on compact, order-certified branches. For a fixed finite collection of video prompts they apply to smooth fixed-mask logits and finite legal selection rules. Use the scalar objective directly for a weighted sum. For a worst endpoint, use the smooth maximum $t\ln\sum_v e^{R_v/t}$ and subtract $t\ln J$ from the lower endpoint for $J$ tasks. For a general aggregator with a known modulus use Corollary~\ref{cor:outtransfer}. Population risk, unbounded generation, unverified visibility switches and unknown feasible training sets require additional work.

\subsection{How many live directions are necessary?}
\label{sec:hidden}
Small backward covers alone need not compress the forward state. Ridge approximation using a Lipschitz matrix is studied in \cite{ridge}. Here we bound the cost of deleting directions from both sides. It uses the interaction tensor even when the central Jacobian vanishes.

Fix a ball $\norm x\le R$, $R>0$, about a translated center. Let $F:\R^m\to\R^b$ be the vector to be retained at the next cut, possibly a stack of the required outputs for several outgoing choices. Start with
\[
 F(x)=F(0)+Jx+\tfrac12 H[x,x],
\]
where $H$ is symmetric bilinear with component matrices $H_a$. Let $P$ have $k<m$ orthonormal rows and put $\Pi=P^*P$. Define
\[
 \begin{split}
 e(P)&=\inf_g\sup_{\norm x\le R}\norm{F(x)-g(Px)},\\
 w(P)&=\sup_{\substack{Pv=0\\\norm v=1}}
 \left(\norm{Jv}^2+R^2\norm{H[v,\cdot]}_{\op}^2\right)^{1/2}.
 \end{split}
\]
Use arbitrary decoders $g$ and Euclidean norms. Take the infima over $P$ to define $e_k,w_k$. The number $e_k$ concerns the intermediate map, with its input ball and output norm fixed.

\begin{theorem}[Linear and mixed directions]\label{thm:interaction}
For every $P$,
\[
 \frac{R}{\sqrt{17}}w(P)\ \le\ e(P)\
 \le\sup_{\norm x\le R}\norm{F(x)-F(\Pi x)}
 \le\sqrt2 R w(P).
\]
In particular the dimension-independent constants also apply to the infima. Define the positive semidefinite matrix
\[
 W=J^*J+R^2\sum_{a=1}^b H_a^*H_a,\qquad
 \lambda_1\ge\cdots\ge\lambda_m\ge0
\]
with its eigenvalues in decreasing order. If $\rank H[v,\cdot]\le d$ for every $v$, where $1\le d\le\min(m,b)$, then
\[
 \boxed{\quad
 \frac{R\sqrt{\lambda_{k+1}}}{\sqrt{1+16d}}
 \ \le\ e_k\ \le\
 \sqrt{2}\,R\sqrt{\lambda_{k+1}} .\quad}
\]
The upper bound uses the leading eigenspace of $W$. For scalar output $d=1$ always suffices.
\end{theorem}
\begin{proof}
For a unit $v$ in the kernel, the two inputs $\pm Rv$ are indistinguishable. Subtracting their outputs gives $2RJv$. Any decoder with worst error $E$ therefore has $R\norm{Jv}\le E$. For a unit $u$ use the four points $R(\pm u\pm v)/2$. They are in the ball. For each fixed sign of $u$ the two decoded values agree. The alternating sum cancels every term except $R^2H[u,v]$, so $R^2\norm{H[v,\cdot]}_{\op}\le4E$. Squaring and adding proves the first lower bound.

For the upper bound use
\[
 F(x)-F(\Pi x)=J(x-\Pi x)
      +H[(x+\Pi x)/2,x-\Pi x].
\]
Both the midpoint and the difference have norm at most $R$. Normalize the difference when nonzero and apply Cauchy--Schwarz to the two terms. Finally
$v^*Wv=\norm{Jv}^2+R^2\norm{H[v,\cdot]}_F^2$.
The squared Frobenius norm lies between the squared operator norm and $d$ times that norm. Every kernel intersects the span of the first $k+1$ eigenvectors in a nonzero vector. On a unit vector in this intersection $R^2\lambda_{k+1}\le(1+16d)E^2$. The leading $k$ eigenspace gives $w(P)^2\le\lambda_{k+1}$. Take infima.
\end{proof}

For the single product $F(x)=x_1x_2$ on the unit disk, $J=0$ and $W=I$. Every one-dimensional linear observation has positive worst error. In fact $e_1=1/4$. The mixed test alone gives the lower bound since $H$ swaps the two coordinates. Given $t=(x_1+x_2)/\sqrt2$, the product ranges from $t^2-1/2$ to $t^2/2$. Their midpoint gives worst error at most $1/4$.

\lead{Smooth gates.}
For $J=DF(0)$ and $H=D^2F(0)$, suppose
$\sup_{\norm x\le R}\norm{D^2F(x)-H}_{\op}\le\zeta$
in bilinear operator norm. Taylor integration bounds the uniform discrepancy from the quadratic by $\zeta R^2/2$. The triangle inequality changes $e(P)$ and $e_k$ by at most that amount. The explicit projected evaluation $F(\Pi x)$ has error at most $\sqrt2 R\sqrt{\lambda_{k+1}}+\zeta R^2$ for the leading subspace, since both evaluations can incur a Taylor error. The upper bounds apply to any subset of the ball. The lower bounds require the indistinguishable inputs to be admissible. They do not in general lower bound the optimum for one particular target.

\begin{cor}[A reduced computation with an error budget]\label{cor:reduced}
Fix the final projection to be the identity on the scalar objective. Work backwards through the discrete graph. At each state stack the maps $P_j f_e$ into the retained coordinates of its legal successors, translating by the chosen centers. Apply Theorem~\ref{thm:interaction} and the smooth extension to this stack. Use one common leading subspace $P_i$ for all outgoing choices. Let $\delta_i$ bound the resulting projected evaluation error at stage $i$ uniformly over the states, and let $L_i$ bound the Lipschitz constant of each reduced transition on the needed segments. If the legal decisions are unchanged, initial coordinates are projected exactly and $[\ell,u]$ bounds the reduced optimum, then
\[
 \ell-\Gamma\le E^*(\mathbf b)\le u+\Gamma,\qquad
 \Gamma=\sum_{i=1}^N\delta_i\prod_{j=i+1}^NL_j .
\]
\end{cor}
\begin{proof}
Suppress translations. The reduced edge sends $y$ to $P_j f_e(P_i^*y)$. At the true retained input $P_i x$ the defect from $P_j f_e(x)$ is at most $\delta_i$. At an approximate input the additional error is at most $L_i$ times the previous retained error. Iterate from zero and take infima over the same legal paths in both directions. Replay of the reduced witness on the full graph can tighten the upper endpoint.
\end{proof}
If all retained dimensions are at most $k$ and reduced center images at a state lie in a ball of radius $B$, at most $(1+2B/h)^k$ greedy centers separated by more than $h$ are possible, by disjoint balls of radius $h/2$. Theorem~\ref{thm:paired} can sharpen this isotropic estimate. A sufficient choice of ranks makes $2\Gamma$ fit within the requested width after reserving the search and action discretization errors. Discrete guards cannot be dropped by projection. Retain the full dimension when compression is too expensive.

\lead{One interval for the full problem.}
Let $A$ denote the action discretization charge of Corollary~\ref{cor:nonlinearbudget}, and $W_{\rm path}$ the path width of Theorem~\ref{thm:nonlinear} on the reduced restriction, including numerical errors. Combining the three intervals gives
\[
 \boxed{\quad \ell-\Gamma-A\ \le E^*(\mathbf b)\le u+\Gamma,
 \qquad \text{width}\le W_{\rm path}+2\Gamma+A .\quad}
\]
Here $\ell,u$ refer to that same reduced restriction. All terms are in the units of the final scalar cost. For instance, when optimizing squared loss, take square roots only after forming and clipping the interval. A full-model replay can improve the upper endpoint without changing the lower one.

\subsection{Finite checks with all legal paths known}
\label{sec:numericgraph}
In all tests exactly five of ten ordered actions are positive. In the first two the discrete state counts positives. We merge arrivals in the same state at sup-norm distance at most $h$ from the first matching center and keep all transitions. At the input of each transition we merge backward directions when $\sum_i h_i|p_i-q_i|\le h^2/16$, with $h_i$ the certified coordinate radii. The reported upper endpoint uses the best replay among terminal records.

\lead{Two times on a moving ray.}
At a fixed pixel a splat center is either zero or one pixel away. Its peak opacity is $1/4$ and variance $1/(2\ln2)$, so the two opacities are $1/4$ and $1/8$. A positive sign gives the larger opacity at the first time and the smaller at the second. A negative sign reverses them. The same ten layers, in fixed order, serve both times. Color at index $i=0,\ldots,9$ is $((5i+1)\bmod 9)/8$. Store each opacity for one step before compositing and flush the final layer. The target is $(3/5,1/3)$ with mean squared loss and black background. A separate computation renders every legal path back to front. At $h=1/32$ the interval collapses exactly to
\[
 \frac{73503253426624073}{16212958658533785600}.
\]
The unique optimum is $0101011010$, where one denotes a positive action. At this resolution the incoming opacity is already distinguished. The coarser $h=1/8$ test exercises the mixed remainder and gives only the trivial lower bound.

\lead{Residual attention.}
From $x=0$ one layer uses query $a-x$ for $a=\pm1/2$, keys $\pm1$, values $\pm1/4$, and a residual connection. Thus
\[
 x'=x+\tfrac14\tanh(a-x),\qquad
 F(x)=\ln(1+e^x)-\tfrac35 x
\]
with the loss evaluated after ten layers. The update derivative lies in $[3/4,1]$ and the absolute second derivative is at most $1/2$. The terminal curvature lies in $[0,1/4]$. An independent forward interval evaluation of all 252 paths separates the unique minimizer $0000011111$ from all competitors.

\begin{center}\small
\begin{tabular}{@{}lcrrrr@{}}
\toprule
Graph & $h$ & Terminal records & Peak per stage & Lower & Upper\\
\midrule
Two times & $1/8$ & 1 & 6 & 0 & 0.0045336114\\
 & $1/32$ & 5 & 31 & 0.0045336113 & 0.0045336114\\
 & $1/64$ & 11 & 48 & 0.0044036557 & 0.0045336114\\
Attention & $1/8$ & 2 & 7 & 0.6699612805 & 0.6757526240\\
 & $1/32$ & 11 & 28 & 0.6755880273 & 0.6757526240\\
 & $1/64$ & 20 & 48 & 0.6757526239 & 0.6757526240\\
\bottomrule
\end{tabular}
\end{center}
Decimals are rounded outwards. The records count forward states across all legal counts. At the reported $1/32$ scene and $1/64$ attention settings there were respectively 200 and 356 distinct backward requests evaluated across the graph. These are checks on correctness, not measurements of acceleration. Greedy partitions at different tolerances need not be nested. Intersect intervals for the same problem to keep every previous improvement.

\lead{Numerical enclosures.}
The implementation uses rational arithmetic. On $[0,8]$ it sums the exponential series through degree 42 and bounds the tail by the term of degree 43 divided by $1-x/44$. Negative arguments use reciprocals. For logarithms reduce by powers of two to $y\in[1,2]$ and put $t=(y-1)/(y+1)$. Sum $2\sum_{j=0}^{15} t^{2j+1}/(2j+1)$ and add at most $2t^{33}/(33(1-t^2))$ for the tail. Both estimates follow by geometric domination. The code charges the approximation of the attention center and its derivative separately. All 252 legal choices in each test are also evaluated without record merging.

\lead{A separate check of the interaction spectrum.}
Let $B$ be the symmetric $16$ by $16$ Walsh matrix with entries
$B_{ij}=(-1)^{\langle i,j\rangle_2}/4$ for four-bit indices starting at zero. Orthogonality follows by pairing terms that differ at a bit where two rows disagree. For ten signs $s_i$ take $x=\sum_{i=0}^9 s_i B_{:i}/10$ and $z=Bx$. On the unit ball consider the scalar readout
\[
 F(x)=1+z_0+z_1z_2+\tfrac1{16}z_3z_4.
\]
The central Jacobian sees only $z_0$. In the $z$ basis the matrix $W$ from Theorem~\ref{thm:interaction} has three eigenvalues equal to one, two equal to $1/256$ and eleven zeros. Keeping three directions has certified defect at most $\sqrt2/16$ on the ball. The explicit omitted product improves this to $1/32$ since $2|z_3z_4|\le z_3^2+z_4^2\le1$.

The legal family permits a stronger conclusion. We have $z_i=s_i/10$ for $i<10$ and zero elsewhere. Hence the omitted term has magnitude exactly $1/1600$. The reduced optimum is $89/100$ by taking $s_0=-1$ and $s_1\ne s_2$. Among tied reduced optima one may also take $s_3\ne s_4$ and complete the five positives. The full optimum is therefore exactly
\[
 \frac{89}{100}-\frac{1}{1600}=\frac{1423}{1600}.
\]
An arbitrary reduced minimizer could instead cost $57/64$. The check enumerates the same 252 legal choices and verifies both the uniform defect and the sharper sign restriction. The latter uses extra structure beyond the eigenvalues.

\clearpage
\sect{Task error after recovery}{When does a lost direction cost task accuracy?}
\label{sec:task}
A hidden coordinate can be impossible to reconstruct and irrelevant to the answer. Even a relevant coordinate can return through a skip connection. To use Theorem~\ref{thm:interaction} at the output, we need to know which differences occur, which change the target, and which remain invisible after all later observations.

\lead{Two different experiments.}
In an ensemble experiment a single protocol faces a random state. A receiver cannot learn which state occurred except through its permitted inputs, which include any state-dependent fitted weights it can read. In a single-scene experiment the optimization may choose a different model for that scene. A bound for the first experiment does not automatically constrain the second. We give a separate finite-query test that works with a fixed target and a family of reoptimized models.

\subsection{A complete cut and the price of missing information}
Let $Y$ denote the target vector for squared error, or the full-information posterior vector for a classification task. For protocol $a$ write $M$ for the retained message and $S$ for \emph{all} further state-dependent information available to the answer, including memory, visible indices, retraining information and later requests. Write $D=(M,S)$. Independent seeds can also be included. Every final answer must be a function of $D$. In particular, passing $M$ through deterministic layers creates no extra information. We use the conditional expectation operator $P_D$ on square-integrable random vectors. Throughout this section each law must be the one induced by the protocol being bounded.

\begin{theorem}[Residual task energy]\label{thm:recovery}
Put $Z=Y-P_MY$. The minimum squared loss with free decoding at the complete cut is
\[
 B_D(Y)=\E\norm{(I-P_D)Y}^2
 =\E\norm Z^2-\E\norm{P_DZ}^2
 =\tfrac12\E\norm{Y-Y'}^2,
\]
where $Y,Y'$ are independent copies conditional on the same $D$. For a vector of features $\phi$ define
\[
 C_D=\E[(\phi-P_D\phi)(\phi-P_D\phi)^*],\qquad
 K=\E[(P_D\phi-P_M\phi)(P_D\phi-P_M\phi)^*].
\]
Then $C_D=C_M-K$. If $\widehat Y=b+A\phi$ with constant $b,A$ and $\norm{Y-\widehat Y}_{L^2}\le\eta$, then
\[
 \left|\sqrt{B_D(Y)}-\sqrt{\tr(AC_D A^*)}\right|\le\eta.
\]
If $0\le\kappa\le1$ and $K\preceq\kappa C_M$ on the row space of $A$, one may use $(1-\kappa)\tr(AC_M A^*)$ as a lower estimate for the proxy energy. The least admissible nonnegative $\kappa$ is the largest generalized Rayleigh quotient on that space after omitting zero denominators, with empty supremum zero.
\end{theorem}
\begin{proof}
The message subspaces are nested, so $P_DP_M=P_M$ and the residual splits orthogonally. Conditional expansion of the squared difference gives the copy formula. Applying the same orthogonality to every scalar feature combination proves the matrix equality. The reverse triangle inequality and the norm-one bound for the residual projection prove the approximation estimate. Since $0\preceq K\preceq C_M$, null directions cause no ambiguity. Apply the Rayleigh bound to each row and sum.
\end{proof}

One useful choice is $\phi=(X,\mathrm{vec}(XX^*))$, the actual live state and its quadratic products. The coefficients must describe the \emph{true scored target} on these states within a proved tolerance. A Taylor expansion of an arbitrary candidate network alone gives no such guarantee. Conditional means use the actual probabilities, including rare states. The ratios above track recovery on the task features, in the spirit of conditional-expectation spectra \cite{inertia}. They are not inferred from a Jacobian rank. For finite laws every entry is a sum over occupied transcript cells.

\lead{Beliefs and bits.}
For posterior targets $p$, use loss in bits above full-information Bayes risk. Write $\bar p_D=\E[p\mid D]$. The unrestricted risk is exactly
\[
 B_D^{\rm bit}=\E H_2(\bar p_D)-\E H_2(p).
\]
The reduction from reading $S$ is $\E H_2(\bar p_M)-\E H_2(\bar p_D)$ by conditioning. For a finite alphabet,
\[
 \frac{B_D(p)}{\ln 2}\le B_D^{\rm bit}
 \le \frac{B_D(p)}{\nu\ln 2}
\]
if every relevant positive coordinate of $\bar p_D$ is at least $\nu$ for the upper bound. To prove the lower bound, the Hessian of negative entropy in nats along a zero-sum vector $v$ is $\sum_i v_i^2/p_i\ge\norm v_1^2\ge2\norm v^2$. Integrate along the segment between posterior and mean and use continuity on their common support. For the upper bound use $\ln x\le x-1$ to majorize KL by $\sum_i(p_i-\bar p_i)^2/\bar p_i$. Zero mean coordinates vanish almost surely. When probabilities approach zero the exact entropy formula remains available.

\lead{Taking the infimum correctly.}
For each legal protocol the Bayes residual is a lower bound. Its actual risk adds the squared distance to the conditional mean or the expected KL from that mean to the actual head, by Theorem~\ref{thm:lift}. For any certified per-protocol bounds $l_a$ and feasible costs $u_a$,
\[
 \inf_{a\in\cA(\mathbf b)}l_a\le E^*(\mathbf b)
 \le\inf_{a\in\mathcal W}u_a,\qquad \varnothing\ne\mathcal W\subseteq\cA(\mathbf b).
\]
This notation assumes the specified scalar loss. For a monotone aggregator apply it to the component bounds of the same protocol first. Testing only a trained subset generally gives upper witnesses for the whole family. Taking the largest residual at different cuts is safe for the same risk. Adding several residuals can count the same missing information repeatedly.

\subsection{A task spectrum that survives optimization of the observation}
Suppose the input $X$ has a fixed law, every protocol observes $PX$ for a rank-$k$ orthogonal projection $P$ (possibly followed by coarsening), and $S$ is a further channel. If coarsened, grant the receiver $PX$ as well for a lower bound. Let $Q=I-P$. A concrete test for other input laws is
\[
 G=\E[D\widehat Y(X)^*D\widehat Y(X)],\qquad
 T_Q=\E[D\phi(X)Q D\phi(X)^*].
\]
For $\widehat Y=b+A\phi$, if $C_M\succeq c T_Q$ on the row space of $A$ and the recovery bound in Theorem~\ref{thm:recovery} holds, then
\[
 B_D(Y)\ge
 \left(\sqrt{c(1-\kappa)\tr(QG)}-\eta\right)_+^2 .
\]
Indeed $\tr(AT_QA^*)=\tr(QG)$. For a finite legal catalog these are generalized eigenvalue tests, including the case $c=0$. A positive lower bound of this kind uniform over all real projections is impossible for arbitrary finite data. A generic scalar projection separates any finite set of distinct points, because the colliding directions lie in finitely many proper hyperplanes. With unrestricted decoding the residual can then vanish.

We next derive constants without a per-projection test under one explicit distributional hypothesis. The Gaussian law in the next theorem concerns the \emph{input distribution}. A Gaussian rendering primitive does not imply this law. Gradient-based subspace bounds for multivariate functions are studied in \cite{gradreduce}.

\begin{theorem}[Final risk with a Gaussian observation channel]\label{thm:tasktail}
Let $X\sim N(0,I_m)$ and let $D$ be jointly Gaussian with $X$, allowing noiseless linear coordinates. The conditional covariance $\Sigma=\mathrm{Cov}(X\mid D)$ is constant. Suppose $F(X)=\sum_{j=0}^d F_j(X)$ is a vector polynomial decomposed into orthogonal Hermite degrees. Define
\[
 G_j=\E[DF_j^*DF_j],\qquad
 G_-=\sum_{j=1}^d G_j/j,\qquad G_+=\sum_{j=1}^d G_j .
\]
Then
\[
 \boxed{\quad\tr(\Sigma G_-)\le B_D(F)\le\tr(\Sigma G_+).\quad}
\]
For noiseless $D=PX$ and $d\le2$, writing
$F_a(x)=b_a+J_ax+x^*H_a x/2$ with symmetric $H_a$, one has
\[
 G_+=J^*J+\sum_a H_a^*H_a,\qquad
 B_D(F)=\tr(QG_+)-\tfrac12\sum_a\norm{QH_a Q}_F^2 .
\]
Thus the same matrix as in Theorem~\ref{thm:interaction} at unit scale controls a mean task loss in this experiment.
\end{theorem}
\begin{proof}
Rotate to diagonalize $\Sigma$ with entries $\mu_i\in[0,1]$. Orthogonal changes preserve Hermite degree since they preserve Gaussian measure and each polynomial filtration. In this basis a pair of conditional copies $X,X'$ has independent coordinate pairs with marginal variance one and correlations $1-\mu_i$. Indeed, subtract the linear Gaussian regression on the nondegenerate coordinates of $D$. The residual is Gaussian and uncorrelated with $D$, hence independent, and the two copies share only the conditional mean.

Define normalized Hermites $h_j$ by
$e^{tx-t^2/2}=\sum_{j\ge0}h_j(x)t^j/\sqrt{j!}$. The expected product of two such generating functions with correlation $\rho$ is $e^{\rho ts}$. Comparing coefficients proves orthonormality at $\rho=1$ and gives the pair moment $\mathbf1_{j=k}\rho^j$ otherwise. Differentiation gives $h_j'=\sqrt j\,h_{j-1}$. Tensor products $h_\alpha$ span the polynomials by their leading terms. Writing $F=\sum_\alpha f_\alpha h_\alpha$, the conditional copy identity gives
\[
 B_D(F)=\sum_{|\alpha|>0}\norm{f_\alpha}^2
 \left(1-\prod_i(1-\mu_i)^{\alpha_i}\right).
\]
The factor lies between $\sum_i\alpha_i\mu_i/|\alpha|$ and $\sum_i\alpha_i\mu_i$, by the maximum and sum bounds for a union of independent events with repeated probabilities. The derivative identity identifies the resulting sums with the two traces.

For a noiseless projection the factor is one exactly when a discarded coordinate occurs. The gradient trace counts discarded occurrences with multiplicity. For quadratics the only excess is the degree-two energy with both indices discarded. This equals $\sum_a\norm{QH_aQ}_F^2/2$ by the degree-two basis $h_2(x)=(x^2-1)/\sqrt2$ and the mixed products. Averaging the squared gradients $J_a+x^*H_a$ gives the stated $G_+$.
\end{proof}

\begin{cor}[A budget-level bracket]\label{cor:globaltask}
Write $\tau_k(G)=\sum_{i>k}\lambda_i(G)$ in decreasing order. Suppose every protocol at the budget has a complete Gaussian observation as above with $\Sigma_a\succeq s(I-P_a)$ for some rank-$k$ projection and a common $s\ge0$. Let $\norm{Y-F(X)}_{L^2}\le\eta$. If one legal protocol observing the leading $k$ directions of $G_+$ has $\Sigma_a\preceq t(I-P_a)$ for that projection and its squared fitting cost above its own Bayes risk is at most $\xi$, then
\[
 \boxed{\quad
  (\sqrt{s\,\tau_k(G_-)}-\eta)_+^2
  \le E^*(\mathbf b)\le
  (\sqrt{t\,\tau_k(G_+)}+\eta)^2+\xi .\quad}
\]
The lower bound needs no leading-space witness. For exact polynomial targets, noiseless projections, no further observations, all rank-$k$ projections available and free readout, the ratio is at most $d$ for $d\ge1$ when the lower bound is positive. Both bounds vanish together.
\end{cor}
\begin{proof}
With $G$ positive semidefinite the trace $\tr(PG)$ is at most the sum of the $k$ largest eigenvalues, since the projected squared eigenvector lengths lie in $[0,1]$ and sum to $k$. Apply this to the lower trace and use the specified witness for the upper one. The residual projection changes the square root of each Bayes risk by at most $\eta$. Finally $G_+\preceq dG_-$ and tail traces are monotone by the same variational characterization.
\end{proof}

For $F=X_1X_2$ and $k=1$ the lower endpoint is $1/2$. Retaining $(X_1+X_2)/\sqrt2$ attains it by the exact formula, whereas retaining $X_1$ costs one. If an independent noisy readout of each discarded coordinate has additive Gaussian noise variance $\sigma^2$, scalar regression gives $s=t=\sigma^2/(1+\sigma^2)$. A noiseless bypass gives $s=0$. For a non-Gaussian later channel one can instead apply the theorem at $PX$ and then Theorem~\ref{thm:recovery} with a uniform bound on the fraction of proxy energy recovered. A polynomial approximation must be controlled in the actual law, including its tails.

\subsection{The price of incompatible task directions}
\label{sec:commute}
For quadratic vector targets the degree-weighted tail can miss a cost. The best observation for one coordinate need not preserve the interactions needed by another. This cost has an exact expression, and a spectral test can certify a global optimum without searching all subspaces.

Keep the standard normal input, $1\le k<m$, and put $r=m-k$. For symmetric matrices $X$ define the positive semidefinite self-adjoint operator $\mathcal L$ by its quadratic form
\[
 \langle X,\mathcal L X\rangle_F=\tfrac14\sum_a\norm{H_aX-XH_a}_F^2 .
\]
It annihilates the identity. Let $\gamma$ be any certified nonnegative lower bound on its least eigenvalue on the traceless symmetric matrices. For symmetric $M$ let $s_r(M)$ be the sum of its $r$ smallest eigenvalues. No positivity of $M$ is required.

\begin{theorem}[An interaction correction for the final loss]\label{thm:commute}
For $D=PX$ with complementary projector $Q$ of rank $r$, the exact quadratic Bayes risk is
\[
 B_{PX}(F)=\tr(QG_-)+\langle Q,\mathcal L Q\rangle_F
 \ \ge\ \tau_k(G_-)+\gamma kr/m .
\]
For any candidate rank-$r$ projector $Q_0$ define
$M_0=G_-+2(\mathcal L-\gamma I_{\rm op})Q_0$, where $I_{\rm op}$ is the identity operator on matrices. If every such projection is available and Bayes readout is feasible, the optimal squared task error satisfies
\[
 \boxed{\quad B_0-\big(\tr(M_0Q_0)-s_r(M_0)\big)
     \le E^*\le B_0,\qquad B_0=B_{(I-Q_0)X}(F).\quad}
\]
The lower bound is valid even if only some of these projectors are available. The upper bound requires the displayed witness.
\end{theorem}
\begin{proof}
Here $G_-=J^*J+\sum_a H_a^*H_a/2$. In the decomposition into retained and omitted coordinates, the commutator has two off-diagonal blocks with equal squared norms. Thus the correction is $\tfrac12\sum_a\norm{QH_aP}_F^2$. Splitting $\norm{QH_a}_F^2$ into the two blocks in Theorem~\ref{thm:tasktail} proves the identity. Since $\norm{Q-rI/m}_F^2=kr/m$, removing the scalar part gives the first inequality.

On rank-$r$ projectors one can subtract $\gamma\norm Q_F^2$ and add the constant $\gamma r$. The remaining quadratic form is convex along all fixed-trace differences. In fact subtracting the tangent at $Q_0$ leaves
$\langle Q-Q_0,(\mathcal L-\gamma I_{\rm op})(Q-Q_0)\rangle_F\ge0$.
The tangent is $B_0+\tr(M_0(Q-Q_0))$. Minimize it by the bottom $r$ eigenvectors of $M_0$, as in Corollary~\ref{cor:globaltask}.
\end{proof}

If $Q_0$ spans a bottom eigenspace of $M_0$, the interval closes. This condition is sufficient. Otherwise the gap is computable, and the two lower bounds may be maximized. A certified $\gamma=0$ always works. The positive correction applies when the tasks have no nonzero traceless symmetric matrix commuting with every $H_a$, as follows by compactness of the unit sphere.

\lead{An exact gap missed by the ordinary spectrum.}
Take $F=((X_1^2-X_2^2)/2,X_1X_2)$ and $k=1$. Here $G_-=I_2$. For a traceless symmetric matrix with first row $(a,b)$ the sum of squared commutators is $8(a^2+b^2)$ and its squared norm is $2(a^2+b^2)$. Thus $\gamma=1$ and the risk is exactly $1+1/2=3/2$ for every line. Each scalar component separately can achieve $1/2$, but their best directions cannot be simultaneously chosen. If the same component $X_1X_2$ is requested twice instead, $G_-$ is unchanged and the optimal sum falls to one.

\lead{Returning to a non-Gaussian task.}
Suppose on the same input coordinates the actual input law dominates $c$ times the standard normal law as measures. For every decoder of $PX$, its squared proxy error under the actual law is at least $c$ times its error under the reference law. Taking the infimum preserves this lower bound. If later observations recover at most a fraction $\kappa$ of the proxy residual under the actual law, any nonnegative uniform Gaussian lower bound $L_G$ above gives
\[
 E^*\ge\left(\sqrt{(1-\kappa)c L_G}-\eta\right)_+^2 .
\]
This follows from Theorem~\ref{thm:recovery} and requires the same proxy across protocols or uniform bounds for their individual proxies. A finite empirical law cannot dominate a full Gaussian. The next two tests also apply to finite data.

\subsection{Finite directions without exact collisions}
\label{sec:coupletask}
A continuous reference law can still give a useful bound for a finite collection of targets. The decoder must pay for magnifying tiny differences. We make this price explicit.

\begin{prop}[Transfer across coupled observations]\label{prop:taskcouple}
Suppose for every legal protocol there is a coupling of the actual target and transcript $(Y,D)$ to a reference pair $(F,D_0)$ in the same spaces, with
$\norm{Y-F}_{L^2}\le\eta$ and $\norm{D-D_0}_{L^2}\le\delta$.
If its decoder $g$ is $L$-Lipschitz on the coupled inputs and every reference decoder has squared risk at least $B$, then
\[
 E^*\ge(\sqrt B-\eta-L\delta)_+^2 .
\]
If the same decoder for one legal witness has reference risk $V$, then $E^*\le(\sqrt V+\eta+L\delta)^2$ under its coupling.
\end{prop}
\begin{proof}
For each fixed legal choice, the two $L^2$ residual norms differ by at most
$\norm{Y-F}_{L^2}+\norm{g(D)-g(D_0)}_{L^2}$. Take the infimum for the lower bound and evaluate the witness for the upper bound.
\end{proof}

\lead{A finite family with an asymptotically exact answer.}
Take the incompatible task pair $F$ following Theorem~\ref{thm:commute} and $X\sim N(0,I_2)$. Clip each coordinate to $[-m,m]$ and round to the nearest multiple of $1/m^2$ to get $\widehat X$, for integer $m\ge2$. Score $F(\widehat X)$ under this finite law. Permit every one-dimensional orthogonal observation of $\widehat X$ and every globally $m$-Lipschitz decoder. The direction may be reoptimized for each $m$.

Let $\varphi$ denote the standard normal density. Set
\[
 e_m=\left[4\left((2m^2)^{-4}+48\varphi(m)/m^5\right)\right]^{1/4},
 \qquad a_m=(8^{1/4}+m)e_m+e_m^2/2 .
\]
Then the optimal squared task error satisfies
\[
 \boxed{\quad (\sqrt{3/2}-a_m)_+^2\le E_m^*
 \le(\sqrt{3/2}+a_m)^2 .\quad}
\]
Thus $E_m^*=3/2+O(1/m)$, even though on every such finite grid a suitable scalar observation with unrestricted decoding has zero error.

\begin{proof}
An interior coordinate error is bounded by $1/(2m^2)$. Outside the clipping interval its fourth moment contribution is at most
$2\varphi(m)\int_0^\infty t^4 e^{-mt}\,dt=48\varphi(m)/m^5$.
The inequality $(a^2+b^2)^2\le2(a^4+b^4)$ gives $\norm{\widehat X-X}_{L^4}\le e_m$. The two outputs are the real and imaginary coordinates of the complex square divided by two. Therefore the target perturbation in $L^2$ is at most $8^{1/4}e_m+e_m^2/2$ by Cauchy--Schwarz and $\E\norm X^4=8$. Projection perturbs the scalar observation by at most $e_m$ in $L^2$. Apply Proposition~\ref{prop:taskcouple} for the lower endpoint.

For the upper endpoint choose the first coordinate and use $g(t)=((t^2-1)/2,0)$ on $[-m,m]$, extended constantly on each outside half-line. On the finite inputs it equals the reference conditional mean formula. Compare directly to the \emph{unclipped} reference rule at $X_1$, which costs $3/2$. Its change at $\widehat X_1$ is at most $3^{1/4}e_m+e_m^2/2$ in $L^2$ by the same product estimate. For $m\ge2$ this is at most $m e_m$ since $e_m\le1$ by the displayed formula and $3^{1/4}+1/2<2$. The chosen extension is globally $m$-Lipschitz. Combining the two perturbations gives the upper endpoint.
\end{proof}

\subsection{A fixed-target lower bound for every reoptimized model}
\label{sec:taskgraph}
Even when each retained message is distinct, two nearby messages may be impossible to decode into very different predictions. Work with $n$ scored queries, strictly positive weights $w_i$, and a fixed target matrix $Y$ with one row per query. Write $D_w=\diag(w_i)$. For each edge $e=(i,j)$ let $b_e$ be the difference of the two standard coordinate vectors. Suppose every legal prediction matrix $Z$ satisfies, for one common matrix $P$ depending on the protocol,
\begin{equation}\label{eq:taskedges}
 \norm{b_e^* Z}^2\le r_e+\tr(PA_e),\qquad
 0\preceq P\preceq I,\quad\tr P\le k ,
\end{equation}
where $r_e\ge0$, $A_e\succeq0$ are known. For example, let the downstream map be $L$-Lipschitz on the concatenation of projected features and side inputs. With fixed feature differences $v_e$ and side differences of norm at most $s_e$, take $A_e=L^2v_ev_e^*$ and $r_e=L^2s_e^2$ for an orthogonal projection. A variable feature extractor requires uniform edge bounds, or a cover with separate bounds on each branch. Arbitrary query-specific biases invalidate a bound that omits them. The matrix interval relaxes the projection to the trace-bounded analogue of the Fantope \cite{fantope}.

\clearpage
\begin{theorem}[A graph of task differences]\label{thm:graphlb}
For any nonnegative edge weights $\lambda_e$ set
\[
 H=\sum_e\lambda_e b_e b_e^*,\quad
 K=\sum_e\lambda_e A_e,\qquad
 Z_\lambda=(D_w+H)^{-1}D_wY.
\]
Every legal weighted squared loss is at least
\[
 \boxed{\quad
 \tr\big(Y^*D_w(Y-Z_\lambda)\big)
 -\sum_e\lambda_e r_e-\sum_{i\le k}\lambda_i(K) .\quad}
\]
Here the last sum uses decreasing eigenvalues and $k$ is a nonnegative integer at most the matrix dimension. If $Z_\lambda$ itself has a legal realization with some $P$ attaining the top trace and equality on every edge with positive weight, this lower bound is exact.
\end{theorem}
\begin{proof}
Add the weighted left sides minus right sides of \eqref{eq:taskedges} to the loss. This can only decrease a feasible cost. Completing the square in $Z$ gives the displayed trace at $Z_\lambda$. In the eigenbasis of $K$ the diagonal of $P$ lies in $[0,1]$ and sums to at most $k$. The largest possible $\tr(PK)$ is the stated eigenvalue sum. The equality conditions remove every relaxation.
\end{proof}
The zero choice gives zero. For numerical work, the trace before subtracting the penalties is a weighted quadratic minimum. Let $R=(D_w+H)\tilde Z-D_wY$ at an approximate solution $\tilde Z$. Subtract $\norm R_F^2/\min_i w_i$ from its quadratic value for a safe lower estimate by completing the square again. Subtract an upper enclosure of the eigenvalue sum. This permits early termination with a valid bound. Use probability rows and divide by $\ln2$ for a lower bound on excess log loss by the entropy Hessian inequality. With two scored endpoints one can also test any weighted average below their maximum.

\lead{A nonzero bound even without collisions.}
Let $Y$ consist of the four sign pairs with weights $1/4$. Allow any scalar orthogonal observation of the input and any nonexpansive vector decoder. Take all six edges with $A_e=v_ev_e^*$ for input differences and $r_e=0$. With common weight $(\sqrt2-1)/16$, $Z_\lambda=Y/\sqrt2$ because the complete-graph Laplacian has eigenvalue four on centered columns. Also $K=16\lambda I$. The bound is $(\sqrt2-1)^2$. The relaxed $P=I/2$ attains equality, so no stronger conclusion follows from this relaxation alone. A legal coordinate projection with linear reconstruction costs one. A generic scalar projection distinguishes every pair but that fact gives no control of decoder expansion.

\subsection{Applications with recoverable information}
\label{sec:taskexamples}
\lead{A dynamic color constraint for one fixed scene.}
On two scored rays write the same channel in each rendering as
\[
 z_t=\sum_i c_{it}\alpha_{it}T_{it},\qquad
 T_{it}=\prod_{j\prec_t i}(1-\alpha_{jt}),\qquad t=0,1 .
\]
Assume black background, nonnegative colors, and matched primitives. Suppose for every legal model $c_{i1}\le C_i c_{i0}$, $\alpha_{i1}\le A_i\alpha_{i0}$ and $T_{i1}\le B_i T_{i0}$ with finite constants. Then $z_1\le Rz_0$ for $R=\max_i C_i A_i B_i$, by summing. These inequalities avoid division by zero. For fixed peak opacity and Gaussian exponent $g_{it}$ in Section~\ref{sec:nonlinear}, one can take $A_i=\exp(\sup(g_{i0}-g_{i1}))$. If a set of earlier layers disappears or changes order, $T_{i0}\ge e^{-\Lambda_i}$ implies $B_i=e^{\Lambda_i}$ even then. For a fixed order with all opacities nondecreasing, $B_i=1$. Unrestricted view-dependent colors or hard culling may destroy the bound.

\clearpage
\begin{prop}[Attainable two-time floor]\label{prop:rayfloor}
For targets $(y_0,y_1)$ with equal weights the MSE is at least
\[
 \frac{(y_1-Ry_0)_+^2}{2(1+R^2)} .
\]
For targets $(0,1)$ this is attained for every count budget $N\ge1$ in the following class. All splats have time-independent colors in $[0,1]$, fixed peak opacity, fixed order and fixed projected variance $1/(2\ln2)$. Each projected distance to the pixel moves from at most one to a no larger value. The time-to-time factor is $R=2$.
\end{prop}
\begin{proof}
Apply Cauchy--Schwarz to the prediction errors with test vector $(-R,1)$. Here $g=d^2\ln2$, so the opacity ratio bound is two and transmittance cannot increase. One white splat with peak $4/5$ moving from distance one to zero gives $(2/5,4/5)$, with MSE $1/10$. It is legal for every upper count budget. Additional primitives cannot improve the bound.
\end{proof}

\lead{Two shared opacity factors.}
Consider instead a source with independent fair signs $X_1,X_2$ controlling the opacities $a=1/2+X_1/4$, $b=1/2+X_2/4$. A black layer precedes a white layer at the first time. The order reverses at the second. The scored vector is $((1-a)b,b)$ with average MSE. A fixed selector transmits one sign exactly. An independent binary symmetric channel reports the other sign with flip probability $p\in[0,1/2]$. No other state information is transmitted.

If $b$ is known, only the first coordinate is uncertain. Without the channel its average conditional variance is $(5/16)(1/16)/2=5/512$, using $\E b^2=5/16$. If $a$ is known the second coordinate contributes another $1/32$, giving $21/512$. The channel multiplies either residual by $4p(1-p)$ since the missing sign has posterior mean $(1-2p)$ times its report. Replacing the missing opacity by its conditional mean realizes the Bayes colors in both views. Under this allowed readout the optimum is
\[
 E_{\rm scene}^*(p)=\tfrac5{512}\,4p(1-p).
\]
At $p=1/4$ it is $15/2048$. This is a transmission experiment. A freely refitted single scene need not pay this cost.

\lead{Complementary evidence with a later token.}
For the same two signs ask if they agree. One fixed token reveals one sign and the later channel reports the other. For either fixed choice the posterior correctness probability of the reported parity is $1-p$. The full-information label is deterministic. Hence the optimal excess log loss is $H_2(p)$ bits when the head can return this posterior. At $p=1/4$ one shared binary head with signed logit magnitude $\ln3$ attains the bound, given the reported parity as a feature. A head that can use only affine functions of the two separate signed observations has optimum one bit. Indeed the parity residual at zero logits is orthogonal to the constant and each sign, so the convex logistic objective is stationary there. The difference $1-H_2(1/4)$ is a fitting cost after conditioning on the same transcript. If an adaptive selector may encode the answer in its choice of position, this lower bound must be recomputed including the position.

\clearpage
\subsection{An adaptive video protocol}
\label{sec:adaptivetask}
A decoder can learn from the indices of selected frames and from the stopped length of its own transcript. The following bound charges both. Use $A$ for the random answer, $\omega$ for the full state and $M$ for a common initial message including the question. Suppose every legal protocol then receives a bounded sequence $S_1,\ldots,S_T$ of complete new observations, padded by a stop symbol. Assume $A$ is conditionally independent of the transcript given $\omega$, and all side inputs are accounted for. Let
\[
 R_0=H_2(A\mid M)-H_2(A\mid\omega).
\]
If $I_2(A;S_i\mid M,S_{<i})\le b_i$ uniformly over legal protocols, then
\[
 \boxed{\quad E^*_{\rm bit}\ge (R_0-\textstyle\sum_i b_i)_+ .\quad}
\]
Indeed the entropy chain rule telescopes the decrease in the free-decoding risk and fitting adds a nonnegative term. An observation with at most $m_i$ possible outcomes conditional on the previous observations permits $b_i=\log_2 m_i$. A frame index determined by that history adds no entropy. An index selected with private access to more information must be charged. For example, one unordered set of exactly $k$ indices among $n$ frames can convey at most $\log_2\binom nk$ bits through the selection alone. Payloads need separate bounds. A deterministic residual update on the existing transcript contributes zero. Real-valued embeddings do not have an automatic finite bit charge based on their number of coordinates.

In the parity example the report has conditional information $1-H_2(p)$ about the answer and the bound is attained. With only an affine head the same budget leaves a fitting gap. This distinguishes the cost of missing evidence from the cost of failing to combine available evidence.

\lead{A rule for combining bounds.}
For each certified branch take the largest applicable task lower bound and the lower endpoint from Corollary~\ref{cor:reduced} with its discretization correction. All must refer to the same risk and feasible family. Use the best legal replay as upper endpoint. Take minima over branches only after this intersection. A branch with unrestricted side information may retain only the computational lower bound. The procedure gives narrow intervals when the branch estimates meet, or when the effective refinement conditions of Corollary~\ref{cor:nonlinearbudget} hold. None of the examples implies a uniform positive floor for arbitrary video models or all visibility patterns.

\lead{Reproduction.}
The separate calculation enumerates both sign selectors at five noise levels and 5,184 ordered two-layer renderings. In the quadratic examples it compares conditional-copy integration with the trace formulas and tests the tangent bound on 26 problems with 256 directions each. In the finite approximation experiment the first-coordinate witness has exact risk
$(1-2\mu_2+\mu_4)/4+\mu_2^2$ where $\mu_j=\E\widehat X_1^j$, by independence. Univariate bin probabilities suffice. At mesh parameter $m=32$, the transfer lower estimate is about $1.44357$ and the feasible cost about $1.50000024$. These decimals are numerical checks. The proofs use the analytic estimates above.

\clearpage
\appendix
\sect{Cuts and exact transmission}{From network cuts to exact transmission}\label{sec:transfer}
Consider a finite directed acyclic network with one source and no uncharged input paths. We use two different meanings of capacity.
In the linear model $x$ is centered with $\E xx^\top=I$, messages are linear, and the response is $A_vx$ with task weights absorbed into $A_v$. A channel carries one real coordinate. In the discrete model the source consists of independent fair bits $Z_i$ and each task is scored by marginal log loss in bits. A channel carries one bit of log alphabet size. Neither interpretation converts real dimensions to bits.

Suppose $G_v=A_v^\top A_v$ are diagonal in a common admissible orthonormal basis with diagonals $w_{vi}$. Put $r_{vi}=e_i^\top P_v e_i$ for projection onto the accessible row space. For the bit model set $r_{vi}=I_2(Z_i;M_v)$, and let $w_{vi}$ weight its questions. In both cases the optimum given the messages is
\[
 D(r)=\sum_{v,i}w_{vi}(1-r_{vi}).
\]
Indeed whiteness gives $\E\norm{A_v(I-P_v)x}^2=\tr[G_v(I-P_v)]$. For a fair bit the posterior log loss is $1-I_2(Z_i;M_v)$. Multiple uses of one bit may be aggregated.

\begin{prop}[Fractional shared indices]\label{prop:cut}
For any receiver set $U$ excluding the source and edge capacities $q_e$,
\[
 \sum_i\max_{v\in U} r_{vi}\le\sum_{e\in\partial^-U}q_e .
\]
Place the source at zero and the vertices at points $p_v$ in the plane. Let $\Delta$ be convex-hull semiperimeter, equal to length on a segment. Then
\[
 \sum_i\int_0^1\Delta(\{0\}\cup\{p_v:r_{vi}\ge t\})\,dt
 \le\sum_e q_e\,\ell_e ,
\]
where $\ell_e$ is edge length.
\end{prop}
\begin{proof}
Topological induction makes every receiver in $U$ a function of the incoming messages $M$. Its linear row space is contained in their joint space. Sum the diagonal maxima by bounding each with the corresponding diagonal of the incoming projector, then take its trace. For bits use data processing and
$\sum_i I(Z_i;M)\le I(Z;M)\le H(M)\le\sum q_e$,
where the first step follows from independence and conditional entropy subadditivity. Correlated symbols permit the correction $\sum_i H(Z_i)-H(Z)$ on the right.

Apply the cut inequality to $u^\top p_v>s$ for $s>0$ and a uniform unit direction $u$. Expand each maximum as the integral of its level sets over $0<t<1$. Integrating in $s$ gives the support function of the indicated convex hull. Its mean times $\pi$ is the semiperimeter. Indeed the boundary's total absolute projection is twice the width, and the mean absolute projection of each side is $2/\pi$ times its length. The mean width is twice the mean support. For an edge from $x$ to $y$ the entering thresholds have length at most $[u^\top(y-x)]_+$ with mean $\ell_e/\pi$. This proves the result, including degenerate hulls by limits.
\end{proof}
For a complete shared uniform $2^k$-valued index, use $k$ independent bits to recover the weight $k\Delta$ of \cite{atg}. The bound need not be attained. Two prescribed unit links from one vertex of an equilateral triangle cost two for a common bit, versus semiperimeter $3/2$. Maximizing retained weight under all cuts is a finite linear program after introducing epigraph variables for maxima.

\lead{Correlated observations.}
For deterministic partitions choose any common centered orthonormal basis and use projector diagonals for $r_{vi}$. Incoming messages with at most $m_e$ values jointly span at most $\prod_{e\in\partial^-U}m_e-1$ centered functions. The same cut proof works with this right side, even for dependent features. For an additive planar bound one may use $q_e=(m_e-1)\prod_{f\ne e}m_f$, since a telescoping product bounds each cut by that sum. This relaxation can be very loose. It lets the square-root lower bound in Proposition~\ref{prop:root} use a common basis. Applying the linear-channel rank rule directly to bits would be incorrect.

\begin{theorem}[Chain optimum]\label{thm:chain}
There are $L$ successive stages, each observing only its predecessor, with integer capacities $q_\ell$. If the source can forward the selected coordinates or symbols and optimal local decoding is allowed, in both models the optimum is
\[
 F(w,q)=\min_{\substack{j_i\in\{0,\dots,L\}\\
 \#\{i:j_i\ge\ell\}\le q_\ell\ \forall\ell}}
 \sum_i\sum_{v>j_i}w_{vi}.
\]
This equality compares matched numerical demands and capacities.
\end{theorem}
\begin{proof}
Nested row spaces or data processing give $1=r_{0i}\ge r_{1i}\ge\cdots\ge r_{Li}\ge r_{L+1,i}=0$ and $\sum_i r_{\ell i}\le q_\ell$. Define $z_{ij}=r_{ji}-r_{j+1,i}$. Each index supplies one unit split among endpoints $j$ at costs $\sum_{v>j}w_{vi}$. Route it back from $j$ down to zero on arcs $\ell\to\ell-1$ of capacity $q_\ell$. The load on arc $\ell$ is $\sum_i r_{\ell i}$. Thus the relaxed cost equals $D(r)$. A fractional extreme point would have an undirected cycle of fractional arcs, since integer supplies prevent a vertex of fractional degree one. Perturbing both ways around the cycle contradicts extremality. The bounded flow polytope therefore has an integral minimizer. Forward each chosen coordinate unchanged up to its endpoint, then use its mean or a fair guess. This achieves the integral cost even against arbitrary admissible mixing.
\end{proof}
For any prices $\lambda_\ell\ge0$ a direct lower certificate is
\[
 \sum_i\min_j\left(\sum_{v>j}w_{vi}+\sum_{\ell\le j}\lambda_\ell\right)
 -\sum_\ell q_\ell\lambda_\ell .
\]
Indeed adding the priced capacity violations can only reduce a feasible cost. Linear programming duality gives equality at optimal prices. For example, take
\[
 25w=\begin{pmatrix}7&4&1\\0&4&4\\0&0&5\end{pmatrix},\qquad
 q=(2,1,1),\quad j=(1,0,3),\quad25\lambda=(7,1,0).
\]
The cost and certificate are both $8/25$. Keeping the first two columns initially loses at least $10/25$.

\lead{Noncommuting demands.}
In any admissible common basis let $G_v=\diag(w_{v:})+O_v$. The optimal linear chain cost is between $[F-\tfrac12\sum_v\norm{O_v}_*]_+$ and $F$. Indeed $O_v$ is trace free, so $\tr(O_vP_v)$ is at most the sum of positive eigenvalues, half its nuclear norm. Coordinate truncation has zero cross term. This also gives a one-sided correction for discrete projection cuts with the corresponding partition rank capacities. An upper bound there requires an actual partition.

\sect{Correlated observations}{Correlated observations and spectral realizability}\label{sec:partition}

\subsection{Binary answers}
A second fixed spectrum uses signed posterior means $m_i=\E[Y_i\mid\omega]$ for binary $Y_i\in\{-1,1\}$ with task weights summing to one. Let $R=\sum_i w_i\E\Var(m_i\mid M)$, the corresponding projection residual. This spectrum differs from the square-root spectrum.
\begin{prop}[Binary log loss and residual variance]\label{prop:binary}
If the full state determines each answer, the optimal excess log loss in bits for a given message obeys the sharp bounds
\[
 R\le D_{\log}\le\phi(R),\qquad
 \phi(x)=h_2((1-\sqrt{1-x})/2),
\]
where $h_2$ is binary entropy. For noisy answers,
$D_{\log}\ge R/(2\ln2)$, and when $|m_i|\le b<1$,
$D_{\log}\le R/(2(1-b^2)\ln2)$.
\end{prop}
\begin{proof}
For deterministic labels a cell with mean $z$ has variance $1-z^2$ and entropy $\phi(1-z^2)$. The derivative of $\phi$ is $\operatorname{artanh}(u)/(2u\ln2)$ for $u=\sqrt{1-x}$. Its power series decreases with $x$, so concavity gives the chord lower bound and Jensen upper bound. Mixing certain and fair cells attains the lower bound. Taking a single biased cell attains the upper bound for any prescribed residual. For noisy labels the negative entropy in nats as a function of $m$ has curvature $1/(1-m^2)$. Bound the conditional Taylor remainder on the segment from the mean to $m$ and extend the lower estimate to endpoints by continuity.
\end{proof}

\subsection{Which spectral directions can a message represent?}
\begin{prop}[Spectral tail and partition gap]\label{prop:gap}
Let $G$ have descending eigenvalues $\lambda_j$ in the centered space. For any projection $P$ of rank at most $k$ strictly between zero and the space dimension, set $d=\sum_{j\le k}(1-\norm{Pu_j}^2)$ and $\tau_k=\sum_{j>k}\lambda_j$. Then
\[
 \tau_k+(\lambda_k-\lambda_{k+1})d
 \le\tr[G(I-P)]\le\tau_k+\lambda_1 d.
\]
If $\lambda_k>\lambda_{k+1}$ and $k=m-1$, an unrestricted partition into at most $m$ cells attains $\tau_k$ precisely when
$z(\omega)=(u_1(\omega),\ldots,u_k(\omega))/\sqrt{\pi_\omega}$
takes at most $m$ distinct values. With $s>m$ distinct values separated by at least $\Delta$,
$d\ge \pi_{\min}(s-m)\Delta^2/2$.
\end{prop}
\begin{proof}
The tail energy retained is at most $\lambda_{k+1}d$, since the sum of all squared projected lengths is at most $k$. The omitted leading energy lies between $\lambda_kd$ and $\lambda_1d$. For a partition $d=\E\norm{z-\E[z\mid M]}^2$, which vanishes exactly when $z$ is cellwise constant. Keep one representative of each value at mass $\pi_{\min}$ and refit the centers. This only lowers the cost. For $b$ representatives in a cell their unweighted squared deviations sum to $1/b$ times the sum of squared pairwise distances, at least $(b-1)\Delta^2/2$. Summing proves the claim.
\end{proof}
With free linear features the leading eigenspace always achieves the tail. If a single representation serves several tasks, first sum the Grams. For nested projections $P_1\succeq\cdots\succeq P_L$ with ranks at most $k_v$, take $Z_0=Z_L=0$ and intermediate $Z_v\succeq0$. Then
\[
 \cR(G,P)\ge\sum_v\big\{\tr G_v-s^+_{k_v}(G_v+Z_v-Z_{v-1})\big\},
\]
where $s_k^+$ sums the positive parts of the top $k$ eigenvalues. Add the nonnegative $\sum_{v<L}\tr[Z_v(P_v-P_{v+1})]$ to the retained energy, regroup and maximize each term over rank-limited projectors. The same projected-length argument proves the estimate. For equal $k_v=k$ set $Z_v=\sum_{j>v}G_j$ for $1\le v<L$. This recovers the tail of $\sum G_v$, attainable by sending its top space throughout if implementable.

\subsection{Entropy and correlations}
For labels sorted by weights $w_1\ge\cdots\ge w_n\ge w_{n+1}=0$, a message with $H(M)\le B$ satisfies
\[
 \sum_i w_iH(Y_i\mid M)\ge
 \sum_{j=1}^n(w_j-w_{j+1})[H(Y_1,\ldots,Y_j)-B]_+ .
\]
Expand the left side into prefix sums. Each sum of marginal conditional entropies dominates the joint conditional entropy, which drops by at most $B$ bits. Subtract full-state entropies for excess loss. Combine with other bounds on the same cost by taking their maximum. If $Y_1$ is fair and observable and remaining labels are conditionally independent given $Y_1$, sending that bit attains every prefix bound for $B=1$.

For two fair signs of correlation $0<r<1$ and equal weights, the signed Gram has eigenvalues $(1\pm r)/2$ by the two-by-two covariance calculation. The leading function is proportional to their sum and takes three values. A bit gives optimal quadratic residual $(1-r^2)/2$ and optimal log loss $h_2((1-r)/2)/2$ when both signs are known at source. Indeed the entropy formula just proved applies. Among balanced-cardinality splits, sending either sign retains $(1+r^2)/2$ and sending their product retains zero. Isolating an atom of mass $p$ retains $p/(1-p)$ by the zero unconditional means. Its maximum $(1+r)/(3-r)$ is no larger, by $(1-r)^3\ge0$. These exhaust all nontrivial partitions. At $r=1/2$ the linear tail is $0.25$, the bit residual is $0.375$ and the bit log loss is about $0.405639$.

\subsection{Two finite algorithms}
Suppose a video has three clips and only two can be inspected. Should the second choice depend on the first? The answer depends on whether the downstream model sees the inspection history or only a compressed summary. We give two exact calculations for these different communication rules.

\begin{prop}[Acquisition and recoding]\label{prop:dp}
Given a finite experiment, let probe $a$ reveal $X_a(\omega)$ at nonnegative integer vector cost $c_a$ with positive total cost. Budget $b$ applies to each path. For state subset $S$ let $d(S)$ be its unnormalized optimal constant risk under the original masses. With at most $m$ distinct leaves, one message per leaf, the optimal risk is
\[
 V(S,b,m)=\min\left\{d(S),\
 \min_{\substack{a:c_a\le b,\ m_x\ge1\\\sum_xm_x\le m}}
 \sum_x V(S_x,b-c_a,m_x)\right\},
\quad S_x=S\cap\{X_a=x\},
\]
omitting empty branches. If instead a chain admits arbitrary merges and no further private inputs, let $\cP_0$ be the initial observation partition, $c_v(Q)$ the local optimal cost of partition $Q$, and $m_v$ the alphabet sizes. Put $V_0(\cP_0)=0$ and $V_0=+\infty$ otherwise. Then
\[
 V_v(Q)=c_v(Q)+\min_{P\text{ refines } Q}V_{v-1}(P),
 \quad |Q|\le m_v,\qquad D^*=\min_Q V_L(Q).
\]
Both statements assume legal access to all required tables and free optimal local prediction within the specified protocol.
\end{prop}
\begin{proof}
The first action stops or pays for a probe and allocates disjoint leaf labels. Conditional means and posteriors give $d(S)$ by Theorem~\ref{thm:lift}. Induct on remaining total budget, concatenating minimizing subtrees for the converse. History-dependent actions require carrying their history. For recoding, a deterministic message can only merge predecessor cells, and every merge is a legal remapping. Induction over stages proves the recurrence. Independent random seeds under pathwise caps cannot improve the optimum of an expected sum, since a fixed realization does no worse than the average with its decoder fixed. For a maximum of endpoint expectations retain all nondominated cost vectors, taking their convex hull before minimizing the maximum when public mixing is allowed.
\end{proof}
For independent fair signs $S,U,V$, ask for $U$ when $S=1$ and $V$ otherwise. With two unit probes and four leaves, reading $S$ first and then the selected sign gives zero loss. A fixed pair either misses the selected sign half the time or leaves a fair choice when $U\ne V$, hence costs $1/2$ bit. If merging after acquisition is free, one transmitted answer bit suffices. A cap of two distinct leaves forces one probe and costs $h_2(1/4)$ by observing $U$ or $V$.

\lead{A three-leaf budget.}
For the same signs, three labels allow one branch to split again. Inspecting $S$ first gives zero loss on the expanded branch and one bit on the other, averaging $1/2$ bit. If $U$ is inspected first, the unexpanded branch contributes $h_2(1/4)/2$. On the expanded branch a test of $S$ or $V$ leaves one of its two outcomes unresolved and contributes another $1/4$ bit overall. This is more than $1/2$. The argument for $V$ is identical. Stopping earlier cannot improve the result, because an extra observation can be ignored.

\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Distinct leaves allowed & 1 & 2 & 3 & 4\\
\midrule
Optimal loss in bits & 1 & $h_2(1/4)$ & $1/2$ & 0\\
\bottomrule
\end{tabular}
\end{center}
The count refers to distinct terminal histories. If terminal histories with the same answer can merge, the second recurrence applies after acquisition. The question can then be answered exactly using a two-valued transmitted message.

\clearpage
\sect{Joint realizability}{Joint realizability and the cost of sharing}\label{sec:jointprice}

Two cameras can each be served by one number. Can they use the same
number? Likewise, each video question may be easy given a few frames,
yet there may be no short list that works for all questions. We
measure the extra loss caused by a common choice. The two examples
below use different kinds of observations. Their connection is an
integer count of the inputs missed by an observation.

\subsection{What does a private decoder remove?}
Use the weighted risks of \cite[Eq.~(1)]{tg}. Take a common action
$a\in\cA$ and let $L_v(a)$ be the risk after optimizing a private
decoder. Write $l_v=\inf_{a\in\cA} L_v(a)$ and take nonnegative
weights of sum one. With finite risks,
\[
 \Gamma=E^*-I^*=\inf_{a\in\cA}\sum_v w_v(L_v(a)-l_v).
\]
The decoder can depend on the task, but the sensor cannot. When
each task is privately exact, $\Gamma=E^*$. Otherwise a bound on
the common error has to be paired with information about $l_v$.
For example, two identical tasks pay zero price even if both lose
almost all their energy. The next two models let us test private
exactness directly.

\lead{Two models with a common normalization.}
In the Gaussian experiment, $X$ is standard normal in $\R^m$ and
$a=P$ is a rank-$k$ orthogonal projector. A task is a unit-energy
pure degree-$d$ Hermite response with symmetric coefficient tensor
$T_v$, possibly vector valued. A unit vector power $u^{\otimes d}$
represents the normalized Hermite polynomial $h_d(u^\top X)$.
In the video experiment, each time slot carries an independent fair
sign. The action is one set $S$ of $k$ slots chosen before any sign
is seen. Task $A$ asks for the product of signs in a given $d$-set
$A$. The decoder knows the task, and the selector must serve the
whole distribution of questions. The respective Bayes losses are
\[
 L_v(P)=1-\norm{P^{\otimes d}T_v}_F^2,\qquad
 L_A(S)=\one_{\{A\not\subseteq S\}} .
\]
The first is squared loss by the Hermite conditioning argument of
Section~\ref{sec:task} and T2, Proposition II.1 \cite{jointIndices}.
The second is log loss in bits. One missing fair sign makes the
answer uniform, while seeing all signs determines it. In particular
$I^*=0$ in the video model for $k\ge d$.

\clearpage
\subsection{Bounds from partial interactions}
Let $R_s$ be the weighted mean of the $s$-slot Gram matrices of the
$T_v$. Form each Gram by leaving $s$ input slots free and contracting
the other slots and the output. Set $Q=I-P$. Split each tensor into
orthogonal parts according to which slots lie in $Q$ instead of $P$.
The squared norms, averaged over tasks, define a probability law
for the number $J$ of discarded slots. For video let $J=|A\setminus S|$
and $c_D=\Pr(D\subseteq A)$ under the question weights.
In either case the shared risk at an action is $\Pr(J>0)$, with
\begin{equation}\label{eq:jointmom}
 \E\binom Js =
 \begin{cases}
 \binom ds\tr(R_s Q^{\otimes s}) &\text{Gaussian},\\
 \sum_{D\subseteq S^c,\ |D|=s}c_D &\text{video}.
 \end{cases}
\end{equation}
Indeed each term counts a specified set of missed slots. Symmetry
makes their probabilities equal in the first model.

\begin{prop}[A computable interval for a common action]\label{prop:jointlp}
Given the data through order $1\le r\le d$, minimize and maximize
$\sum_{j=1}^d z_j$ over probability laws $z$ on $0,\ldots,d$
having the moments \eqref{eq:jointmom}, separately at each action.
Call the answers $\ell(a),u(a)$. Let $L=\min_a\ell(a)$ and
$U=\min_a u(a)$. Define $\Delta_{d,d}=0$ and, for $r<d$,
\[
 M=\max_{\deg f\le r,\ |f(1)|,\ldots,|f(d)|\le1} f(0),
 \qquad \Delta_{d,r}=2/(M+1).
\]
Then
\[
 L\le E^*\le U,\qquad L\ge (1-\Delta_{d,r})U.
\]
With taskwise data compute $L_v^-,L_v^+$ in the same way for
each private optimum. In particular
\[
 \max\{0,L-\textstyle\sum_v w_v L_v^+\}\le\Gamma
 \le U-\textstyle\sum_v w_v L_v^- .
\]
If $I^*$ is known, subtract it directly. The resulting width is at
most $\Delta_{d,r}$. Pooled data alone need not determine $I^*$.
\end{prop}
\begin{proof}
For $r=d$ the triangular binomial system recovers the law. Otherwise
interpolation at $r+1$ positive nodes bounds all coefficients, so
a maximizer $f$ exists. The polynomial $(M-f)/(M+1)$ vanishes at
zero and lies in $[1-\Delta_{d,r},1]$ at positive nodes. Its expectation
depends only on the stated moments, hence lies between
$(1-\Delta_{d,r})\Pr(J>0)$ and $\Pr(J>0)$. Apply this first to the
two endpoints at each action and then minimize. The private interval
follows by subtraction. The factor concerns $E^*$ and does not in
general survive subtraction of a positive baseline.
\end{proof}

\clearpage
\lead{Computing the outer minimum.}
The video problem is finite. For Gaussian data, the two linear
program values are continuous piecewise affine functions of the
moment vector on its feasible polytope. Indeed the dual variables
are coefficients of polynomials in the binomial basis bounded below
or above by the indicator at the $d+1$ nodes. Both dual polyhedra
are pointed by interpolation and have finitely many vertices.
Taking their optimal envelopes proves the assertion. For a vertex
$b=(b_s)_{s=0}^r$, its expectation has Lipschitz constant at most
\[
 C_b=\sum_{s=1}^r |b_s|\,s\binom ds
\]
in projector operator norm. Telescope $Q^{\otimes s}$ and use
$\tr R_s=1$. Thus an $\eps$-net costs at most $\eps\max_b C_b$ in
each endpoint. For example, round every entry of an orthonormal
$m$ by $k$ frame on a mesh $\eps/\sqrt{mk}$, $0<\eps<1$, and take
the column spans of the full-rank rounded frames. The Frobenius
perturbation is at most $\eps/2$, so the rounded copy has full rank
and every original unit vector lies within $\eps/2$ of its span.
The largest sine of the principal angles equals the projector
distance by the two-plane decomposition. This gives effective
intervals for exact rational data, with no polynomial time claim.

\lead{A cheaper spectral test.}
Write $G=R_1$ and for $d\ge2$ let
\[
 \langle Z,\mathcal L Z\rangle_F
 =\tfrac12\sum_v w_v\norm{(Z_1-Z_2)T_v}_F^2
\]
on real symmetric matrices, with subscripts indicating slots.
Let $\gamma$ be a nonnegative lower bound on its least eigenvalue
on the traceless subspace. If $P_0$ keeps the top $k$ directions
of $G$ and $Q_0=I-P_0$, then
\begin{equation}\label{eq:jointspectral}
 \tau_k(G)+\gamma k(m-k)/m\le E^*
 \le \min\{1,\tau_k(G)+(d-1)\langle Q_0,\mathcal L Q_0\rangle_F\}.
\end{equation}
Indeed $\tr(QG)=\E J/d$ and the quadratic form at $Q$ equals
$\E[J(d-J)]/[d(d-1)]$ by symmetry. The difference between
$\one_{\{J>0\}}$ and $J/d$ lies between one and $d-1$ times the
latter integrand. Remove the trace of $Q$, which $\mathcal L$
annihilates, and minimize the linear term. This is the pooled
form of T2, Theorem II.2. At $d=2$ it gives precisely the
interaction in Theorem~\ref{thm:commute}. The LP can use orders
beyond this pair test.

\clearpage
\subsection{A sharp ambiguity even when every task is easy}
The count constant survives two changes of model. In one, every
individual response uses just two Gaussian directions. In the other,
the optimizer can choose any set of video slots. In both, the private
risk is exactly zero.

\begin{theorem}[Sharp diameter of the sharing price]\label{thm:jointdiam}
Fix $1\le r<d$. Compare two instances of the same model at the same
budget, with matching data in \eqref{eq:jointmom} in the sense below.
In each row the supremum of $|\Gamma-\Gamma'|$ is $\Delta_{d,r}$,
and the supremum of the larger to smaller positive price ratio
is $(1-\Delta_{d,r})^{-1}$.
\begin{center}\small
\begin{tabular}{@{}p{.22\linewidth}p{.24\linewidth}p{.45\linewidth}@{}}
\toprule
Model & Fixed budget & Matched data and restrictions\\\midrule
Gaussian & Any $k\ge2$ & Same weights and every task's $R_s$ for
$s\le r$. Each vector task lives on at most two input directions.\\
Video parity & Any $k\ge d$ & Same pooled $c_D$ for $|D|\le r$.
Individual questions need not agree.\\
\bottomrule
\end{tabular}
\end{center}
The number of tasks and ambient dimension may grow. For every
$n\ge\max(k,d)$ there are pairs with price gap at least
$\Delta_{d,r}-k/n$.
\end{theorem}
\begin{proof}
The upper bounds follow from Proposition~\ref{prop:jointlp}.
For the reverse direction, evaluation at zero on polynomials of
degree at most $r$ can be written as $\sum_{j=1}^d c_j f(j)$
with minimum $\sum_j|c_j|=M$ by finite LP duality.
The signed measure $\delta_0-\sum_j c_j\delta_j$ kills all such
polynomials. Its two parts have mass $(1+M)/2$ each. Normalize
them to laws $p,u$ with $p_0=\Delta_{d,r}$ and $u_0=0$.
This uses only the count construction in Step 1 of T2, Theorem III.1.

\lead{Gaussian tasks.}
For either law $z$, take $n$ equally weighted tasks indexed by $i$,
with orthonormal inputs $e_0,\ldots,e_n$. Task $i$ has output $j$
equal to the normalized symmetric word with $d-j$ copies of $e_0$
and $j$ copies of $e_i$, multiplied by $\sqrt{z_j}$. Each task
is recovered from $e_0,e_i$. Its $s$-slot Gram is diagonal in the
normalized word basis. For the word with $a$ private letters the
diagonal entry is
\[
 \sum_j z_j\binom ja\binom{d-j}{s-a}/\binom ds .
\]
Grouping the words by the retained locations proves this formula,
since different complementary counts are orthogonal. The summand
apart from $z_j$ is polynomial of degree at most $s$. Thus even
the separate task matrices match.

\clearpage
For any rank-$k$ projector enlarge its range by $e_0$. Write the
resulting projector as $e_0e_0^\top+H$, where $H$ is an orthogonal
projector of rank at most $k$ on the private coordinates. This
enlargement can only increase retained energy. Within task $i$,
the retained fraction for word $j$ is now $\norm{He_i}^{2j}$,
with value one for $j=0$. Therefore the optimal shared gain satisfies
\[
 z_0+(1-z_0)(k-1)/n\ \le\ 1-E^*
 \ \le\ z_0+(1-z_0)k/n .
\]
The lower endpoint uses $e_0$ and $k-1$ private axes. For the upper
endpoint use $\sum_i\norm{He_i}^2\le k$.

\lead{Video questions.}
Use a core of $k$ slots and a tail of $n$ slots. Draw $j$ from $z$,
then draw a uniform $(d-j)$-subset of the core and an independent
uniform $j$-subset of the tail. Their union is the question.
For any specified $D$ with $a$ core and $b$ tail slots,
\[
 c_D=\sum_j z_j\,
 \frac{\binom{d-j}{a}}{\binom{k}{a}}
 \frac{\binom{j}{b}}{\binom{n}{b}},\qquad a+b\le r .
\]
Again this matches by polynomial degree. A mask with $h$ tail
slots gives the following exact computation, with impossible
binomial choices valued at zero:
\[
 1-E^*=\max_{0\le h\le k}
 \sum_j z_j
 \frac{\binom{k-h}{d-j}}{\binom{k}{d-j}}
 \frac{\binom{h}{j}}{\binom{n}{j}}.
\]
Taking the whole core gives $z_0$. When $j>0$, containing even
one uniformly designated tail member has probability $h/n\le k/n$.
Hence $1-E^*\le z_0+(1-z_0)k/n$ also in this model.

In both cases the two prices converge to $1-\Delta_{d,r}$ and $1$,
and the finite gap follows by comparing the core witness with the
upper bound for $u$. Both prices are positive for sufficiently
large $n$, giving the ratio as well.
\end{proof}

\lead{A small video check.}
Take $d=k=3$, $r=2$, $n=9$. The even and odd binomial laws are
$(1,0,3,0)/4$ and $(0,3,0,1)/4$. The first best mask keeps the
core. The second keeps two core slots and one tail slot. The
prices are $3/4$ and $35/36$ bits. Both models have identical
singleton and pair inclusion probabilities. A selector that sees
the question before picking the three slots would pay zero in
both cases. The order of decisions is essential.

\clearpage
\begin{cor}[Scalar tasks with identical private curves]\label{cor:jointphase}
At $r=d-1$, $d\ge2$, the Gaussian suprema of
Theorem~\ref{thm:jointdiam} hold even for scalar tasks with
identical private loss curves at every rank. Their individual
support spaces and hence all their mutual principal angles agree.
\end{cor}
\begin{proof}
For each $i$ put $u_i=(e_0+e_i)/\sqrt2$ and $v_i=(e_0-e_i)/\sqrt2$.
Compare the two systems with scalar tensors
\[
 T_i^\pm=(u_i^{\otimes d}\pm v_i^{\otimes d})/\sqrt2 .
\]
Contracting even one slot kills the cross terms because
$u_i\perp v_i$. Their first Grams are half the same plane
projector. A private line captures at most $1/2$ by
$|a^d\pm b^d|\le a^2+b^2\le1$ for its two coordinates,
with equality on $u_i$. Two readings suffice for either sign.
Rank zero has unit loss. This proves the private claims.

The positive sign has squared all-core coefficient $2^{1-d}$,
and the negative sign has none. After enlarging by $e_0$,
components with different counts of $He_i$ stay orthogonal,
so the previous gain bounds still apply. Finally the unique
evaluation formula of degree $d-1$ has coefficients
$(-1)^{j+1}\binom dj$ by finite differences. Thus
$M=2^d-1$ and $\Delta_{d,d-1}=2^{1-d}$.
\end{proof}

\lead{Why a private curve is insufficient.}
The same private measurement can be relabeled by a different
rotation for each task. No such rotation is free once they share
an observation. The examples do not contradict the zero scalar
ambiguity at $r=d-1$ in T2. Here the joint target has multiple
outputs and the quantity compared is the cost of sharing.

\lead{When the baseline is positive.}
In the same construction with $d=2$ and $k=1$, write
$a=|\langle e_0,x\rangle|^2$ for the core weight of the observed
unit vector $x$. The minus system retains $2a(1-a)/n$ on average.
The plus system reaches the private gain $1/2$ by reading $e_0$.
Hence
\[
 \Gamma_+=0,\qquad \Gamma_-=\tfrac12-\tfrac1{2n}.
\]
A finite ratio bound for $E^*$ cannot be applied to the two prices
after subtracting $I^*=1/2$.

\clearpage
\subsection{When principal angles determine the answer}
A complementary positive result allows arbitrary interactions inside
each of two subspaces. Let $U,V$ denote $k$-planes with all principal
angles equal to $\theta\in[0,\pi/2]$. Each supports a unit tensor
$T_i$ of degree $d_i\ge1$, with output multiplicity allowed. Let
$w,1-w$ be the two weights. A common observation has rank $k$.
For $i=1,2$ put $U_1=U,U_2=V$ and
$\epsilon_i=\tfrac12\norm{R_{1,i}-P_{U_i}/k}_1$, where the norm
is the sum of singular values. Define
\[
 M(\theta)=\max_{0\le x\le\theta}
  \{w\cos^{2d_1}x+(1-w)\cos^{2d_2}(\theta-x)\}.
\]

\begin{theorem}[Two isoclinic task spaces]\label{thm:jointangle}
Under these hypotheses,
\[
 \boxed{
 [1-M(\theta)-w\epsilon_1-(1-w)\epsilon_2]_+
 \le \Gamma=E^*\le 1-M(\theta).}
\]
For isotropic first Grams the formula is exact at every degree
and rank. A common rotation by a maximizing angle attains it.
\end{theorem}
\begin{proof}
Each task is privately realizable. For a candidate plane $W$,
diagonalize $A=P_{U_i}P_WP_{U_i}$ on $U_i$. Its eigenvalues
are $\lambda_j=\cos^2\alpha_j$ for the principal angles.
The retained energy is $\langle T_i,A^{\otimes d_i}T_i\rangle$.
In each basis word replace the product of its eigenvalues by
the arithmetic mean of their $d_i$th powers using AM--GM.
By slot symmetry this gives
\[
 \langle T_i,A^{\otimes d_i}T_i\rangle
 \le\tr(R_{1,i} A^{d_i})
 \le k^{-1}\sum_j\cos^{2d_i}\alpha_j+\epsilon_i .
\]
The last inequality uses $0\preceq A^{d_i}\preceq I$ and the trace-zero
difference of two unit-trace matrices.

Write $\alpha_j,\beta_j$ for the angles of $W$ to $U,V$,
respectively, in increasing order. The first $j$ principal
directions in $W$ for $U$ intersect the first $k+1-j$ for $V$
in a nonzero vector. A unit vector there has angle at most
$\alpha_j$ to $U$ and $\beta_{k+1-j}$ to $V$. The spherical
triangle inequality gives $\alpha_j+\beta_{k+1-j}\ge\theta$,
since even the smallest angle from $U$ to $V$ is $\theta$.
Decreasing these two nonnegative angles to have sum $\theta$
can only increase their cosine powers. Each weighted pair is
therefore bounded by $M(\theta)$.

\clearpage
Choose principal vectors $u_j,v_j$ with
$\langle u_i,v_j\rangle=\cos\theta\,\delta_{ij}$. For $\theta>0$
write $v_j=\cos\theta\,u_j+\sin\theta\,z_j$, with the $z_j$
orthonormal and perpendicular to $U$. Take $W$ spanned by
$\cos x\,u_j+\sin x\,z_j$ at a maximizing $x$. Each compression
is a scalar matrix, respectively $\cos^2 x\,I$ and
$\cos^2(\theta-x)I$. Every tensor therefore attains the stated
gain in its own space. For $\theta=0$ take $W=U$.
\end{proof}

\begin{cor}[Unequal principal angles]\label{cor:jointspread}
For angles $\theta_j$ with $\theta_0=\min_j\theta_j$, let
$x_0$ maximize $M(\theta_0)$. The preceding lower bound with
$\theta_0$ remains valid. An upper bound is
\[
 E^*\le 1-w\cos^{2d_1}x_0
 -(1-w)\cos^{2d_2}(\max_j\theta_j-x_0).
\]
The width is at most $w\epsilon_1+(1-w)\epsilon_2+
 (1-w)\sqrt{2d_2}(\max_j\theta_j-\theta_0)$.
\end{cor}
\begin{proof}
The intersection argument needs only the minimum angle.
Rotate every principal pair by $x_0$ toward its second vector,
leaving common directions fixed when $x_0=0$. The smallest
second compression eigenvalue is $\cos^2(\max_j\theta_j-x_0)$.
Use its $d_2$th power on every word. For $p=2d_2$,
$p\sin x\cos^{p-1}x\le\sqrt p$ by maximizing the square
at $\sin^2 x=1/p$. Apply the mean value theorem.
\end{proof}

\lead{A computable angle.}
For algebraic sines, cosines and weights, tangent substitution turns
the maximization into rational function optimization on an interval.
When $\theta=\pi/2$ include the endpoint at infinity.
For equal weights and $d_1=d_2=2$, put $c=\cos\theta$.
Writing $z=\cos(2x-\theta)$ gives the quadratic
\[
 M(\theta)=\max_{c\le z\le1}
 \frac{4-2c^2+4cz+2(2c^2-1)z^2}{8}.
\]
For $c\ge1/2$ the bisector is optimal. For $0\le c<1/2$ the
maximum occurs at $z=c/(1-2c^2)$, away from the bisector.
Thus averaging projectors as in the linear setting
\cite{jointProjectors} need not minimize the nonlinear loss.

\lead{The transition at any degree.}
For equal weights and $d_1=d_2=d\ge2$, the bisector is optimal
exactly when $\cos\theta\ge1-1/d$. To see this, assume $\theta>0$,
set $t=\tan^2(\theta/2)$ and $y=\sqrt t\,|\tan(x-\theta/2)|$.
Up to a positive constant maximize
\[
 \frac{\sum_{j=0}^d\binom{2d}{2j}z^j}{(t+z)^d},
 \qquad z=y^2\in[0,t^2].
\]
After multiplying the derivative by $(t+z)^{d+1}$, the coefficient
at $z^j$, $0\le j<d$, has the sign of
$t-(2j+1)/(2d-2j-1)$ by adjacent binomial ratios.
For $t\le1/(2d-1)$ all are nonpositive and the polynomial is
strictly negative for $z>0$. Otherwise the derivative at zero is
positive, and there is at most one positive root by the single
sign change bound. This proves the threshold and gives a scalar
search for the asymmetric optimum.

\clearpage
\subsection{Matching evidence statistics within each task}
One might object that the video construction matches only pooled
statistics. We can also treat a task as a distribution of questions.
The shared encoder stores a clip before the task is revealed. In
the private comparison the encoder knows the task, but neither
encoder knows the question within that task. Both decoders are given
the task and the actual question. All masks are fixed independently
of the signs.

\begin{theorem}[Taskwise matching for video]\label{thm:jointvideo}
For every $k\ge2d$ the two sharp suprema in
Theorem~\ref{thm:jointdiam} still hold among video systems with zero
private loss and matching inclusion probabilities through $r$
\emph{within every task}. At $k=d$ and $r=d-1$ there are systems of
$n$ tasks with identical private curves at all budgets for which
\[
 \Gamma_+=0,\qquad \Gamma_-=2^{1-d}(1-1/n).
\]
Thus already at $k=d$ the sharp additive supremum among systems with
matched private curves and taskwise order-$(d-1)$ data is $2^{1-d}$.
\end{theorem}
\begin{proof}
Take $n$ equally likely tasks, one core of size $d$ and disjoint
private tails of size $d$, one per task. Within task $i$ draw from
the core and its own tail using $p$ or $u$ as before. The same
inclusion calculation, with both population sizes $d$, gives
taskwise matching. The union of the two pools fits the private
budget. If the shared mask takes $b_i$ private slots in task $i$,
the chance of covering a nonempty tail is at most $b_i/d$.
Thus the gain lies between $z_0$ and $z_0+(1-z_0)k/(nd)$.
Let $n$ grow and apply the pooled upper bounds.

For the second claim pair core slot $j$ with slot $j$ in the private
tail. Task $i$ chooses one slot from each pair uniformly subject to
an even (plus) or odd (minus) number of private choices.
Any $s<d$ specified slots have inclusion probability zero for a
conflict or an unavailable slot, and $2^{-s}$ otherwise. Swapping
the two members of the first pair maps the private problems into
each other at every budget. A size-$d$ mask can cover just one
distinct question, of mass $2^{1-d}$ within its task. The all-core
question is available in every plus task. Every minus question
uses a private slot and so belongs to just one task. Subtracting
the private loss proves the formulas. For the upper bound equal
private curves cancel, so Proposition~\ref{prop:jointlp} applies.
\end{proof}

\clearpage
\subsection{Two calibrated experiments and their limits}
\lead{Two Gaussian splats per sightline.}
Consider $k$ isolated pairs of Gaussian splats on black observed
from opposite sides. Each contributing layer has peak opacity
$0<a<1$ on its paired ray, and all other pairs have zero contribution
there under a fixed local footprint rule. Put $b=1-a$. The two
view orders give centered image coordinates
\[
 Y_{1j}=a(X_j+bX_{k+j}),\qquad
 Y_{2j}=a(bX_j+X_{k+j}),\qquad 1\le j\le k .
\]
Take independent standardized color perturbations. The two normalized
view matrices have orthonormal rows and cross Gram
$2bI/(1+b^2)$. They give isoclinic planes. With a rank-$k$ linear
message and equal view weights, private error is zero. Theorem
\ref{thm:jointangle} at degree one gives relative loss
$(1-2b/(1+b^2))/2$. Indeed the cosine addition formula makes the
bisector optimal. Restoring variance $a^2(1+b^2)$ gives
\[
 \boxed{\Gamma_{\rm per\ ray}=a^4/2.}
\]
At $a=1/2$ with colors $(1+X_i)/2$ rather than unit perturbations
this becomes $1/128$, as in the opening example. Gaussian inputs
allow arbitrary measurable readout. For centered, uncorrelated
unit-variance inputs the linear-readout version follows directly by
least squares with the same covariance. An unrestricted decoder for
finite colors can evade this conclusion.

For standard normal perturbations, score each standardized view
coordinate using the response $h_d$ instead. With the sum of squared
errors divided by $k$, its first Gram is $P_{U_i}/k$. This realizes
the higher-degree formula with the same cameras. For $a=3/4$,
$c=8/17<1/2$. A quadratic response then favors an asymmetric view
allocation. This is a nonlinear feature loss on the image. It makes
no claim about the primitive count of a freely refitted scene.

\lead{Shared video acquisition.}
The three-slot example is a finite experiment with overlapping
events. Each task separately costs three readings. Given a question
distribution, a common stored clip must instead minimize the
probability that at least one required frame is absent. Independent
fair signs make this probability exactly the excess number of bits.
No equivalence between arbitrary token embeddings and raw frames
is assumed. With arbitrary questions, learned previews or stateful
acquisition one must recompute the observation law. The exact
formula here supplies a baseline for a restricted interface in V-A.

\lead{Relation to previous work.}
The Gaussian projection model follows \cite{jointGaussian,jointIndices}.
The finite moment argument belongs to the literature on partial
indistinguishability \cite{jointMoment,jointWilliamson}. The sign
pair in Corollary~\ref{cor:jointphase} uses the familiar loss of a
relative phase under marginalization \cite{jointGHZ}. The scalar
angle optimization is related to rank-two tensor approximation
\cite{jointRank}. The discrete mask problem is a weighted densest
subhypergraph problem \cite{jointHyper}, a special case of choosing informative observations \cite{jointVOI}. Our comparisons concern
optimization after sharing, with the same private baseline.
They do not bound the sample complexity of transfer learning
\cite{jointTransfer}.

\clearpage
\sect{Many tasks}{One measurement space for many tasks}\label{sec:many}

A sensor array can transmit two linear readings. Should each reading
serve a different group of signals? Even for two tasks the best answer
can be to spend both readings on one group. We first bound the gain
using the full list of principal angles. Then we show when an integer
allocation of readings is exact and how to bound its error otherwise.

\subsection{What information is available?}
Use the Gaussian experiment of Appendix~\ref{sec:jointprice}, with
$1\le k\le m$ and any finite number of tasks. Allow each centered
unit-energy response to contain finitely many Hermite degrees.
Write $T_{vdj}$ for its symmetric coefficient tensor at degree $d$
and output coordinate $j$. On the symmetric tensor space define
\[
 B_d=\sum_{v,j}w_v T_{vdj}T_{vdj}^{\top},\qquad
 F_B(X)=\sum_{d\ge1}\tr(B_d X^{\otimes d}),\qquad
 G_k(B)=\max_{P\in\mathcal P_k} F_B(P),
\]
where each tensor in the outer product is a column, $\mathcal P_k$
is the set of orthogonal rank-$k$ projectors and
$\sum_d\tr B_d=1$. Conditioning preserves degree, so distinct degrees
contribute orthogonally. For private gains $g_v$ apply the same maximum
to task $v$ alone with weight one, keeping its degrees together. Thus
\[
 E^*=1-G_k(B),\qquad \Gamma=\sum_v w_v g_v-G_k(B).
\]
In particular, certificates $L\le G_k(B)\le U$ and
$\ell_v\le g_v\le u_v$ give
\begin{equation}\label{eq:manyprice}
 1-U\le E^*\le1-L,\qquad
 \left[\sum_v w_v\ell_v-U\right]_+\le\Gamma
 \le\sum_v w_v u_v-L .
\end{equation}
The pooled matrices suffice for the shared gain. Keep the task
labels for the private comparison. A task supported in a space of
dimension at most $k$ has $g_v=1$.

\lead{Scope.}
The comparison of shared and private optima works for arbitrary
actions and losses. The calculations below require the displayed
positive tensor objective. They apply directly to linear sensing
of Gaussian signals with polynomial targets and unrestricted private
decoders under squared loss. A discretized selector, noisy sensor
or restricted decoder needs its own reduction or approximation bound.

\clearpage
\subsection{What the angle lists can certify}
Suppose for now that each task has one degree $d_v$ and is supported
in a $k$-plane $U_v$. Write $\mu_{vj}$ for its first Gram eigenvalues
in decreasing order, and $\theta_{uv,j}$ for the principal angles
between $U_u,U_v$ in increasing order. Let $\mathcal D$ consist of
increasing (ties allowed) lists $\alpha_{v,1:k}$ in $[0,\pi/2]$ with
\[
 \alpha_{u,p}+\alpha_{v,q}\ge\theta_{uv,p+q-k}
 \qquad (u\ne v,\ p+q>k).
\]
\begin{prop}[An angle bound with arbitrary first Grams]\label{prop:manyangles}
For any candidate projector $P_0$,
\[
 1-\max_{\alpha\in\mathcal D}
 \sum_{v,j} w_v\mu_{vj}\cos^{2d_v}\alpha_{v,j}
 \ \le\ \Gamma=E^*\ \le\ 1-F_B(P_0).
\]
A grid including both endpoints with maximum step $\eta$ suffices
if the grid maximum is increased by $\eta\sum_v w_v\sqrt{2d_v}$.
\end{prop}
\begin{proof}
Take the angles of a common plane $W$ to each $U_v$. The first
$p$ and $q$ principal directions in $W$ for tasks $u,v$ span
spaces meeting in dimension at least $h=p+q-k$. If the sum of
the two bounding angles is below $\pi/2$, project an $h$-plane
in this intersection into $U_u$. Projection is injective there.
Every nonzero projected vector makes angle at most
$\alpha_{u,p}+\alpha_{v,q}$ with $U_v$ by the triangle inequality
through its preimage. The min--max characterization of the $h$th
angle gives the constraint. Larger sums already satisfy it.
Apply the wordwise AM--GM bound of Theorem~\ref{thm:jointangle}
and maximize the trace pairing by matching decreasing eigenvalues
(the squared change-of-basis entries are doubly stochastic).
Rounding angles upward preserves all constraints. The derivative
bound in Corollary~\ref{cor:jointspread} gives the stated correction.
\end{proof}

\lead{Why three tasks change the answer.}
With two isoclinic spaces and isotropic first Grams, reverse pairing
and a common rotation give equality as in Theorem~\ref{thm:jointangle}.
For three unit lines in $\R^3$, take two Gram matrices with diagonal
one and off-diagonals all $+1/2$ or all $-1/2$. Both are positive
semidefinite. Every pair has angle $\pi/3$. The spectra are
$(2,1/2,1/2)$ and $(3/2,3/2,0)$. For equal weights, degree one
and $k=1$, the gains are the top eigenvalues divided by three,
so the prices are $1/3$ and $1/2$. The sign of the product around
the triangle survives all choices of signs for the lines
\cite{manyframes}. Pairwise angle lists alone cannot close the interval.

\clearpage
\subsection{Rounding a fractional measurement}
Allow a real symmetric contraction $0\preceq X\preceq I$ of trace
$k$, a point of the Fantope \cite{fantope}. Extreme points alone
do not justify maximizing this nonlinear objective at a projector.
For $T=(e_1\otimes e_2+e_2\otimes e_1)/\sqrt2$, the gain
$X_{11}X_{22}+X_{12}^2$ is $1/4$ at $I/2$ and zero at either
coordinate projector. Rotating to the bisector gives $1/2$.

\begin{lemma}[Rounding on a disk]\label{lem:manydisk}
For any finite family of positive semidefinite $B_d$ supported on
real symmetric tensors, every such $X$ admits a rank-$k$ projector
$P$ with $F_B(P)\ge F_B(X)$. Normalization is unnecessary.
\end{lemma}
\begin{proof}
Factor $B_d=\sum_j u_{dj}u_{dj}^{\top}$ by its nonnegative
eigenvalues, keeping the square roots in the vectors. Its support
puts all $u_{dj}$ in the symmetric space. Thus
\[
  F_B(X)=\sum_{d,j}\langle u_{dj},X^{\otimes d}u_{dj}\rangle .
\]
Apply Theorem A of the main article with the largest active degree
(the empty list is trivial). One law works for the entire list.
Linearity gives $\E F_B(P)\ge F_B(X)$, so a best support point
proves the claim. This also proves the assertion for unnormalized
blocks and for repeated eigenvalues without choosing a preferred
eigenbasis.
\end{proof}

\lead{What the reduction preserves.}
Changing a factorization leaves the decision for a fixed pooled
objective unchanged. It can change the private baseline. For
instance, give two tasks equal weights and one reading in a plane.
Two orthogonal linear tasks have pooled matrix $I/2$, private gain
one and shared gain $1/2$. If each task instead reports the vector
$(Z_1,Z_2)/\sqrt2$ for standard Gaussian $Z$, the pooled matrix is
again $I/2$. Each private gain is now $1/2$. The two prices are
$1/2$ and zero.

The rotation in Theorem A matters even for a single quadratic
tensor, as the example above shows. A diagonal exchange as in
\cite{manypipage} can decrease the objective at both endpoints.
The result gives no convexity of the pooled maximization.

\clearpage
\subsection{Exact allocation and a certificate for discarded interactions}
Partition $\R^m$ orthogonally into spaces $H_b$ with projectors
$\Pi_b$, $1\le b\le a$. Retain only the within-space terms
\[
 D_{db}=\Pi_b^{\otimes d} B_d\Pi_b^{\otimes d},\qquad
 D_d=\sum_b D_{db},\qquad
 A_k=\max_{\substack{\sum_b r_b=k\\0\le r_b\le\dim H_b}}
             \sum_b G_{r_b}(D_{\cdot b}),
\]
with integer ranks and local gains computed inside $H_b$ without
renormalizing. Write $\lambda_j$ for descending eigenvalues.
\begin{theorem}[Exact allocation and a residual bound]\label{thm:manyblocks}
With $h_d=\binom{k+d-1}{d}$ and eigenvalues on the symmetric space,
\[
 \boxed{A_k=G_k(D)\ \le\ G_k(B)\ \le\
 \min\left\{1,A_k+\sum_d\sum_{j=1}^{h_d}
                       [\lambda_j(B_d-D_d)]_+\right\}.}
\]
In particular the shared gain is exactly $A_k$ if $B_d=D_d$
at every degree. No condition on the individual first Grams is needed.
\end{theorem}
\begin{proof}
Each $D_{db}$ is positive and supported on symmetric tensors
in $H_b$. Factor it as in Lemma~\ref{lem:manydisk}. The resulting
list for $D$ satisfies exactly the block hypothesis of Theorem B
of the main article. Thus $G_k(D)=A_k$, attained by a direct sum of
optimal local projectors, including any blocks assigned rank zero.

For the same direct sum, $P^{\otimes d}$ preserves the orthogonal
spaces indexed by how many slots lie in each block. The pure blocks
give exactly $A_k$ in total. Each other diagonal compression of
$B_d$ is positive and contributes nonnegative trace against the
projector there. This proves the lower bound even with coherences.
For arbitrary $P$, its tensor power on the symmetric space has rank
$h_d$. In an eigenbasis of $B_d-D_d$ its diagonal lies in $[0,1]$
and sums to $h_d$, giving the upper bound.
\end{proof}

The recursion on p.~6 of the main article costs $O(ak^2)$ after
the local solves. Its monotonicity permits separate runs on lower
and upper curves. The mixed tensor above has diagonal first Gram
and $D_2=0$ in coordinate blocks but gain $1/2$ at rank one.

\clearpage
\subsection{When a measurement should change groups}
\begin{cor}[Arbitrary principal angles with separate outputs]\label{cor:manyplanes}
Take two $k$-planes with principal vector pairs $u_i,v_i$ at angles
$\theta_i$. The tasks report the normalized Hermite responses on
their respective vectors as separate coordinates, with degrees
$d_i,e_i$ and weighted energies $a_i,b_i$ summing over both tasks
to one. Put
\[
 C_i=a_i+b_i,\qquad M_i=\max_{0\le x\le\theta_i}
 \{a_i\cos^{2d_i}x+b_i\cos^{2e_i}(\theta_i-x)\}.
\]
At rank $k$, $E^*=\Gamma$ is one minus the sum of the $k$ largest
entries among $M_i,C_i-M_i$ for all $i$. Omit the second entry
for coincident lines.
\end{cor}
\begin{proof}
The spans of distinct pairs are orthogonal. Separate coordinates
give a sum of outer products without cross terms. In each plane a
line makes angles whose sum is at least $\theta_i$. Reducing them
to sum $\theta_i$ can only improve the gain, and a line on the
shorter arc realizes that pair. The local gains are $0,M_i,C_i$,
ending at $M_i=C_i$ for coincident lines. Since
$M_i\ge\max(a_i,b_i)$ the increments are nonincreasing. Resolve
ties in prefix order and use Theorem~\ref{thm:manyblocks}. Both
private gains are one.
\end{proof}

\lead{When should an instrument switch planes?}
In the four-coordinate design of the main article (p.~6), vary the
first plane's total energy $w$ from zero to one. The two instruments
have equal shares in each plane. They still measure normalized
quadratics at angles $\pi/2$ in the first and $\pi/3$ in the second.
The two increments in the first plane are both $w/2$. In the second
they are $9(1-w)/16$ and $7(1-w)/16$ by the fourth-power identity
there. Thus at rank two
\[
 \Gamma=E^*=1-\max\{1-w,\ (9-w)/16,\ w\}.
\]
Indeed the terms are the gains for ranks $(0,2),(1,1),(2,0)$,
respectively, and the private errors vanish. Compare the shared
first-plane increment $w/2$ with the two second-plane increments.
Both readings go to the second plane for $w<7/15$, one to each
for $7/15<w<9/17$, and both to the first for $w>9/17$. Adjacent
allocations tie at each endpoint. At $w=4/5$ this gives $1/5$.

\lead{Three or more tasks per plane.}
The allocation theorem still applies. For algebraic data the line
gain is rational in the slope by using the projector onto $(1,t)$.
Check all real stationary points and the vertical line, or use any
line for a constant function. Increments can now increase, as in
the three-direction example of the main article (p.~6). Use the integer
recursion instead of sorting individual increments.

\clearpage
\subsection{A converging interval for unrestricted interactions}
Neither the angle bound nor a fixed partition need be sharp. We now
allow arbitrary task supports and couplings. Let
\[
 H=\sum_d d^2\,\tr_{2,\ldots,d}B_d,\qquad
 \tau_s=\sum_{j=s+1}^{\min(m,s+k)}\lambda_j(H).
\]
The partial trace leaves one slot. Keep the top $s\ge k$ directions
of $H$ in a space $V$ with projector $\Pi$. Let $G_{k,s}$ be the
maximum of the original gain over $k$-planes inside $V$.

\begin{theorem}[Only the next $k$ eigenvalues are charged]\label{thm:manytail}
For arbitrary finite Hermite tasks,
\[
 \sqrt{G_{k,s}}\le\sqrt{G_k(B)}
 \le \sqrt{G_{k,s}}+\sqrt{\tau_s},\qquad
 \tau_s\le k\,\tr H/(s+1).
\]
Let $L$ be the largest gain on a finite set of $k$-planes in $V$
covering all such planes within largest principal angle $\eta$.
Then
\[
 \boxed{L\le G_k(B)\le
 \min\{1,(\sqrt{L+\eta^2\tr H}+\sqrt{\tau_s})^2\}.}
\]
\end{theorem}
\begin{proof}
For a rank-$k$ projector $P$, choose a rank-$k$ projector $P'$ in
$V$ containing $\Pi(\operatorname{ran} P)$ in its range. Then
$P\Pi=P\Pi P'$. Stack the weighted tensors $\sqrt{w_v}T_{vdj}$
over all indices. Acting on the stack by $(P\Pi)^{\otimes d}$ in
each degree gives norm at most $\sqrt{G_{k,s}}$ by contraction.
For each tensor $T$ telescope the difference from $P^{\otimes d}$
one slot at a time. Every term has norm at most
$\norm{(P(I-\Pi))_1 T}_F$ by symmetry and contraction in all
other slots, where the subscript indicates action on the first slot.
The squared norm of the stacked difference is at most
\[
 \sum_{v,d,j} w_v d^2\norm{(P(I-\Pi))_1 T_{vdj}}_F^2
 =\tr(P(I-\Pi)H(I-\Pi))\le \tau_s .
\]
The triangle inequality gives the first claim. The eigenvalue
bound follows by ordering and positivity.

For the mesh error rotate a maximizing plane inside $V$ to a nearest
sample along its mutually orthogonal principal planes at constant
speeds. The skew generator $\Omega$ has norm at most $\eta$.
In degree $d$ the generator $K$ is a sum over slots, of norm at
most $d\eta$. The moving tensor projector $Q(t)$ has derivative
$[K,Q]$. Relative to its range and kernel this commutator has only
off-diagonal blocks and norm at most $\norm{K}_{\op}$. Thus
$\norm{Q''(t)}_{\op}\le 2d^2\eta^2$. The first derivative of
the summed gain vanishes at the maximizer. Integrating twice over
unit time bounds the loss by $\eta^2\sum_d d^2\tr B_d$.
\end{proof}

\clearpage
\subsection{What can be computed, and at what cost?}
For $0<\eta\le1$, round each entry of an orthonormal $s$ by $k$
frame to a grid of spacing $\eta/\sqrt{sk}$ including the endpoints
of $[-1,1]$. The operator perturbation is at most $\eta/2$ by the
Frobenius bound. The rounded frame has full rank. Every unit vector
in the original plane is within $\eta/2$ of the new span, giving
angle at most $\arcsin(\eta/2)\le\eta$. Enumerate the spans of all
full rank grid matrices. Their number is at most
$(2+2\sqrt{sk}/\eta)^{sk}$.

For desired gain width $0<\xi\le1$, take
\[
 s=\min\{m,\lceil16 k\tr H/\xi^2\rceil\},
 \qquad \eta=\sqrt{\xi/(2\tr H)} .
\]
Indeed $G_k(B)-G_{k,s}\le2\sqrt{\tau_s}$ as both gains are at
most one. Hence $U=\min(1,L+\eta^2\tr H+2\sqrt{\tau_s})$ also
works and $U-L\le\xi$. Repeat for private optima in
\eqref{eq:manyprice} to get price width at most $2\xi$. With
algebraic input these comparisons admit exact real algebraic
arithmetic. Numerical work needs outward error bounds for certified
intervals. At fixed degree cap, rank and additive accuracy, the
number of candidate planes per optimization has no dependence on
ambient dimension. Reading the tensors, computing $H$ and evaluating
a candidate still cost work. The search can be exponential.

\lead{Relation to existing methods.}
Principal-angle inequalities \cite{manyangles}, Gaussian dimension
reduction and testing \cite{gradreduce,jointGaussian,manytesting} and symmetric multilinear
rank approximation \cite{manyjacobi} supply the setting. Our disk
argument rounds fractional eigenvalues rather than searching only
among rotated projectors. The spectral estimate compares an optimal
$k$-plane with the best $k$-plane in a larger retained space, which
is why only a window of the discarded spectrum enters. Neither
argument identifies an optimal nonlinear encoder from angle lists.

\lead{Transfer to other tasks.}
To transfer these intervals, first identify a common action. If the
optimized true and surrogate risks satisfy $|r_v(a)-q_v(a)|\le
\delta_v$ uniformly, Proposition~\ref{prop:redtransfer} with the
identity matching bounds the risk change by $\sum_v w_v\delta_v$
and the price change by twice that. The same stability estimate
uses $\max_v\delta_v$ for the worst-task loss. A spectral bound on
a weighted mean does not itself bound that maximum from above.
Agreement on one trained predictor gives no uniform matching.

\clearpage
\subsection{A transfer beyond Gaussian inputs}
Suppose a family of instruments must use the same $k$ linear
measurement channels on each of $D$ independent signal vectors.
An example is estimating several bilinear similarities between
two signals from their sketches. The budget here is $k$ per signal,
or $Dk$ scalars in total. The measurements use one common subspace.
The number of tasks can be larger than $D$.

\begin{prop}[Repeated sensing of independent inputs]\label{prop:manysensor}
Let $X_1,\ldots,X_D$ be independent, centered random vectors in
$\R^m$ of covariance $I$. For symmetric tensors as above take
\[
 Y_{vj}=\sum_{d=1}^D
  \langle T_{vdj},X_1\otimes\cdots\otimes X_d\rangle .
\]
For a common rank-$k$ projector $P$ observe $PX_i$ for all $i$.
If $\E[X_i\mid PX_i]=PX_i$ for every allowed $P$ and $i$,
the optimal shared squared loss with unrestricted task decoders
is $1-G_k(B)$ and \eqref{eq:manyprice} holds. This includes
independent uniform signals on spheres of radius $\sqrt m$
(see also \cite{manysphere} on conditional means). Without the conditional mean property the same formula
holds for decoders restricted to sums of multilinear forms on the
observed prefixes.
\end{prop}
\begin{proof}
Independence and identity covariance make the map from a coefficient
tensor to its multilinear response an isometry in mean square.
Distinct prefix lengths are orthogonal by centering the last
unmatched input. In the restricted class, coefficients after
measurement range over the tensor powers of the observed subspace.
Orthogonal projection thus acts by $P^{\otimes d}$ on each coefficient.
For unrestricted decoders, independence across signals makes
conditional expectation factor over the slots. Under the stated
mean condition this gives exactly the same projection. Spherical
symmetry suffices because reflection across the observed space
preserves the law and the data and negates the hidden component.
\end{proof}

\lead{How much can nonlinear recovery change the answer?}
Let $M_i=\E[X_i\mid PX_i]$ and $C_i=\E[M_iM_i^\top]$.
Then $PC_i=P$ by conditioning and $C_i\preceq I$ by total variance.
Hence $C_i=P+R_i$ with $0\preceq R_i\preceq I-P$.
Independence gives the unrestricted gain by replacing
$P^{\otimes d}$ in the trace by $\bigotimes_{i=1}^d C_i$.
If $\norm{R_i}_{\op}\le\delta$ uniformly in $P,i$, this increases
gain by at most $\delta$ at every action. Indeed the tensor
difference is zero on the all-observed block. On each other block
it has at least one factor $R_i$ and norm at most $\delta$.
Thus shared and private losses both decrease by amounts in
$[0,\delta]$, and the price changes by at most $\delta$.

\lead{A limit of the rounding argument.}
For two signals in $\R^2$, the normalized oriented area has
coefficient $(e_1\otimes e_2-e_2\otimes e_1)/\sqrt2$.
Projection onto any common line gives zero gain. At the fractional
matrix $I/2$ the relaxed objective is $1/4$, since it equals the
determinant. Thus the measurement reduction can hold while the disk
lemma fails if slot symmetry is dropped. Likewise, reusing the
same signal in both slots invalidates the independence argument.

\clearpage
\sect{Reductions}{When does a shared representation preserve risk?}\label{sec:red}

A common measurement can be useful even when the inputs are strongly
dependent or the order of two signals matters. Three questions must
be kept separate. Which comparisons of risks survive a change of
model? When is a tensor projection the right model? Which algorithms
for that projection survive a loss of symmetry?

\subsection{A test that does not require tensors}
Consider two models $A,B$ for the same $n$ tasks, possibly with
different actions. Assume nonempty action sets and finite nonnegative
risk vectors $r_M(a)$, $M=A,B$. The action includes all decisions
that must be common. Write $b_{Mv}=\inf_a r_{Mv}(a)$ and
$z_M(a)=r_M(a)-b_M$. For a probability vector $w$ including boundary
points of the simplex $\Delta_n$,
\[
 E_M^*(w)=\inf_a w^\top r_M(a),\qquad
 \Gamma_M(w)=\inf_a w^\top z_M(a).
\]
Define the closed upper image
$U_M=\overline{\operatorname{conv}\{z_M(a)\}+\R_+^n}$.
This is the convex upper image of vector optimization
\cite{redvector} applied to excess losses.

\begin{theorem}[Exact test for all task weights]\label{thm:redimage}
For $\delta\ge0$ the following conditions are equivalent.
\[
 \Gamma_A(w)\le\Gamma_B(w)+\delta\quad(w\in\Delta_n)
 \quad\Longleftrightarrow\quad
 U_B+\delta\one\subseteq U_A .
\]
Thus the largest absolute price discrepancy over weights equals
the Hausdorff distance of the upper images in the sup norm.
The same statements hold for $E^*$ using uncentered risks.
\end{theorem}
\begin{proof}
Taking weighted infima gives necessity. Conversely if $b+\delta\one$
for some $b\in U_B$ lies outside $U_A$, strict separation gives a
linear functional with smaller value there than its infimum on $U_A$.
Upward closure forces nonnegative coefficients. Normalize them to
sum to one, contradicting the comparison \cite[Eq.~(2)]{tg}.
For any $a\in U_A$ the vector $\max(a,b)$ belongs to $U_A$ by
upward closure. Consequently
\[
 \operatorname{dist}_\infty(b,U_A)
 =\inf\{s\ge0:b+s\one\in U_A\}.
\]
Indeed a point within $s$ lies below $b+s\one$, and the shifted
point itself witnesses distance at most $s$. Closedness includes
the endpoint. Take the supremum over $b$, reverse $A,B$, and take
the larger directed distance. For raw risks use the upper images $U_M+b_M$.
The supporting infima are now $\Gamma_M(w)+w^\top b_M=E_M^*(w)$.
Apply the same argument after translation.
\end{proof}

One may check the inclusion on each generating vector of $B$.
For finite catalogs this is one linear feasibility problem per vector.
Mixtures serve as certificates because the objective is linear in
risks. They do not require a randomized deployment. For a single
weight a deterministic member of a finite mixture is at least as
good as its average. The result need not hold for a worst-task loss.

\clearpage
\subsection{Certificates using shared actions}
Two tasks with risk pairs $(0,1)$ and $(1,0)$ have price
$\min(w_1,w_2)$. Adding $(1/2,1/2)$ changes no weighted optimum
but improves the deterministic worst-task risk. Allowing a different
action for each task would instead predict zero price for both models.

\begin{prop}[Two directions of approximation]\label{prop:redtransfer}
Let $q_v(P)$ be surrogate risks. Suppose every real action $a$ admits
one common $P$ with $r_v(a)\ge c_v+q_v(P)-l_v$ for all $v$, and
every $P$ admits one common $a$ with
$r_v(a)\le c_v+q_v(P)+u_v$ for all $v$.
Here $c_v$ are fixed offsets and $l_v,u_v\ge0$. With bars denoting
weighted averages, the true optimum and price satisfy
\[
 E_q^*+\bar c-\bar l\le E^*\le E_q^*+\bar c+\bar u,\qquad
 |\Gamma-\Gamma_q|\le\bar l+\bar u .
\]
For $c=0$ and any finite monotone subadditive $\rho$ on nonnegative
risk vectors with $\rho(0)=0$, including the maximum, we also have
\[
 -\rho(l)\le E^*_\rho-E^*_{q,\rho}\le\rho(u),\qquad
 |\Gamma_\rho-\Gamma_{q,\rho}|\le\rho(l)+\rho(u).
\]
Both price constants are attained already on two tasks.
\end{prop}
\begin{proof}
At zero offset monotonicity and subadditivity give $\rho(q)\le
\rho(r)+\rho(l)$ using the same substitute for every task. Reverse
the roles with $u$, then take infima. The private vectors satisfy
the same componentwise bounds. Subtraction gives the claim.
For a mean or maximum take $(2,2),(1,5),(5,1)$, raise both twos
by $s$ and lower both ones by $t$, with $0\le s,t\le1/2$. The
price rises by $s+t$ \cite[Appendix~A]{tg}. For arbitrary offsets
add $c^-$ to $r$ and $c^+$ to $q$. This reduces to zero offset.
A translation changes both weighted optima equally.
\end{proof}

Unequal offsets can change the price for a maximum. Adding $(1,0)$
to both rows $(0,1),(1,0)$ leaves the shared optimum at one but
raises the private baseline from zero to one.

\lead{A loss-independent sufficient condition.}
Match the common actions first. If every private prediction in
either model admits one in the other within $\eps_v$ in expected
loss, taking private infima gives $l_v=u_v=\eps_v$ with zero offset.
For Lipschitz losses one may use a common coupling and the mean
prediction distance. Include any shared predictor in the action.

\lead{When data laws change.}
For fixed rules and nonnegative losses a joint density ratio in
$[a,b]$, $0\le a\le1\le b$, gives $aE_q^*\le E^*\le bE_q^*$
by integration and minimization. The same factors apply to the
private baseline $I_q^*$, giving the weighted price interval of
Theorem~\ref{thm:redresidual} below by subtraction. Private exactness
then yields relative control. Singularity can preclude the density
comparison even when the next test is exact.

\clearpage
\subsection{A tensor test under an arbitrary joint law}
Let $Z$ be a finite-dimensional centered square-integrable feature vector in
$\mathcal H=\bigoplus_{d,j}(\R^m)^{\otimes d}$, with $j$ indexing
copies. Its blocks may be dependent. For a rank-$k$ projector $P$
put $Q=\bigoplus_{d,j}P^{\otimes d}$ and $R=I-Q$. Observe a message
$M_P$ from which $QZ$ is measurable. The message may contain extra
information. For task $v$ predict $Y_v=T_v^\top Z+\epsilon_v$,
where the columns of $T_v$ are output coefficients and
$\epsilon_v$ is square integrable and $\E[\epsilon_v\mid Z,M_P]=0$ for each $P$. Write
\[
 c_v=\E\norm{\epsilon_v}^2,\quad q_v(P)=\norm{RT_v}_F^2,\quad
 K=\E[ZZ^\top],\quad
 C_P=\E[\E[Z\mid M_P]\E[Z\mid M_P]^\top].
\]
No symmetry of the columns is assumed.

\begin{theorem}[Residual test for dependent features]\label{thm:redresidual}
With squared loss and unrestricted private decoders,
\[
 r_v(P)-c_v=\tr(T_v^\top R(K-C_P)RT_v).
\]
Consequently $a q_v(P)\le r_v(P)-c_v\le b q_v(P)$ for all
coefficient vectors in a given linear space $L$ if and only if
\[
 a\norm{h}^2\le h^\top(K-C_P)h\le b\norm{h}^2
 \quad(h\in RL).
\]
Here $0\le a\le b$. If the bounds hold uniformly in $P$ for all
tasks then
\[
 \bar c+a E_q^*\le E^*\le\bar c+b E_q^*,\qquad
 [a\Gamma_q-(b-a)I_q^*]_+\le\Gamma\le b\Gamma_q+(b-a)I_q^* .
\]
\end{theorem}
\begin{proof}
Conditional expectation is orthogonal projection in mean square.
The unexplained part of $Z$ has second moment $K-C_P$ and vanishing
$Q$ component. The noise has zero cross term and contributes $c_v$.
This proves the trace formula. Testing a single output column gives
necessity on $RL$ and adding columns proves sufficiency. Take shared
and private infima, then subtract as above.
\end{proof}

For the tests it suffices on the indicated directions to have
$|h^\top(K-I)h|\le\alpha\norm{h}^2$ and
$h^\top C_Ph\le\beta\norm{h}^2$. Take $a=[1-\alpha-\beta]_+$
and $b=1+\alpha$. The latter test measures recovery of hidden features
by arbitrary functions of the message. Linear regression alone can
underestimate it \cite{redlinear}. For finite data laws one may group
atoms by equal messages, compute $C_P$ and use extreme eigenvalues on
$RL$. A finite action catalog makes this a finite uniform test.

\clearpage
\subsection{Strong dependence can be harmless or destructive}
\begin{cor}[A common random environment]\label{cor:redlatent}
Let $X_i=A_i U_i$ with jointly distributed nonnegative amplitudes
$A_i$, independent of the family of independent uniform directions
$U_i$ on spheres of radius $\sqrt m$. For each nonempty subset
$S$ used by the tasks assume $0<e_S=\E\prod_{i\in S}A_i^2<\infty$.
Use one ordered block per distinct subset,
\[
 Z_S=e_S^{-1/2}\bigotimes_{i\in S} X_i,\qquad M_P=(PX_i)_i .
\]
For arbitrary ordered coefficients the preceding theorem is exact
with $a=b=1$, even if all amplitudes coincide.
\end{cor}
\begin{proof}
A slot occurring in just one of two subsets has zero directional
mean. Cross moments vanish, and the normalization gives identity
second moment on each block. Reflecting the hidden part of one
direction preserves the joint law and message. Every term in the
expansion of $Z_S$ containing a hidden slot is odd under one such
reflection. Thus $\E[Z\mid M_P]=QZ$ and $K-C_P=R$.
\end{proof}

Only independent reflection invariance of the law for each observed
plane and the second-moment condition were used. Ordered powers here
use distinct signals. Repeated occurrences of one signal can make
a hidden product even under reflection.

\lead{Uncorrelated features can still leak completely.}
Let $X$ be a fair sign and $Y$ an independent fair sign. Use
$Z=(X,Y,XY)$ as a single three-dimensional block. It is centered
with $K=I$. Observing the first two coordinates recovers the third
exactly, although the surrogate assigns it loss one. In fact a
generic linear reading separates all four atoms. With three equal
coordinate tasks and rank two, the true price is zero and the tensor
price is $1/3$ by the trace constraint. No estimate based solely
on $K-I$ can control this discrepancy.

\lead{What is needed from a new application?}
Specify the task losses and admissible common messages. Match the
common actions in both directions, then control hidden recovery on
the task span. If $QZ$ is only approximately observable, use the
same proof with $H_P=K-C_P$ on the full space. For a column $t$,
the reverse triangle inequality gives
\[
 \left|\norm{H_P^{1/2}t}-\norm{H_P^{1/2}Rt}\right|
 \le \norm{H_P^{1/2}Qt}.
\]
Thus a uniform root-mean-square reconstruction error on visible
features adds directly on the root-loss scale. The same statement
holds for columns stacked in Frobenius norm.

\clearpage
\subsection{Spectral search with ordered slots}
Stack columns, block labels and square roots of task weights into
a family of ordered tensors $T$. The surrogate loss is total energy
minus $F(P)=\sum_T\norm{P^{\otimes d}T}_F^2$, where $d=d(T)$.
For each slot $j$, let $H_j(T)$ be its Gram obtained by contracting
all other slots. A single slot is not representative. For example
$e_1\otimes e_2$ has first Gram supported on $e_1$, yet its best
line bisects the axes.

\begin{theorem}[Ordered spectral window]\label{thm:redwindow}
For arbitrary real tensors set
\[
 H_{\rm ord}=\sum_T d(T)\sum_{j=1}^{d(T)}H_j(T),\qquad
 \tau_s=\sum_{i=s+1}^{\min(m,s+k)}\lambda_i(H_{\rm ord}) .
\]
Retain the top $s\ge k$ directions and let $L$ be the maximum gain
on an $\eta$-net of their $k$-planes in largest principal angle.
Then
\[
 L\le G_k=\max_P F(P)\le
 \min\left\{\sum_T\norm{T}_F^2,
 \left(\sqrt{L+\eta^2\tr H_{\rm ord}}+\sqrt{\tau_s}\right)^2\right\}.
\]
This includes the unrestricted symmetric case of
Theorem~\ref{thm:manytail}.
\end{theorem}
\begin{proof}
Let $\Pi$ be the retained projector. For any $P$, complete
$\Pi(\operatorname{ran}P)$ to a $k$-plane there with projector $P'$.
Then $P\Pi=P\Pi P'$. Telescope $P^{\otimes d}-(P\Pi)^{\otimes d}$
one slot at a time. All unchanged factors are contractions. By
Cauchy--Schwarz the squared difference on $T$ is bounded by
\[
 d\sum_{j=1}^d\norm{(P(I-\Pi))_jT}_F^2 .
\]
Summing gives $\tr(P(I-\Pi)H_{\rm ord}(I-\Pi))\le\tau_s$.
The stack projected by $(P\Pi)^{\otimes d}$ has norm at most
$\sqrt{F(P')}$. Take the triangle inequality. To bound the retained
optimum, rotate its maximizing plane toward a net point. In the full
tensor product the generator still has norm at most $d\eta$ and
the second derivative of the projector has norm at most $2d^2\eta^2$
by the commutator calculation in Theorem~\ref{thm:manytail}.
Stationarity gives mesh loss at most $\eta^2\sum_T d^2\norm{T}_F^2$,
as claimed.
\end{proof}

Normalize by the total energy when it is positive to use the search
size in Appendix~\ref{sec:many}. Apply the bound also to each private
stack. Subtract gain intervals from their respective total energies
to bound $E_q^*,I_q^*$. For instance, if these lie in $[L_E,U_E]$
and $[L_I,U_I]$, the residual test gives the price interval
$[[aL_E-bU_I]_+,bU_E-aL_I]$.

\clearpage
\subsection{How much can a fractional measurement gain?}
Write $f(X)=\sum_T\langle T,X^{\otimes d}T\rangle$ and let
$A_{ij}=(I-S_{ij})/2$ project onto the antisymmetric part in
slots $i,j$, with $S_{ij}$ the transposition. Define
\[
 c=2\sum_T\sum_{i\ne j}\norm{A_{ij}T}_F^2
\]
using ordered pairs within each tensor.

\begin{theorem}[Rounding with a sharp antisymmetry penalty]\label{thm:redround}
For every positive contraction $X$ of integer trace $k$ there is
a rank-$k$ projector $P$ such that
\[
 f(P)\ge f(X)-\frac c8(k-\tr X^2).
\]
The constant $1/8$ cannot be decreased. In particular the relaxed
maximum exceeds the true maximum by at most $ck(1-k/m)/8$.
\end{theorem}
\begin{proof}
Use Theorem C of the main article at the largest active degree
or at degree two if this is larger. The factor $2$ in the definition
of $c$ above counts the same ordered pairs as there. Summing over
the tensor list before choosing a support point gives
\[
 \max_{P\in\mathcal P_k}f(P)\ge \E f(P)
 \ge f(X)-\tfrac c8\tr(X-X^2).
\]
The trace term is at most $k-k^2/m$ by Cauchy--Schwarz. This
proves both claims about gains. For sharpness, take the unit
oriented-area tensor of Appendix~\ref{sec:many}. Then $c=4$,
$f(I/2)=1/4$, $k=1$, and every rank-one gain vanishes.
\end{proof}

\lead{Allocation with ordered tensors.}
Suppose the factorization is supported in orthogonal blocks and
write $c'_b$ for the correction in block $b$. For an optimal shared
projector let $X_b$ be its compressions. Section 6 of the main article
bounds the gain lost by integer allocation by
$\sum_b c'_b\tr(X_b-X_b^2)/8$. Since $c'_b\le c$ and
$\sum_b\tr X_b=k$, the loss is at most $ck(1-k/m)/8$.
One cannot use this argument for a tensor spanning blocks.

\lead{A distinction for statistical transfer.}
Theorem C bounds a one-sided relaxation error on the same action
domain for both private and shared gains. The two errors therefore
subtract inside a single interval of length $ck(1-k/m)/8$.
Proposition~\ref{prop:redtransfer} permits deviations of either sign
between two different action domains. The two budgets for error
must then be added. The tensor penalty does not replace a bound
on the change of statistical model.

\clearpage
\subsection{Correlated Gaussian signals}
The residual test can be weak in the original coordinates. In a
Gaussian model one can instead change coordinates before forming the
task tensors. Let $X=(X_1,\ldots,X_p)$ be a centered jointly Gaussian
vector with covariance $\Sigma\succ0$ in $\R^p\otimes\R^m$. Measure
the same spatial $k$-plane $W$ on every signal. Choose positive
definite $A,B$ and set
\[
 L=A^{1/2}\otimes B^{1/2},\qquad
 C=L^{-1}\Sigma L^{-\top},\qquad X=L C^{1/2}g,\quad
 g\sim N(0,I).
\]
Expand each polynomial task in normalized Hermites of this $g$,
with degree energies $e_{vd}$, discarding the known constant.
All comparisons below use these same coefficients.

\begin{theorem}[A separable reference for correlated measurements]\label{thm:rednormal}
Use the surrogate that observes $g$ on $\R^p\otimes V$, where
$V=B^{1/2}W$. As $W$ varies, $V$ ranges over all $k$-planes.
The surrogate is an ordered tensor problem in spatial dimension $m$.
Let
\[
 \kappa=\sqrt{\lambda_{\max}(C)/\lambda_{\min}(C)},\quad
 t=(\kappa-1)/(\kappa+1),\qquad
 \delta_v=\sum_{d\ge1}e_{vd}\sqrt{1-(1-t^2)^d}.
\]
At every matched pair of actions $|r_v(W)-q_v(V)|\le\delta_v$.
Consequently
\[
 |E^*-E_q^*|\le\bar\delta,\qquad
 |\Gamma-\Gamma_q|\le2\bar\delta .
\]
For $\Sigma=A\otimes B$ the reduction is exact, regardless of
the correlations within $A$ and $B$.
\end{theorem}
\begin{proof}
The row space of the measurements in standard coordinates is
$C^{1/2}U$ with $U=\R^p\otimes V$, since $A^{1/2}$ is invertible.
On degree $d$ conditioning projects onto the $d$th tensor power of
that space by Theorem~\ref{thm:tasktail} in an adapted basis.
For the reference, separate the $p$-indices in each coefficient
as output labels. For every ordered list of these labels the
remaining spatial slots are acted on by $P_V^{\otimes d}$.
They need not be symmetric for fixed labels. Orthogonality of
the label coordinates adds their gains without cross terms.

Let $S=C^{1/2}$ have eigenvalues in $[a,b]$. For a unit vector $x$,
put $z=\langle x,Sx\rangle$. Then
$\norm{Sx}^2\le(a+b)z-ab$ by the scalar quadratic inequality on
$[a,b]$. Hence the squared cosine between $x$ and $Sx$ is at least
$z^2/((a+b)z-ab)\ge4ab/(a+b)^2$ by completing the square.
For $x\in U$ this bounds the largest sine between $U,SU$ by $t$.

\clearpage
The cross Gram of orthonormal bases in degree $d$ is a Kronecker
power, with least singular value at least $(1-t^2)^{d/2}$.
The norm of the difference of equal-rank orthogonal projectors
is the largest principal sine, by diagonalizing in the principal
planes. Restricting the quadratic form to symmetric Hermite
coefficients cannot increase this bound. Multiply by degree energy
and sum. Proposition~\ref{prop:redtransfer} gives the risk and
price bounds.
\end{proof}

\lead{A converging check even far from separability.}
The reference bound can be large for an ill-conditioned $C$. With
the true coefficients known, search the true measurement spaces on
a net of $V$ instead. If the largest angle of two $V$'s is at most
$\eta$, then for any unit $x$ in the first associated $U$,
\[
 \frac{\operatorname{dist}(Sx,SU')}{\norm{Sx}}
 \le \kappa\,\operatorname{dist}(x,U')\le\kappa\sin\eta
 \qquad (0\le\eta\le\pi/2).
\]
Use the preceding tensor estimate with
$t'=\min(1,\kappa\sin\eta)$ in place of $t$. Denote the resulting
task error by $\delta'_v$. On this net the true minimum is
overestimated by at most $\bar\delta'$ for both shared and private
risks. Thus the net price differs by at most $\bar\delta'$ rather
than the sum of two errors. This search may require the full spatial
dimension. It converges without a small correlation assumption.

\lead{What transfers and what does not.}
The upper-image test requires only finite risk vectors and linear
weighting. The residual test uses squared loss. The spectral and
rounding results require a sum of positive tensor projection energies.
The Gaussian comparison needs the same spatial measurement on each
signal and a nonsingular covariance. It permits arbitrary polynomial
targets, including repeated variables and products of correlated
coordinates. Whitening without transforming the measurement spaces
would give a different experiment.

\lead{Context.}
Dependent-input decompositions \cite{reddependent} address interactions
under a changed law. Here we compare conditional risks for a specified
message. Separable covariance models \cite{redhoff} and classical
angle distortion estimates \cite{redangle} motivate the reference
comparison. Structure-preserving approximation of antisymmetric tensors
\cite{redskew} addresses a different question. The disk estimate
bounds a relaxation gap for arbitrary mixtures of ordered tensors.

\clearpage
\subsection{Checking hidden recovery from approximate symmetry}
The residual test involves the best possible decoder. We can
sometimes control it from the law alone. Fix a message $M_P$ and
a finite group acting on the sample space that leaves the message
unchanged. Assume the orbit average of $RZ$ is zero pointwise, as
for the independent hidden reflections in Corollary~\ref{cor:redlatent}.
The actual law $\mu$ need not be invariant. Write $\nu$ for its
average under the group and $r=d\mu/d\nu$, which exists because
the identity is included.

\begin{theorem}[A sharp bound from orbit imbalance]\label{thm:redorbit}
Suppose on almost every orbit there are invariant measurable
bounds $0<l\le r\le u$ with $(u-l)/(u+l)\le\delta<1$ uniformly.
For every hidden direction $h\in\operatorname{ran} R$,
\[
 \E_\mu\!\left[\E_\mu[h^\top Z\mid M_P]^2\right]
 \le\delta^2\,\E_\mu[(h^\top Z)^2].
\]
The coefficient is sharp. If the hypothesis holds for every $P$
and $K$ on $RL$ has quadratic form between $1-\alpha$ and
$1+\alpha$ times squared norm, $0\le\alpha\le1$, the residual
test holds with $a=(1-\delta^2)(1-\alpha)$ and $b=1+\alpha$.
\end{theorem}
\begin{proof}
Set $f=h^\top Z$ and $s=2lu/(l+u)$. For any bounded function $g$
of the message, $sg$ is constant on orbits. Thus
$\E_\nu[sfg]=0$ by averaging. Consequently
\[
 |\E_\mu[fg]|=|\E_\mu[(1-s/r)fg]|
 \le \delta\,\norm{f}_{L^2(\mu)}\norm{g}_{L^2(\mu)} ,
\]
since $|1-s/r|\le(u-l)/(u+l)$. The estimate extends by truncation.
Take $g=\E_\mu[f\mid M_P]$ and square. Subtract recovered energy
from total energy to obtain the residual assertion.

For equality let signs $U,V$ have probability $(1+\delta uv)/4$
at $(u,v)$. Observe $U$ and flip $V$ in the group. The density
relative to the averaged law takes values $1\pm\delta$, and
$\E[V\mid U]=\delta U$. The hidden second moment is one.
\end{proof}

\lead{An end-to-end price bound.}
When $\alpha=0$, both risks decrease from their tensor surrogates
by at most a fraction $\delta^2$ after subtracting constant noise.
In particular
$|\Gamma-\Gamma_q|\le\delta^2 E_q^*$ since $I_q^*\le E_q^*$.
The quadratic order is attained by taking both signs as equal-weight
tasks and allowing either coordinate as the only reading. Each task
is privately exact, $E_q^*=\Gamma_q=1/2$, and
$E^*=\Gamma=(1-\delta^2)/2$. This example uses a two-action catalog.
The proof combines orbit averaging \cite{redgroup} with the
angle inequality mechanism of \cite{redangle}. It needs a uniform
imbalance bound, which samples alone do not certify.

\clearpage
\markboth{References}{References}
\begingroup\small
\newcommand{\arx}[2]{\href{https://arxiv.org/abs/#1}{#2}. \texttt{arXiv:#1}.}

\endgroup

\end{document}